\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Uniform cancellation in the mixed square case of binomial supercongruences},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Binomial sums, multiplicative orders, cyclotomic norms, uniform cancellation}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Uniform cancellation in mixed binomial sums]{Uniform cancellation in the mixed square case\\ of binomial supercongruences}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 11T06, 11R18}
\keywords{Binomial sums, multiplicative orders, cyclotomic norms, uniform cancellation}
\begin{abstract}
For the square case of a three-parameter binomial sum, we
study cancellation of the rational factor in its first possible
Frobenius digit. Over primes up to $X$ the number of uniform
exponent classes has mean $O(X^{1/2})$. For fixed $B\bmod(p-1)$,
six lower rows leave $O(p/(\log p)^4)$ classes of $C\bmod(p-1)$.
We obtain finite tests at any fixed joint order, rule out
characteristic-zero solutions with rational powers and independent
torsion phases, and bound the orders in two projections.
The five lower rows together with the edge conditions exclude
every prime from seven through three million. Three classification
questions remain open in the unrestricted range.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:introMix19}

\subsection{The rational contribution to a prime-power difference}

The binomial sums of Osburn, Sahu and Straub~\cite{OSS}
include the family
\[
 W(m,k)=\binom mk^2\binom{m+k}k^B\binom{2k}m^C,
 \qquad S(m)=\sum_{k=0}^m W(m,k).
\]
Throughout the mixed problem $B,C$ are positive integers, and
$A=2$ denotes the exponent of the first binomial. The coefficient
of the first possible nonzero digit involves two factors.
For $p\ge5$ and $r,m\ge1$, Theorem~6.4\,\cite{P06} gives
\[
 S(p^rm)-S(p^{r-1}m)
    \equiv p^{3r-2}\kappa_p Q_m\pmod{p^{3r+1}},
 \qquad \kappa_p=p^2L_p(3,\omega^{-2}),
\]
where $\omega$ is the Teichm\"uller character. The first factor
depends on the prime. Our problem concerns only the second
factor and can be formulated entirely in rational arithmetic.

For $0\le j<m$, $\delta\in\{0,1\}$ and $i=2j+\delta$, set
\begin{align*}
 f_i&=\binom{m-1}j^2\binom{m+j}j^B\binom im^C,
 & w_i&=1+6(-1)^i(2j+1),\\
 X&=B-2+4C, &G&=6+3B+3C/2 .
\end{align*}
Write
\begin{align*}
 \lambda_i(m)&=m^2w_i+m^3(3X/2-(-1)^iG),\\
 P_m(k)&=mk\big((2+B-2C)m+(-2+B+4C)k\big).
\end{align*}
The specialization of (6.2)\,\cite{P06} is
\[
 Q_m=\sum_{i=0}^{2m-1}\lambda_i(m)f_i-
               \sum_{k=0}^m P_m(k)W(m,k),\qquad Q_0=0.
\]
Thus $4Q_m$ is integral. The letter $X$ above is local to the
weight formula. In the order calculations below it denotes a
power residue, and in the mean estimates it is a real cutoff.

\subsection{Uniform cancellation and the two exponent moduli}

Call $(B,C)$ \emph{uniform} at $p$ when $4Q_m\equiv0\pmod p$
for every $m\ge1$. Theorem~6.8\,\cite{P06} gives
$Q_{u+pM}\equiv Q_uS(M)\pmod p$ for $0\le u<p$ and $M\ge0$.
Necessity of the tests with $1\le u<p$ follows by taking $M=0$.
For sufficiency take $u=m\bmod p$ and $M=\lfloor m/p\rfloor$.
When $u=0$ the right side is zero by definition. Thus all the
rows through $p-1$ suffice. The issue is to shorten this list
uniformly in $p$.

In the powers of nonzero field elements only the residues
$(b,c)=(B,C)\bmod(p-1)$ matter. A zero base contributes zero
because the exponents are positive. In the coefficients of
$P_m$ and $\lambda_i$ one uses $(B_0,C_0)=(B,C)\bmod p$.
The moduli are coprime, so any combination of the two pairs
has positive integral lifts, unique modulo $p(p-1)$.
We distinguish these lifted residue classes from their
projections onto the power residues.

\begin{introtheorem}[Uniform partners]\label{intro:partners19}
Fix a positive integer $B$. Only finitely many primes $p\ge5$
admit any positive $C$ for which $4Q_m=0$ in $\mathbb F_p$ for
every $m\ge1$. The finite set can be determined effectively.
Moreover, outside a set of primes of relative density zero,
for every interval $I$ of $N$ consecutive positive integers,
\[
 \#\{B\in I:\text{some positive } C\text{ makes }(B,C)
   \text{ uniform at }p\}
 \ll N^{7/8}+Np^{-1/16}(\log p)^{1/8}.
\]
\end{introtheorem}
Theorem~\ref{th:dualB} supplies a finite list containing all
candidate primes for the fixed $B$. At each listed prime it
suffices to test $1\le C\le p(p-1)$, since this interval contains
one positive representative of every joint residue class.
For each such $C$ the preceding reduction checks just
$1\le m<p$. Keeping the primes with at least one successful
representative gives precisely the required set. The interval
estimate, in which $B$ varies, follows from
Theorem~\ref{th:dualsaving}. Finiteness for a fixed exponent does
not give an absolute bound as it varies.

\subsection{Bounds and classification questions}

For the mixed case $A=2$, $B,C>0$, the rational contribution
to the leading digit is studied in Theorems~\ref{th:mixedthin}
and~\ref{th:dualB}. Theorem~\ref{th:dualsaving} bounds the separate
projections and Corollary~\ref{cor:dualjoint} counts the pairs.
The uniform vanishing condition here refers only to the rational
contribution, since the arithmetic factor can vanish independently.

Theorems~\ref{th:fullrecovery}, \ref{th:tuplebound}
and~\ref{th:mixedstrip} bound the number of completions and
control pairs near the diagonal. Proposition~\ref{prop:uniformmillion}
gives the extended computation.
Theorem~\ref{th:mixedthin} gives an effective finite set of
possible primes for each fixed $C$ with arbitrary $B$.
For fixed $K>0$ the primes admitting a mixed rational cancellation
with $C\le K\sqrt p$ form a set of relative density zero.
Corollary~\ref{cor:mixedinterval} also bounds the number of
possible exponents $C$ in any translated interval.
Theorem~\ref{th:fibre10} gives a bound in each horizontal
interval from just three lower rows. Theorems~\ref{th:r10dimension},
\ref{th:r10moments} and~\ref{th:r10offsets} give a smaller
projection dimension, a tail bound and a periodic certificate
for all signed offsets of $B,C,B-C,B+C$.

Proposition~\ref{pr:mixedthreeorfive} gives an alternative between
a curve on three prime bases and a locus of dimension at most two
on five prime bases. Theorem~\ref{th:mixedproducts} bounds the
mean number of uniform mixed pairs over primes up to $X$ by
$O(X^{1/2})$. For fixed $B\bmod(p-1)$, Corollary~\ref{cor:mixedproducts}
leaves $O(p/(\log p)^4)$ possible classes of $C\bmod(p-1)$
using six lower rows alone. Proposition~\ref{pr:mixededgeback}
describes the reverse fibres for five lower rows together with
the edge equation. Theorem~\ref{th:r14oblique} controls the
possible pairs along arbitrary translates of fixed oblique lines,
with a separate sum direction in Proposition~\ref{pr:r14sum}.

The multiplicative-order estimates behind the projection bounds
use the collision argument for reductions of finitely generated
groups, as in Gupta and Murty~\cite[Lemma~2]{GMord19} and
Narkiewicz~\cite[Lemma~4]{Narord19}. For a fixed rank-$r$ subgroup
of $\mathbb Q^\times$, Pappalardi~\cite{Papord19} gives a
stronger density-one lower bound than the elementary
$p^{r/(r+1)}/\log p$ used in Theorem~\ref{th:tuplebound}.
We include the elementary calculation to specify the uniformity
over bounded lists of characters. The additional step here is
to convert those orders into bounds for the solutions of the
row equations along translated intervals.

The three problems are stated in Conjectures~\ref{conj:r9edge},
\ref{conj:r9uniform} and~\ref{conj:lower6}. The first includes
an upper edge of the binomial sums. The third uses only lower
rows. Either proposed exclusion would imply the full classification
after the calculation at five. The reverse implication does not
follow from the row criterion.

Sections~\ref{sec:cycloIV16} and~\ref{sec:project17} give
finite tests after bounding an order. Section~\ref{sec:radical18}
allows rational shifts and independently varying roots of unity.
Proposition~\ref{prop:boxes18} gives the largest finite range
for the edge calculation. The shorter search without the edge
has its own cutoff.

\subsection*{Proof strategy and dependencies}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.05cm,minimum height=1.17cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (x00) at (0.00,0.00) {Rows $1,2$ and the upper edge};
\node[n] (x01) at (4.92,0.00) {Linear residues and powers};
\draw[arr] (x00) -- (x01);
\node[m] (x02) at (9.84,0.00) {Bounds for projections};
\draw[arr] (x01) -- (x02);
\node[e] (x10) at (0.00,-1.65) {First three rows};
\node[n] (x11) at (4.92,-1.65) {Cyclotomic norms and resultants};
\draw[arr] (x10) -- (x11);
\node[m] (x12) at (9.84,-1.65) {Fixed orders and rational shifts};
\draw[arr] (x11) -- (x12);
\end{tikzpicture}
\caption{Counting solutions and excluding prescribed orders require different information. Dashed boxes give the inputs and shaded boxes give the conclusions.}
\end{figure}

\section{The initial rows and the upper edge}

\begin{proposition}\label{prop:fmmixed}
Let $A=2$, $B,C>0$ and $p\ge5$. Use the following quantities
in $\F_p$:
\[
 U=3B+5C,\qquad V=3B-3C,\qquad E=B+C,\qquad z=3^C .
\]
Uniformity implies
\begin{align}
 4E\,2^E&=3U-4,\qquad V=-1-7z/3,\label{eq:fmm1}\\
 U&=\begin{cases}
       4,&p\equiv2\pmod3,\\
       (31/3+V)z-3,&p\equiv1\pmod3 .
    \end{cases}\label{eq:fmm2}
\end{align}
In the power $2^E$ the exponent denotes the actual integer $B+C$.
For $5\le p\le10\,000$ there are exactly three uniform classes,
all at $p=5$. Their pairs $(B,C)$ modulo $20$ are
\[
 (3,9),\qquad (8,11),\qquad (13,8).
\]
\end{proposition}

\begin{proof}
At $m=1$ the only nonzero interval value is $f_1=1$.
The coefficient is $\lambda_1(1)=-2+3U/2$ and the endpoint
contributes $2E\,2^E$. This gives the first relation in
\eqref{eq:fmm1}. At $m=2$ the two interval coefficients divided
by four are $1-3B+9C$ and $-11+3U$, and the corresponding
interval values are $3^B$ and $3^{B+C}$. The two terms from the
integer arguments $1$ and $2$ are $8(2+3B)3^B$ and $16E\,6^E$.
Thus
\begin{align*}
 Q_2/(4\cdot3^B)
  &=1-3B+9C-2(2+3B)+(-11+3U-4E\,2^E)3^C\\
  &=-3-3V-7z.
\end{align*}
This proves the second relation.

For $p=3l+2$ the upper edge test of Theorem~6.9\,\cite{P06}
gives $U=4$. Here is the specialization. At $m=2l+1$, an
integer argument needs $k\ge l+1$ for $2k\ge m$ and $k\le l$
for $m+k<p$, so all integer terms vanish modulo $p$.
The half-interval terms require $2j+\delta\ge m$ and $j\le l$.
This leaves $j=l$, $\delta=1$ with unit weight $f_{2l+1}$.
Since $m=-1/3$ in $\F_p$,
\[
 \lambda_{2l+1}(m)/m^2=1+m(-3+3U/2)=2-U/2.
\]
Its vanishing forces $U=4$. Otherwise write $p=3l+1$
and take $m=2l$. For an integer argument $k$ to contribute we need
$2k\ge m$ and $m+k<p$, the latter because a carry kills
$\binom{m+k}k$ modulo $p$. Hence $l\le k\le p-1-m=l$.
For $f_{2j+\delta}$ the same bounds with $2j+\delta\ge m$
give $j=l$ for both values of $\delta$. Now $f_{2l}=W(m,l)/4$ and
$f_{2l+1}=W(m,l)/(4z)$. Since $m=-2/3$ in $\F_p$,
\begin{align*}
 \lambda_{2l}(m)/m^2&=9+B-3C,&
 \lambda_{2l+1}(m)/m^2&=-3-U,\\
 4P_m(l)/m^2&=m(2+3B)=-4/3-2B .
\end{align*}
Therefore
$4Q_m/(m^2W(m,l))=31/3+V-(3+U)/z$, proving
\eqref{eq:fmm2}.

Here are the finite enumeration details for the last assertion.
Fermat's theorem and positivity of the exponents allow positive
representatives $b,c\in\{1,\ldots,p-1\}$ modulo $p-1$ for powers
of binomials, including nonunits. Linear coefficients depend only
on the residues $B_0,C_0$ modulo $p$. For each $c$ compute
$z=3^c$, then $V,U$ by the necessary relations. They determine
\[
 C_0=(U-V)/8,\qquad B_0=V/3+C_0,\qquad E_0=B_0+C_0 .
\]
Form the table of the values $2^i\bmod p$, $0\le i<p-1$,
retaining every exponent of each residue. If $E_0\ne0$, keep
exactly the exponents $i$ at $(3U-4)/(4E_0)$. If $E_0=0$,
keep all exponents when $3U=4$, and none otherwise.
For each retained $i$ take the unique positive representative
$b$ of $i-c$ in the stated range.

For efficiency expand $Q_3$ before evaluating the next row.
The three interval values at $b=3,4,5$ are
$4\cdot4^B,10^B4^C,10^{B+C}$. The corresponding coefficients
divided by nine are $-8+9U/2$, $4-9B/2+27C/2$, $-20+9U/2$.
Subtracting the integer terms at $2,3$ and substituting
$4E\,2^E=3U-4$ yields
\[
 2Q_3/9=4\cdot4^B(-16+9U)+(-16-69B+3C)10^B4^C
             -28\cdot10^{B+C}.
\]
In this formula the powers use the positive representatives.
Evaluate $4Q_m$ directly from (6.2)\,\cite{P06} at $m=4$, then at
all $1\le m<p$ for the surviving pairs. Across the $1\,227$
primes from $5$ through $9\,973$, the initial reduction leaves
$5\,749\,106$ candidates. The third row leaves $1\,195$, the fourth
leaves five, and the full test leaves the three stated classes. The digit reduction
of Theorem~6.8\,\cite{P06} makes these tests sufficient.
For every survivor the positive exponent representing $B$ modulo
$p(p-1)$ is $b+(p-1)((b-B_0)\bmod p)$, using the least
nonnegative residue. The analogous formula gives $C$.
The program \texttt{mixed\_fast.py} uses this enumeration and
records the counts in \texttt{mixed\_fast.txt}. The finite range
does not exclude additional primes above the bound.
\end{proof}

\section{Eliminating the second exponent in the mixed square case}
\label{subsec:mixedelim}

We continue with $A=2$ and positive $B,C$. As above, uniformity
means vanishing of $4Q_m$ modulo $p$ for every $m$. Thus all
statements in this subsection concern the rational factor, whether
or not $\kappa_p$ supplies an extra digit independently.

For each prime $p>13$ let $a\in\{1,2\}$ be the residue of $p$
modulo three. Define
\[
 q_1=13,\quad q_2=11,\quad
 \mathcal P_a=(2,3,5,7,q_a),\quad
 L_p^*=\operatorname{lcm}_{t\in\mathcal P_a}\operatorname{ord}_p(t),
 \qquad M_p^*=\frac{L_p^*}{\gcd(2,L_p^*)}.
\]
Here $\operatorname{ord}_p$ is multiplicative order. Write
$s_p(C)$ for the representative of $C$ modulo $M_p^*$ in
$(-M_p^*/2,M_p^*/2]$. Indeed $s\equiv C\bmod M_p^*$ is
equivalent to $t^{C-s}\in\{1,-1\}\bmod p$ for every
$t\in\mathcal P_a$, by squaring and taking the least common multiple.

\begin{theorem}\label{th:mixedthin}
For the mixed square case the following assertions hold.
\begin{enumerate}
\item For fixed $C$, all uniform primes $p\ge5$, with $B$
arbitrary, belong to an effectively computable finite set.
\item At every uniform prime $p>13$ one has $|s_p(C)|>64$.
In fact every sequence of uniform choices with $p\to\infty$
satisfies $|s_p(C)|/\log p\to\infty$.
\item For any nonzero integer $s$ let $\mathcal E(s)$ consist
of all primes $p>13$ admitting some uniform choice with
$C\equiv s\bmod M_p^*$. Then
\[
       \sum_{p\in\mathcal E(s)}\log p=o(|s|)
                    \qquad (|s|\to\infty).
\]
In particular the sum of $\log p$ over all uniform primes at a
given $C$, allowing $B$ to vary, is $o(C)$ as $C\to\infty$.
\item For each fixed $K>0$, the primes admitting a uniform
choice with $|s_p(C)|\le K\sqrt p$ have relative density zero
among the primes. This includes the range $1\le C\le K\sqrt p$,
without any bound on $B$.
\end{enumerate}
The growth and density assertions do not exclude exceptional
choices with larger signed residues.
\end{theorem}

\begin{proof}
\emph{Step 1. Linear data from the two ends.}
Use $U,V,E,z$ as in Proposition~\ref{prop:fmmixed}.
From $C=(U-V)/8$, $B=C+V/3$ and \eqref{eq:fmm1}--\eqref{eq:fmm2},
\[
 0\equiv
 \begin{cases}
   24C+6-35\cdot3^C+7\cdot9^C,&a=1,\\
   24C-15-7\cdot3^C,&a=2
 \end{cases}
 \pmod p .
\]
Both integers are $-12$ at $C=1$. For $C\ge2$ the first is
positive since $3^C>5$. The change in the second when increasing
$C$ by one is $24-14\cdot3^C<0$. Factoring these two nonzero
integers and applying Proposition~\ref{prop:fmmixed} and
Theorem~6.8\,\cite{P06} to the resulting primes proves part (1).
For any retained prime, $B$ can be reduced to a positive
representative modulo $p(p-1)$.

For the remaining claims, Proposition~\ref{prop:fmmixed} permits
us to assume $p>10\,000$. Regard the five residues
$(2^C,3^C,5^C,7^C,q_a^C)$ as the eventual values of independent
indeterminates $(x,z,v,w,q)$. Put
\begin{align*}
 V_0&=-1-7z/3,&
 U_0&=\begin{cases}(31/3+V_0)z-3,&a=1,\\4,&a=2,\end{cases}\\
 C_0&=(U_0-V_0)/8,& B_0&=C_0+V_0/3,\\
 N&=3U_0-4,& D&=4(B_0+C_0)x .
\end{align*}
At a uniform choice $B_0,C_0$ reduce to $B,C$ and $2^B D=N$.
Both $D$ and $N$ are units. Otherwise $U_0=4/3$ and
$3U_0+V_0=12(B_0+C_0)=0$. This rules out $a=2$. For $a=1$
we would have $V_0=-4$, $z=9/7$ and
$U_0=(31/3-4)9/7-3=36/7$, also impossible.

\emph{Step 2. Four additional rows.}
Fix the two signs $\tau=(-1)^B$ and $\rho=(-1)^C$. In the
following rational expressions use the multiplicative substitutions
\[
\begin{array}{c|rrrrrrr}
 t&-1&2&3&5&7&11&13\\ \hline
 \chi(t)&\rho&x&z&v&w&q&q\\
 \psi(t)&\tau&N/D&Y&Z&J&-&-
\end{array}
\]
Only $q_a$ of the last two primes will occur. The variables
$Y,Z,J$ eventually denote $3^B,5^B,7^B$. Extend both substitutions
to products and quotients of the listed bases wherever defined.

We give the row construction explicitly. For rational $m,j$,
$u=0,1$, set
\begin{align*}
 D_{m,j,u}={}&
 \frac{(m-j)^2}{m^2}\left[
  1+6(-1)^u(2j+1)+\frac m2
  \left(3(B_0-2+4C_0)-(-1)^u(12+6B_0+3C_0)\right)\right]\\
 &-(1-u)\frac{j}{m}
          \left((2+B_0-2C_0)m+(-2+B_0+4C_0)j\right).
\end{align*}
In (6.2)\,\cite{P06} divide by $m^2$ and use
$\binom{m-1}j^2=(m-j)^2\binom mj^2/m^2$.
The second line is the subtraction of $P_m(j)/m^2$ once,
at $u=0$. Thus for $m=3,5$ the lower row is
\[
 \mathcal L_m=\sum_{\substack{0\le j\le m,\ u=0,1\\
                   2j+u\ge m,\ j+u\le m}}
 D_{m,j,u}\binom mj^2
 \psi\left(\binom{m+j}j\right)\chi\left(\binom{2j+u}m\right).
\]
The cutoff $j+u\le m$ keeps the integer endpoint and removes
the unused odd interval there.

For the two upper rows write $p=3l+a$. Take
$m=2l+t$ with $t=a-1-r$ and $r=1,2$. The bounds in the proof
of Theorem~6.9\,\cite{P06} give exactly
\[
 j=l+i,\qquad \lfloor t/2\rfloor\le i\le r,\quad
 u=0,1,\qquad b=2i+u-t\ge0 .
\]
Indeed $j\le p-1-m=l+r$ and $m\le2j+u$. The conditions
$j<m$ and $2j+u<p$ are automatic in this range.
Divide the row by the unit $\binom ml^2\binom{m+l}l^B$.
Let $H_0=K_0=1$ and form the ratios in both directions by
\[
 \frac{H_{i+1}}{H_i}=\frac{m-l-i}{l+i+1},\qquad
 \frac{K_{i+1}}{K_i}=\frac{m+l+i+1}{l+i+1}.
\]
These are the successive ratios of $\binom m{l+i}$ and
$\binom{m+l+i}{l+i}$. In this finite expression now replace
$l$ by $-a/3$ and $m$ by $2l+t$. This is just reduction
modulo $p$ of each rational factor. Since $2j+u=m+b$, the
normalized row becomes
\[
 \mathcal U_r=\sum_{i,u}D_{m,l+i,u}\,H_i^2\,
    \psi(K_i)\chi\left(\prod_{\nu=1}^{b}\frac{m+\nu}{\nu}\right).
\]
For clarity the two lists of $K_i$, in increasing order of $i$,
are
\[
\begin{array}{c|cc}
 &r=1&r=2\\ \hline
 a=1&(1/6,1,-3/2)&(1/9,1,-3,9/5)\\
 a=2&(1,-3)&(2/9,1,-6,9/2).
\end{array}
\]
For example for $a=1,r=2,i=2,u=1$ we have $m=-8/3$,
$b=7$ and the last product is $65/19683$. The two primes
in its numerator are $5,13$. The listed rows require only
the primes in the substitution table.

\emph{Step 3. Eliminating $J,Z,Y$.}
For $\mathcal L_5$ the middle binomials are
$21,56,126,252$, all divisible exactly once by seven and
prime to five. For $\mathcal L_3$ they are $4,10,20$.
Consequently
\[
 D^2\mathcal L_3=L_0+L_1 Z,\qquad
 g(Y)=D^3\mathcal L_5/J,\qquad
 f(Y)=Y^{2-a}N^{2-a}z^{6-a}\mathcal U_1
\]
have coefficients in $\mathbb Q[x,z,v,w,q]$, with $g$ of
degree at most two and $f$ of degree at most $3-a$ in $Y$.
For $a=1$ write
$Y^2 z^9\mathcal U_2=H_0(Y)+H_1(Y)/Z$,
where these $H_i(Y)$ denote coefficients in $1/Z$, distinct from
the numerical ratios used above. For $a=2$ the variable $Z$
does not occur. Put
\[
 h(Y)=\begin{cases}
 L_0H_0(Y)-L_1H_1(Y),&a=1,\\
 Y^2 NDz^8\mathcal U_2,&a=2 .
 \end{cases}
\]
In the first case $Z H_0+H_1=0$ and $L_0+ZL_1=0$
imply the asserted vanishing without dividing by a coefficient.
In both cases $\deg_Y h\le4$. The powers of $z$ clear the
denominators from the last product of Step 2. For example
the maximal negative exponents of $z$ in the rows $r=1,2$
are $5,9$ for $a=1$ and $4,8$ for $a=2$. We have obtained
a common root $Y=3^B$ of $f,g,h$ at every uniform choice.

Write $f=\sum f_iY^i$ and use analogous notation for $g,h$,
padding missing coefficients with zeros. For $a=2$ define
\[
 R=\sum_{i=0}^2 g_i(-f_0)^i f_1^{2-i},\qquad
 T=\sum_{i=0}^4 h_i(-f_0)^i f_1^{4-i}.
\]
For $a=1$ put $(d,e,c)=(f_0,f_1,f_2)$ and set
\begin{align*}
 R&=(dg_2-cg_0)^2-(dg_1-eg_0)(eg_2-cg_1),\\
 P&=c^3 h_0-dc^2h_2+dec h_3+(d^2c-de^2)h_4,\\
 Q&=c^3 h_1-ec^2h_2+(e^2c-dc^2)h_3+(2dec-e^3)h_4,\\
 T&=cP^2-ePQ+dQ^2 .
\end{align*}
The first expression is the determinant of the Sylvester matrix
of the two quadratics. At a common root the matrix annihilates
the vector of successive powers through degree three, in increasing
or decreasing order according to column order. To verify the last
expression, replace $cY^2$ by $-eY-d$ three times to obtain
$c^3h(Y)=P+QY$ at the root. Then $T=Q^2 f(Y)$ there.
Thus $R=T=0$ at the specialized point, including when leading
coefficients vanish.

\emph{Step 4. A finite certificate for coprimality.}
Use the polynomial
\[
 W_*=\begin{cases}
 x^2z^2(21z^2-77z+30)^2,&a=1,\\
 z,&a=2.
 \end{cases}
\]
When $a=1$ we have $36(B_0+C_0)=-21z^2+77z-30$.
Thus $W_*$ is a unit at every uniform specialization by Step 1.
Polynomial division gives exact quotients $R_*=R/W_*$ and
$T_*=T/W_*$. Here are the small certificates for this calculation
and for the assertion that $R_*,T_*$ are coprime. Expand the rows
of Steps 2 and 3, divide by $W_*$ and verify the two multiplications
back by $W_*$. Take total degrees, then set
\[
 (x,z,v,w,q)=(t+1,2t+3,3t+1,5t+7,7t+11)
                         \quad\text{over }\F_{1009}.
\]
The two resulting univariate polynomials have the indicated
leading coefficients. Their degrees equal the preceding total
degrees. The last column gives the degree of the final nonzero
remainder in the Euclidean algorithm.
\[
 \begin{array}{cc|cc|cc|c}
 a&\tau\rho&\deg R_*&\deg T_*&\mathrm{lc}(R_*)&
          \mathrm{lc}(T_*)&\deg\gcd\\ \hline
 1& 1&40&84&27&375&0\\
 1&-1&40&84&27&365&0\\
 2&\pm1&18&29&624&35&0
 \end{array}
\]
Both choices of the individual signs were checked for each
product. All rational denominators are prime to $1009$. If
there were a common factor of positive degree, take it primitive
over the localization of $\Z$ at $1009$. Gauss's lemma gives
integral cofactors in this localization. The degree of each factor
can only drop in this substitution. Equality of the degrees of
the products therefore preserves every factor degree. The common
factor would survive with positive degree, contradicting the last
column. This argument needs only division and the displayed
univariate check. In particular it does not require a multivariate
factorization oracle.

\emph{Step 5. A signed interval valid for all primes.}
If $C\equiv s\bmod M_p^*$, evaluate $(x,z,v,w,q)$ as
$(\epsilon_t t^s)_{t\in\mathcal P_a}$ where each
$\epsilon_t=\pm1$. This agrees with the actual powers modulo $p$
for at least one sign vector. For $-64\le s\le64$ there are
$129\cdot2\cdot2^7=33\,024$ tuples of the exponent, the
progression and the seven signs. For each, perform Steps 1--3
in $\mathbb Q$ with the signed powers. For an equivalent, shorter
calculation, use the raw rows $\mathcal L_3,\mathcal L_5/J,
\mathcal U_1,\mathcal U_2$ and omit only the clearing factors
in $N,D,z$, retaining the powers of $Y$. These changes scale
each polynomial by a nonzero rational which is a unit for every
candidate prime. For the raw $\mathcal U_2$ at $a=1$ eliminate
$Z$ using the corresponding raw $\mathcal L_3$. Compute $R,T$
as in Step 3, take the gcd of their reduced numerators, then
remove all prime factors at most $10\,000$ by repeated division
by the gcd with $10\,000!$. In these computations the rational
$N,D$ are nonzero, and no pair of numerators is simultaneously zero.

Only one remaining gcd is greater than one. Its value is $20\,857$
with $a=1$, $s=-26$ and signs
\[
 \left((-1)^{C-s},\epsilon_2,\epsilon_3,\epsilon_5,
                  \epsilon_7,\epsilon_{13},\tau\right)
             =(-1,1,-1,-1,-1,-1,-1).
\]
A prime greater than $10\,000$ dividing that integer must equal
it. For this modulus, looping over $1\le c\le20\,856$ leaves
no $c$ with
\[
 ((-1)^{c+26},2^{c+26},3^{c+26},5^{c+26},
          7^{c+26},13^{c+26})\equiv(-1,1,-1,-1,-1,-1).
\]
All powers depend only on $c$ modulo $p-1$. This completes the
exclusion of the interval. The script \texttt{mixed\_elimination.py}
performs these calculations and those in Step 4. The symbolic part
uses exact rational polynomials and the finite part uses rational
arithmetic with integer gcds.

We also need finiteness for each fixed exponent outside this
interval. Write $R=\sum_{\nu}c_\nu X^\nu$ with
$X=(x,z,v,w,q)$ and put $b_\nu=\prod_{i=1}^5\mathcal P_{a,i}^{\nu_i}$.
The positive integers $b_\nu$ are distinct by unique factorization.
Let $\nu_+$ maximize $b_\nu$ and $\nu_-$ minimize it on the support.
For each of the eight polynomials $R$, the same script checks
the two rational inequalities
\[
  2|c_{\nu_\pm}|b_{\nu_\pm}^{\pm5}
                   >\sum_\nu |c_\nu|b_\nu^{\pm5}.
\]
After division by the dominant power, each other term on the
right decreases as the absolute exponent increases on that side.
Thus the signed evaluation of $R$ is nonzero for $|s|\ge5$.
Each fixed signed evaluation then contributes only finitely
many possible prime divisors. Together with the preceding finite
test this proves that $|s_p(C)|\to\infty$ whenever uniform
primes tend to infinity.

\emph{Step 6. The common prime divisors of two recurrences.}
We apply Grieve and Wang~\cite[Theorem~4.3(i)]{GWrec}.
For two algebraic linear recurrences whose roots are units outside
a fixed finite set of places $S$ containing the archimedean places
and generate a torsion-free group $\Gamma$, that theorem implies
the following. If the recurrences have no nonunit common factor in
the recurrence ring of $\Gamma$, then the logarithmic gcd outside
$S$, evaluated at the same index $n$, is $o(n)$.

Here fix $a,\tau,\rho$, a sign vector $(\epsilon_t)$, and a
direction $\eta=\pm1$. Evaluate $R_*,T_*$ at
\[
              X_t=\epsilon_t (t^\eta)^n,\qquad
               t\in\mathcal P_a,\quad n\ge1.
\]
These are rational linear recurrences. Their characteristic
roots are products of powers of the five distinct primes.
The signs belong to the coefficients and do not enter the
roots. We can take $S$ to consist of the archimedean place
and all primes up to $10\,000$. The group of the roots embeds
in the free abelian group generated by the five primes.

To check the common factor hypothesis explicitly, map the
recurrence with a term $P(n)(t_1^{j_1}\cdots t_5^{j_5})^n$
to $P(T_0)X_1^{j_1}\cdots X_5^{j_5}$, where
$(t_1,\ldots,t_5)=\mathcal P_a$. This gives an embedding
into the Laurent polynomial ring with one extra polynomial
variable $T_0$. Indeed distinct exponent vectors give distinct
positive rational bases, and a vanishing linear combination
with polynomial coefficients is impossible by isolating the
largest base and then proceeding by induction. A nonunit in the
smaller ring cannot become a unit in the larger one, since a
Laurent unit is just a constant times one monomial, and its
inverse belongs to the same subgroup. Scaling by signs and
inverting variables are Laurent automorphisms. Coprimality from
Step 4 persists on localization, adjoining $T_0$ and applying
these automorphisms. This verifies every hypothesis.

For each $p>10\,000$ occurring with this data and $s=\eta n$,
both evaluated quotients are divisible by $p$. Such a prime
contributes at least $\log p$ to the logarithmic gcd outside
$S$, since the rational absolute value satisfies $|p|_p=p^{-1}$.
Summing the $o(n)$ bounds over the fixed finite list of choices
gives part (3). For a given $C$ we may take $s=C$. For a sequence
of increasing uniform primes we may instead take $s=s_p(C)$,
whose absolute value tends to infinity by Step 5. The inequality
$\log p\le\sum_{\ell\in\mathcal E(s)}\log\ell=o(|s|)$ gives
the second assertion of part (2).

\emph{Step 7. Counting primes.}
For the primes in part (4) up to $X$, the total logarithmic
weight is bounded by
\[
 \sum_{1\le |s|\le K\sqrt X}\ \sum_{p\in\mathcal E(s)}\log p
                       =o(X).
\]
In fact the finitely many initial weights are finite by Step 5,
and for any $\epsilon>0$ each subsequent weight is at most
$\epsilon |s|$ by part (3). The primes above $\sqrt X$ therefore
number $o(X/\log X)$ and the smaller ones number at most $\sqrt X$.
The prime number theorem proves the assertion. Finally
$|s_p(C)|\le C$ for positive $C$, giving the stated special case.
\end{proof}

\subsection{Uniform sparsity on translated intervals of exponents}
\label{subsec:mixedinterval}

The first eliminant also controls the possible exponents at
\emph{each} sufficiently large prime, even on intervals very
far from the origin. The following argument uses no theorem on
gcds of recurrences.

\begin{corollary}\label{cor:mixedinterval}
For a prime $p\ge5$ and any interval $I$ of $N$ consecutive positive
integers, uniformly in its starting point,
\[
 \#\{C\in I:\ \text{some positive }B\text{ is uniform at }p
                    \text{ for } A=2\}
       \ll 1+\frac{N}{\log p}.
\]
The implied constant is absolute and effective. In particular the
proportion tends to zero whenever both $N$ and $p$ tend to infinity,
without a relation between their rates of growth. Among the $p-1$
exponent classes of $C$ modulo $p-1$, only $O(p/\log p)$ can
contain any uniform choice, even allowing the linear residues
modulo $p$ to vary.
\end{corollary}
\begin{proof}
Fix $a,\tau,\rho$ as in the preceding proof. The polynomial
$R$ of Step 3 is nonzero by the degree check in Step 4.
Clear the rational denominators and divide by the content so the
integer coefficients are relatively prime. Outside the fixed
finite set of primes dividing the cleared denominators or content,
uniformity forces
\[
      \sum_{i=1}^k c_i b_i^C\equiv0\pmod p
\]
for fixed nonzero integers $c_i$ and distinct positive integers
$b_i$. Indeed each monomial yields one such base by unique
factorization, as in Step 5. The coefficients are independent
of $B,C,p$ once the three discrete choices have been fixed.
We can also exclude the finitely many primes dividing a base.
If there is just one term the assertion follows immediately.

Set $H=\prod_i b_i>1$. For $p$ sufficiently large put
$J=\lfloor \log p/(2\log H)\rfloor\ge1$ and require
$p>(k!)^2$. We claim that no interval of $J$ consecutive
integers contains $k$ solutions. Otherwise write them as
$C_0+n_j$ with $0\le n_1<\cdots<n_k<J$, where $C_0$ is
the initial point. The matrix
\[
           \mathcal M=(b_i^{n_j})_{1\le j,i\le k}
\]
annihilates $(c_i b_i^{C_0})_i$ modulo $p$. This vector is
nonzero because the coefficients are primitive and all bases
are units. Hence $p\mid\det\mathcal M$.

The determinant is a nonzero integer. Indeed a real row relation
would give a nonzero polynomial with at most $k$ monomials
vanishing at the $k$ distinct positive $b_i$. A polynomial with
$h$ nonzero monomials has at most $h-1$ distinct positive zeros.
For $h=1$ this is immediate. Divide out the smallest power and
differentiate, obtaining $h-1$ monomials. Rolle's theorem and
induction give the stated bound. On the other hand, each term
of the determinant has absolute value at most $H^{J-1}$, so
\[
          0<|\det\mathcal M|\le k! H^{J-1}
            \le k!\sqrt p<p ,
\]
a contradiction. Splitting $I$ into blocks gives at most
$(k-1)\lceil N/J\rceil$ solutions. Sum over the finitely many
choices of signs, using the appropriate value of $a$. Enlarge
the constant at the excluded primes by the trivial bound $N$.

For the last assertion the exponential relation is periodic with
period $p-1$ by Fermat's theorem. If any positive representative
comes from a uniform pair, its class has a solution to this
relation among $1,\ldots,p-1$, for one choice of signs. The same
block estimate applied there proves the assertion.
\end{proof}

\subsection{Eliminating the third exponent and controlling the smaller exponent}
\label{subsec:dualB}

The two positive exponents play different roles in the binomial
sum. To interchange them in the conclusion of
Theorem~\ref{th:mixedthin} we use a different set of rows.
We keep $A=2$ and the same definition of uniformity.
For $p>13$ set
\[
 L'_p=\operatorname{lcm}_{t\in\{2,3,5,7\}}\operatorname{ord}_p(t),
 \qquad M'_p=L'_p/\gcd(2,L'_p).
\]
Define $s'_p(B)$ by reducing $B$ to $(-pM'_p/2,pM'_p/2]$
modulo $pM'_p$. The extra factor $p$ keeps track of the
linear coefficient of $B$.

\begin{theorem}\label{th:dualB}
For each positive $B$ the primes $p\ge5$ admitting a uniform
choice with arbitrary $C>0$ belong to an effectively computable
finite set. More precisely, the following statements hold.
\begin{enumerate}
\item For every integer $s$, the primes $p>13$ admitting
a uniform choice with $B\equiv s\bmod M'_p$ have total logarithmic
weight $O(1+|s|)$, with an effective constant.
\item If in addition $B\equiv s\bmod p$, the total logarithmic
weight is $o(|s|)$ as $|s|\to\infty$. At a uniform prime
$p>13$ one has $|s'_p(B)|>64$, and along every sequence of
uniform choices with $p\to\infty$,
\[
               |s'_p(B)|/\log p\longrightarrow\infty .
\]
\item For every fixed $K>0$ the set of primes admitting a uniform
choice with $\min(B,C)\le K\sqrt p$ has relative density zero.
\item In every interval of $N$ consecutive positive integers
the number of $B$ admitting any uniform partner $C$ at a
given prime $p\ge5$ is $O(1+N/\log p)$, uniformly in the
starting point. The same estimate counts the potential power
classes of $B$ represented in that interval when the linear
residue of $B$ is allowed to vary.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. Determining two unknown powers.}
As before we may take $p>10\,000$. Use $a=p\bmod3$,
$\tau=(-1)^B$, $\rho=(-1)^C$ and let $X,Y,Z,J$ denote the
formal powers of $2,3,5,7$ to the exponent $B$ in this proof.
Use $x,z,v,w$ for the corresponding powers to the exponent $C$.
The variable $T$ will record the linear residue of $B$.
Let $U_0,V_0,B_0,C_0,N$ be the polynomials in $z$ from
Step 1 of Theorem~\ref{th:mixedthin}. Explicitly,
\[
 B_0=\begin{cases}
  -7(3z^2-7z+6)/72,& a=1,\\
  -7(5z-3)/72,& a=2,
 \end{cases}
 \qquad C_0=(U_0-V_0)/8.
\]
Put $M=4(B_0+C_0)X$. The equation $4(B+C)2^{B+C}=3U-4$
now solves for $x=N/M$. Both $N$ and $M$ are units at
every candidate by the argument in that step.

Use the same formulas for the lower and upper rows as in
Step 2 of that proof, including $D_{m,j,u}$, with the substitutions
\[
\begin{array}{c|rrrrr}
t&-1&2&3&5&7\\\hline
\psi(t)&\tau&X&Y&Z&J\\
\chi(t)&\rho&N/M&z&v&w .
\end{array}
\]
Use the lower formula also at $m=4$, where its derivation is
identical. Denote the cleared rows by
\begin{align*}
 M^2\mathcal L_3&=f_0+f_1v,&
 M\mathcal L_4&=g_0+g_1v+g_2vw,\\
 M^3\mathcal L_5&=h_0+h_1w,&
 \begin{cases}
  M^2XYz^5\mathcal U_1,&a=1,\\
  z^4\mathcal U_1,&a=2
 \end{cases}
 &=\begin{cases}
 u_0+u_1w,&a=1,\\
 u_0+u_1v,&a=2 .
 \end{cases}
\end{align*}
To verify the supports and clearing factors directly, the pairs of
arguments of $\psi,\chi$ in the rows, listed in summation order,
are as follows.
\[
\begin{array}{c|l}
 \mathcal L_3 &(4,1),(10,4),(10,10),(20,20)\\
 \mathcal L_4 &(15,1),(15,5),(35,15),(35,35),(70,70)\\
 \mathcal L_5 &(21,1),(56,6),(56,21),(126,56),(126,126),(252,252)\\
 \mathcal U_1,\ a=1 &(1/6,1),(1,-2/3),(1,-1/9),(-3/2,-4/81),
                  (-3/2,-7/243)\\
 \mathcal U_1,\ a=2 &(1,1),(1,-1/3),(-3,-1/9),(-3,-5/81)
\end{array}
\]
In $\mathcal L_3$ the last two terms contribute to $v$.
After factoring out $X Z x$ their combined coefficient is
\[
 -20+9U_0/2-6(B_0+C_0)Xx
 =-20+9U_0/2-3N/2=-14 .
\]
In $\mathcal L_4$ the last two terms contribute to $vw$.
After factoring out $JZ$ their coefficient is
$-29+6U_0-8(B_0+C_0)Xx=-29+6U_0-2N=-21$.
Thus $f_1=-14 XZNM$ and $g_2=-21JZM$ are units.
Set
\[
 v_1=-f_0,\quad v_0=f_1,\qquad
 w_1=-g_0v_0-g_1v_1,\quad w_0=g_2v_1.
\]
At a uniform choice $v=v_1/v_0$ is a unit, so $v_1\ne0$.
The fourth row now gives $w=w_1/w_0$ with $w_0\ne0$.

\emph{Step 2. Two residual equations.}
In $\mathbb Q[X,Y,Z,J,z]$ form
\begin{align*}
 H&=\frac{h_0w_0+h_1w_1}{MX^2ZJ},\\
 D&=\begin{cases}
 (u_0w_0+u_1w_1)/(MXZ),&a=1,\\
 (u_0v_0+u_1v_1)/X,&a=2 .
 \end{cases}
\end{align*}
The divisions are exact. Indeed $g_i$ are multiples of
$MZ$ after using $Xx=N/(4(B_0+C_0))$ to combine the last
two terms. Both $f_i$ are divisible by $X$, so both $w_i$
are multiples of $MXZ$. The coefficients $h_i$ have the
factor $XJ$ from the middle binomials and the clearing power
of $M$. All divisions are by units at a uniform specialization.
The two unused rows therefore give $H=D=0$ there.
Their degrees in $z$ are $(18,17)$ for $a=1$ and $(8,6)$
for $a=2$.

We use two ways of eliminating $z$. First, the resultant
\[
           P(X,Y,Z,J)=\operatorname{Res}_z(H,D)
\]
removes $z$ without using $T$. Second, the equations recording
the linear value $T=B_0(z)$ give the two resultants
\[
 F=\operatorname{Res}_z(T-B_0(z),H),\qquad
 G=\operatorname{Res}_z(T-B_0(z),D).
\]
All resultants use the displayed polynomials before specialization,
with the full degrees. A common root after specialization forces
the determinant of the associated Sylvester matrix to vanish,
even if a leading coefficient becomes zero.

\emph{Step 3. Certifying a nonzero value of $P$ at every signed power.}
Let $\epsilon=(\epsilon_2,\epsilon_3,\epsilon_5,\epsilon_7)$
range over sign vectors. For $s\in\mathbb Z$ write
\[
          \mathbf b_s=(\epsilon_2 2^s,\epsilon_3 3^s,
                         \epsilon_5 5^s,\epsilon_7 7^s).
\]
We show $P(\mathbf b_s)\ne0$ over $\mathbb Q$ for all $s$,
including zero. Use the three primes $193,97,13$, in that order.
All denominators in $H,D$ are units at these primes.
The three multiplicative group orders divide $192$, so it suffices
to take $0\le s<192$ and the sixteen sign vectors for each
$(a,\tau,\rho)$. At each prime reduce the specialized $H,D$
as univariate polynomials in $z$. Retain a tuple only if
both degrees drop or the gcd has positive degree.
This criterion is exact because a common projective root
can occur at infinity precisely when both leading coefficients
vanish. Equivalently, if one polynomial retains full degree and
the gcd is one, any relation between the two polynomials with
multipliers of degree strictly below the opposite degrees is
zero by coprimality. The Sylvester determinant is then nonzero.
The following are the successive numbers retained.
\[
\begin{array}{cc|rrr}
 a&(\tau,\rho)&193&97&13\\\hline
 1&(-,-)&44&1&0\\
 1&(-,+)&50&0&0\\
 1&(+,-)&46&2&0\\
 1&(+,+)&38&0&0\\
 2&(-,-)& 8&0&0\\
 2&(-,+)&14&0&0\\
 2&(+,-)&20&0&0\\
 2&(+,+)&16&0&0
\end{array}
\]
Thus at least one reduction witnesses nonvanishing for each
signed rational specialization. This test avoids expanding
the full polynomial $P$.

If $B\equiv s\bmod M'_p$, then $t^{2(B-s)}=1$ for each
$t=2,3,5,7$. The actual powers agree with some $\mathbf b_s$
modulo $p$. Hence $p$ divides the numerator of $P(\mathbf b_s)$.
Since $P$ is fixed, that numerator has logarithm of absolute value
$O(1+|s|)$. Indeed multiply by a common coefficient denominator
and, for $s<0$, by
$\prod_t t^{|s|\deg_t P}$, with $\deg_t$ denoting the degree in
the variable associated with $t$. Each resulting monomial has
absolute value bounded by an effective constant times a fixed
exponential in $|s|$. Summing over the finitely many sign and
progression choices proves (1). Evaluating the Sylvester
determinants at $s=B$ and factoring their numerators therefore
gives a finite list for each fixed $B$. Include the primes at
most $10\,000$ and use the digit tests to decide the list,
reducing positive $C$ modulo $p(p-1)$.

\emph{Step 4. Coprimality and the signed interval.}
To certify that $F,G$ are coprime, replace $(X,Y,Z,J,T)$ by
\[
           (y+1,2y+3,3y+1,5y+7,7y+11)
                          \quad\text{over }\F_{1009}.
\]
The two degrees in the table agree both with the original
total degrees and with the degrees after substitution.
The last two columns give the leading coefficients in the
univariate calculation.
\[
\begin{array}{cc|cc|cc}
 a&\tau&\deg F&\deg G&\mathrm{lc}(F)&\mathrm{lc}(G)\\\hline
 1&-1&36&31&908&675\\
 1& 1&36&31&908&640\\
 2&\pm1&17&8&346&974
\end{array}
\]
For each choice of $\rho$ in each row the last nonzero
Euclidean remainder has degree zero. The degree argument of
Step 4 of Theorem~\ref{th:mixedthin} proves coprimality in
the five variables.

When $B\equiv s\bmod pM'_p$ both $F(\mathbf b_s,s)$ and
$G(\mathbf b_s,s)$ vanish modulo $p$. For $-64\le s\le64$
compute the gcd of the two numerators, removing all prime factors
at most $10\,000$. There are $129\cdot 8\cdot 16=16\,512$
tests. The only outputs greater than one are
\[
\begin{array}{c|cc|r|c|r}
 a&\tau&\rho&s&\epsilon&\text{remaining gcd}\\\hline
 1&-1&-1&17 &(+,+,+,+)&30\,467\\
 2& 1& 1&-40 &(+,-,-,+)&10\,771
\end{array}
\]
Both integers are smaller than $10\,000^2$ and have residue
different from $a$ modulo three. Each surviving factor above
$10\,000$ would have to equal the entire output, which is
impossible. The script \texttt{mixed\_dual.py} reproduces the
polynomial identities, the two modular calculations and the gcd
table. To compute all sixteen signed evaluations at once, it
groups monomials by their four exponent parities. Successively
replacing the two partial sums for each parity bit by their
sum and difference evaluates the two signs for that variable.

\emph{Step 5. The logarithmic estimates.}
Fix all signs, the progression, and a direction $\eta=\pm1$.
Put $s=\eta n$ with $n>0$ in $F(\mathbf b_s,s),G(\mathbf b_s,s)$.
The resulting recurrences have polynomial coefficients in $n$
and roots in the torsion-free group generated by $2,3,5,7$.
The substitution $T\mapsto\eta T$, together with sign changes
and possible inversion of the four multiplicative variables,
preserves coprimality in the Laurent ring with polynomial
variable $T$. The embedding and unit argument of Step 6 of
Theorem~\ref{th:mixedthin} applies with these four bases. In
particular a nonunit common recurrence factor cannot disappear
in this ring. Grieve and Wang~\cite[Theorem~4.3(i)]{GWrec}
give logarithmic gcd $o(n)$ outside the same fixed set of places.
Summing over the finite choices gives (2), because each prime
in question contributes at least $\log p$. The assertion about
growth follows from (1), which first forces $|s'_p(B)|\to\infty$,
and then $\log p=o(|s'_p(B)|)$.

For (3) first sum the bound in (2) for $1\le s\le K\sqrt X$.
The total weight is $o(X)$ and covers every prime up to $X$
with some $1\le B\le K\sqrt p$, by taking $s=B$.
The prime number theorem as in Step 7 of
Theorem~\ref{th:mixedthin} gives relative density zero. Taking
the union with the corresponding set for $C$ proves (3).
Finally the nonzero polynomial $P$ of Step 3 yields a relation
between distinct positive integer bases raised to $B$. The
block determinant proof of Corollary~\ref{cor:mixedinterval}
applies verbatim to those bases and proves (4).
\end{proof}

\subsection{A power saving for both projections at almost every prime}

The two separate eliminations use the same four multiplicative
bases. We exploit the dimension of their ambient torus to improve
the bound in long intervals.

\begin{theorem}\label{th:dualsaving}
Outside a set of primes of relative density zero, the number
of $B$ in any interval of $N$ consecutive positive integers
admitting a uniform partner $C>0$ is
\[
             O\!\left(N^{7/8}
                   +N p^{-1/16}(\log p)^{1/8}\right).
\]
The same estimate holds with $B,C$ interchanged.
In particular each projection modulo $p-1$ of the pairs of
power classes admitting uniformity has cardinality
$O(p^{15/16}(\log p)^{1/8})$. The constants are absolute.
\end{theorem}
\begin{proof}
\emph{Step 1. Fixed hypersurfaces in four variables.}
For $B$ use $P$ from the preceding proof, and for $C$ use
the raw resultant $R$ of Step 3 of Theorem~\ref{th:mixedthin}.
The latter is formed from $\mathcal U_1$ and $\mathcal L_5$,
so it involves only $x,z,v,w$. The fifth base $q_a$ enters
the other resultant. Thus in both cases a necessary condition
on the exponent $e$ alone has the form
\[
             P_0(2^e,3^e,5^e,7^e)=0\quad\text{in }\F_p
\]
for some member of a fixed finite list of nonzero rational
polynomials $P_0$. Clear denominators and omit the finitely
many primes at which a nonzero coefficient vanishes or any
base is a nonunit. A single monomial gives no solutions, so
we consider polynomials with at least two monomials.

\emph{Step 2. A range of distinct powers.}
Put $\gamma=(2,3,5,7)$ and use coordinatewise multiplication.
For each distinct pair of exponent vectors $\nu,\mu$ in the
same support, the rational number
$\gamma^{\nu-\mu}=\prod_{i=1}^4\gamma_i^{\nu_i-\mu_i}$
is positive and different from one. We claim that outside
a set of primes of relative density zero all these ratios
have multiplicative order greater than
\[
                     L=\left\lfloor\sqrt p/\log p\right\rfloor .
\]
Indeed for a fixed ratio $r/s$ in lowest terms and large $X$,
any such exceptional prime in $(X/2,X]$ divides
\[
        \prod_{1\le j\le 2\sqrt X/\log X}|r^j-s^j|.
\]
The product is nonzero and its logarithm is $O(X/(\log X)^2)$
by summing $j\log\max(r,s)$ over the indicated range.
Thus there are $O(X/(\log X)^3)$ such primes in that interval.
Sum over dyadic intervals down to $\sqrt X$ and bound the
remaining primes trivially. The finite union over the list of
ratios proves the claim. In particular the points $\gamma^e$
with $e$ in an interval of length at most $L$ are distinct.

\emph{Step 3. Intersecting translates.}
Work over $\overline{\F}_p$ in the four-dimensional torus.
Let $W$ be an irreducible subvariety of dimension $d$ and
degree at most $D$ contained in the zero locus of $P_0$.
We use the degree of its projective closure under
$\mathbf x\mapsto[1:x_1:x_2:x_3:x_4]$.
For any interval $I$ of $n\le L$ consecutive integers let
\[
                 A_W=\{e\in I:\gamma^e\in W\}.
\]
We prove by induction on $d$ that
\[
                  |A_W|\ll_D n^{\,1-2^{-d}} .
\]
For dimension zero the assertion follows from distinctness.
For $1\le h<n$, the varieties $W$ and $\gamma^{-h}W$
are distinct. Otherwise, choosing a point $\mathbf x\in W$
would give $P_0(\gamma^{jh}\mathbf x)=0$ for $j\ge0$.
If $P_0=\sum_{\nu}c_\nu\mathbf x^\nu$ has $k$ terms, the
first $k$ equations read
\[
          \sum_{\nu}(c_\nu\mathbf x^\nu)
                    \big((\gamma^\nu)^h\big)^j=0,
                        \qquad 0\le j<k .
\]
The bases are pairwise distinct by Step 2, while every
$c_\nu\mathbf x^\nu$ is nonzero, a contradiction by the
Vandermonde determinant.

The intersection therefore has dimension at most $d-1$.
Its components have sum of degrees at most $D^2$ by the
projective B\'ezout inequality, since translation acts by a
diagonal projective automorphism. To recall this degree bound,
place the two projective closures in disjoint coordinate spaces
and take the projectivization of the product of their affine
cones. Its homogeneous coordinate ring is the tensor product
with the total grading. The Hilbert series multiply, so the
leading coefficients at the pole at one give the product of
the degrees. Cutting by the linear equations equating the two
coordinate blocks recovers the projective intersection. Each
hyperplane either contains an irreducible component or cuts it
in a cycle of the same degree, by the exact sequence for
multiplication by a nonzero linear form. Passing to reduced
components and restricting to the torus can only decrease
the sum of degrees.

Every increasing pair of indices in $A_W$ has a unique
positive difference $h<n$, and its first index lies in the
intersection just considered. Hence the induction hypothesis
gives
\[
 \binom{|A_W|}{2}
    =\sum_{h=1}^{n-1}
        \#\{e\in I:e+h\in I,\ \gamma^e\in W\cap\gamma^{-h}W\}
    \ll_D n\,n^{1-2^{-(d-1)}} .
\]
Taking the square root and including $|A_W|\le1$ proves the
induction step.

\emph{Step 4. Passing to all intervals.}
The components of $P_0=0$ have dimension at most three and
bounded total degree, so each interval of length $n\le L$
contributes $O(n^{7/8})$. Partition a longer interval into
blocks of $L$ consecutive integers and at most one shorter
block. This gives $O(N L^{-1/8}+N^{7/8})$, as asserted.
Taking $N=p-1$ counts all possible power classes because the
two polynomial conditions are periodic with period $p-1$.
\end{proof}

These bounds control both projections separately. The unrestricted case will be narrowed further below.

\begin{corollary}\label{cor:dualjoint}
For $p\ge5$ let $J_p$ be the number of pairs of classes
$(B,C)$ modulo $p(p-1)$ represented by positive exponents
with $A=2$ and uniform rational cancellation. Then
\[
 J_p\ll \frac{p^2}{(\log p)^5}\quad\text{for all }p,\qquad
 J_p\ll p^{91/80}(\log p)^{9/8}\quad
                 \text{outside a set of relative density zero}.
\]
\end{corollary}
\begin{proof}
Take $p>10\,000$ and write $L'=L'_p$.
For each class $B\bmod L'$ the variables $X,Y,Z,J$ of
Theorem~\ref{th:dualB} are fixed. Allow both choices for each
sign $\tau,\rho$. We show that the polynomial $D$ of Step 2
has at most $17$ possible roots $z$ for each choice. If $a=2$,
its leading coefficient is $[z^6]D=-2744XZ/27$.
For $a=1$, expansion of the first upper row and the two
lower rows used to determine $v,w$ gives
\begin{align*}
 [z^{17}]D&=-\frac{7^7}{2160}JX^2(16X^3-33Z),\\
 [z^{16}]D&=-\frac{7^7}{6480}JX^2
 \left(36\rho Y(16X^3-33Z)-1088X^3+2133Z\right).
\end{align*}
If the first coefficient is zero, the parentheses in the
second reduce to $-592X^3/11$, a unit. This proves the bound.
Each root from a uniform choice determines $x,v,w$ by
Step 1 of Theorem~\ref{th:dualB}. The tuple $(x,z,v,w)$
fixes $C\bmod L'$ because $\gamma$ has order $L'$.
It also determines $B,C$ modulo $p$ by the formulas for
$B_0,C_0$. Hence there are at most $68$ possibilities over
each $B\bmod L'$ before lifting the two power classes to
classes modulo $p-1$. There are at most $((p-1)/L')^2$
such lifts, and the Chinese remainder theorem then determines
the pair modulo $p(p-1)$.

For every prime, $L'\gg(\log p)^4$. In fact all products of
$2,3,5,7$ with exponents in $\{0,\ldots,k\}$ are distinct
modulo $p$ for $k=\lfloor\log p/(2\log210)\rfloor$, by
unique factorization and the bound $210^k<p$. These
$(k+1)^4$ products are roots of $t^{L'}-1$ in $\F_p$.
Part (4) of Theorem~\ref{th:dualB} bounds the number of
candidate $B$ classes in one period $L'$ by $O(L'/\log p)$:
the necessary polynomial condition has period $L'$.
Multiplication by the preceding lift count gives
$J_p\ll p^2/(L'\log p)$, proving the first estimate.

For almost all primes we have the stronger estimate
$L'\gg p^{4/5}/\log p$. To see this, for $X/2<p\le X$ take
$k=\lfloor X^{1/5}/(\log X)^{1/4}\rfloor$.
A collision of two products in this larger box implies
$\gamma^\nu=1$ modulo $p$ for some nonzero vector $\nu$
with entries of absolute value at most $k$. For each such
vector the numerator of $\gamma^\nu-1$ is nonzero and its
logarithmic absolute value is $O(k)$. There are $O(k^4)$
vectors, giving total logarithmic weight $O(k^5)=o(X)$.
Dyadic summation gives the assertion outside a set of
relative density zero. For the remaining primes apply
Theorem~\ref{th:dualsaving} in an interval of length $L'$.
Since $(L')^{-1/8}\ll p^{-1/16}(\log p)^{1/8}$, the
number of candidate classes is $O(L'p^{-1/16}(\log p)^{1/8})$.
Consequently
\[
 J_p\ll \frac{p^2}{L'}p^{-1/16}(\log p)^{1/8}
       \ll p^{91/80}(\log p)^{9/8} .
\]
\end{proof}

\subsection{Recovering a whole exponent from its first powers}
\label{subsec:fullrecovery}

The lift count in Corollary~\ref{cor:dualjoint} can be removed.
The key point is that one new prime base can be recovered in
each row whose penultimate upper index is prime.

\begin{theorem}\label{th:fullrecovery}
Let $p>13$ be prime and $A=2$. For each fixed $B\bmod(p-1)$,
the number of uniform pairs of positive exponent classes
$(B,C)\bmod p(p-1)$ is at most $18$ if $p\equiv1\bmod3$ and
at most $8$ if $p\equiv2\bmod3$. Within this fibre the single
value $3^C\bmod p$ distinguishes all the pairs. In particular
\[
                      J_p\ll p/\log p
\]
for all primes $p\ge5$, with an effective absolute constant.
\end{theorem}

\begin{proof}
The finite range of Proposition~\ref{prop:fmmixed} lets us
assume $p>10\,000$. Write $\psi(t)=t^B$, $\chi(t)=t^C$
on $\F_p^\times$. Fixing $B\bmod(p-1)$ fixes $\psi$.
As in Theorem~\ref{th:dualB}, put
$(X,Y,Z,J)=(\psi(2),\psi(3),\psi(5),\psi(7))$.
For each choice of $z=\chi(3)$,
\eqref{eq:fmm1}--\eqref{eq:fmm2} determine $B,C$ modulo $p$,
and they also determine $\chi(2)$ since
\[
                \chi(2)=\frac{3U-4}{4(B+C)X}.
\]
Both numerator and denominator are units by Step 1 of
Theorem~\ref{th:mixedthin}.

\emph{Step 1. The number of possible first powers.}
The polynomial $H$ of Step 2 of Theorem~\ref{th:dualB}
uses only the three lower rows, so it is independent of the
two signs. Write $H_i=[z^i]H$. We record the leading
coefficient and the next coefficient reduced modulo its
possible nonunit factor. For $a=1$ they are
\[
 \begin{split}
 H_{18}&=-\frac{144120025}{81}X^5J(16X^3-33Z),\\
 H_{17}&\equiv \frac{85319054800}{2673}JX^8
                               \pmod{16X^3-33Z}.
 \end{split}
\]
For $a=2$ they are
\[
 \begin{split}
 H_8&=-\frac{752953600}{59049}X^5J(2X^3+9Y^2),\\
 H_7&\equiv\frac{2366425600}{19683}JX^8
                               \pmod{2X^3+9Y^2}.
 \end{split}
\]
For a direct verification, expand $h_0w_0+h_1w_1$,
divide by $MX^2ZJ$ as in that proof, then substitute
$Z=16X^3/33$ in the first next coefficient or
$Y^2=-2X^3/9$ in the second. The program
\texttt{mixed\_diagonal.py} also checks divisibility by
multiplying each quotient back. The scalar coefficients have
no prime factor above $37$ in their numerators or denominators,
and the substitutions only introduce primes at most $11$.
Thus in each case at least one of the two coefficients is a
unit. The asserted root count follows from $H(z)=0$.

\emph{Step 2. Induction on prime bases.}
Suppose $\chi$ is known on every prime below an odd prime $q<p$.
Write $m=(q+1)/2$, so $2m=q+1<p$. Divide $Q_m$ by $m^2$
and use the formula for $\mathcal L_m$ in Step 2 of
Theorem~\ref{th:mixedthin}, valid here by the same expansion.
Only $(j,u)=(m-1,1)$ and $(m,0)$ have $2j+u\ge q$.
For the first of these the two binomial arguments of $\psi,\chi$
are both $R=\binom qm$. The coefficient after including
$\binom m{m-1}^2$ is
\[
  1-6(2m-1)+\frac m2(6+9B+15C)
          =7-9m+\frac{3m}2U .
\]
For $(m,0)$ both binomial arguments are $2R$ and the
coefficient is $-2m(B+C)$. Their total is consequently
\[
 \left(7-9m+\frac{3m}2U-2m(B+C)2^{B+C}\right)
        \psi(R)\chi(R)
       =-7(m-1)\psi(R)\chi(R)
\]
by \eqref{eq:fmm1}. The other terms have known $\chi$-values
because all prime divisors of their last binomials are below
$q$. Also $R=qR'$ with $R'$ supported on primes below $q$,
by taking the valuation of $q!/(m!(m-1)!)$ at $q$.
Thus the equation has the form
\[
             0=T_m-7(m-1)\psi(R)\chi(R')\chi(q),
\]
with known $T_m$ and nonzero coefficient of $\chi(q)$.
Starting at $q=5$ determines $\chi$ on all primes below $p$.
Multiplicativity gives it on $1,\ldots,p-1$, and evaluation
at a primitive root determines $C\bmod(p-1)$. The Chinese
remainder theorem now gives one pair modulo $p(p-1)$ for
each surviving $z$. Part (4) of Theorem~\ref{th:dualB} bounds
the number of initial power classes of $B$ by $O(p/\log p)$.
\end{proof}

\subsection{A bound from tuples of translates}
\label{subsec:tuplebound}

We improve the exponent in the interval estimate and the
resulting joint count. The argument below counts tuples before
taking differences. It keeps track of intersections that fail
to drop in dimension.

\begin{theorem}\label{th:tuplebound}
Outside a set of primes of relative density zero, in any interval
of $N$ consecutive positive integers the number of $B$ admitting
a uniform partner $C$ for $A=2$ is
\[
                O\!\left(N^{3/4}+N p^{-1/5}(\log p)^{1/4}\right).
\]
The same estimate holds for $C$ and for the respective
projections to power classes. In particular
\[
                       J_p\ll p^{4/5}(\log p)^{1/4}
\]
outside a set of relative density zero.
\end{theorem}

\begin{proof}
We use $\gamma=(2,3,5,7)$ in the torus
$\mathbb T=(\overline{\F}_p^\times)^4$.

\emph{Step 1. Simultaneous orders in each rank.}
Fix a degree bound $D$. For $1\le r\le4$ put
\[
                L_r=p^{r/(r+1)}/\log p.
\]
For almost all primes the following holds simultaneously for
all linearly independent $v_1,\ldots,v_r\in\Z^4$ with entries
bounded by $D$ in absolute value. The least common multiple of
the orders of $\gamma^{v_i}$ is at least $L_r$. Indeed, on
$X/2<p\le X$ put $k=\lfloor X^{1/(r+1)}/(\log X)^{1/r}\rfloor$.
If the common multiple is below $L_r$, then for sufficiently
large $X$ it is smaller than $(k+1)^r$ (the function
$x^{r/(r+1)}/\log x$ is eventually increasing).
All products with exponents in $\{0,\ldots,k\}^r$ lie in the
cyclic subgroup of this order. A collision gives a nonzero
vector $w=\sum_i n_i v_i$ with $|n_i|\le k$ and
$\gamma^w=1\bmod p$. As a rational number $\gamma^w\ne1$ by
unique factorization. The numerator of $\gamma^w-1$ has
logarithmic absolute value $O_D(k)$. The total logarithmic
weight over the $O(k^r)$ vectors is $O_D(k^{r+1})=o(X)$.
This gives $o(X/\log X)$ primes in the interval. Dyadic
summation and the finite number of lists prove the assertion.

\emph{Step 2. Stabilizers.}
Let $W$ be a closed irreducible subvariety of the torus of
dimension $d\le3$ and degree bounded by $D$ in the projective
embedding used in Theorem~\ref{th:dualsaving}. Its stabilizer
$H=\{y:yW=W\}$ is defined in the torus by polynomials of degree
at most $D$. Here are details of the bound. The projective closure
of $W$ can be separated from any exterior point by a polynomial
of degree at most $D$. In codimension one take its equation.
Otherwise choose a projective $(3-d)$-plane through the point
disjoint from the closure. Such planes exist by projecting the
closure from the point to $\mathbb P^3$ and avoiding the image
of dimension at most $d$ by a general $(2-d)$-plane.
Project from a hyperplane of the chosen plane missing the
point to $\mathbb P^{d+1}$. The restriction to the closure has
finite fibres, since a positive-dimensional projective fibre
would meet the centre, a hyperplane of its ambient fibre.
Its image is a hypersurface of degree at most $D$ by intersecting
with general hyperplanes and taking their linear inverse images.
Pulling back the equation separates the given point. Dehomogenize
these equations $f$ and impose $f(xy)=0$ for each $x\in W$.
This gives $yW\subset W$, hence equality by irreducibility and
equal dimension. The degrees in $y$ remain at most $D$.

Put $h=\dim H$. If $\gamma^n\in H$, $n>0$, split the monomials
of each defining polynomial into groups with the same value
at $\gamma^n$. Since the polynomial vanishes at all
$\gamma^{nj}$, $j\ge0$, the Vandermonde determinant gives
zero sum of coefficients within each group. Let $\Lambda$ be
the lattice generated by all exponent differences within
these groups. Every $y$ satisfying $y^v=1$ for $v\in\Lambda$
lies in $H$ by the zero sums. By diagonalizing the lattice
over $\Z$ this subgroup has dimension $4-\operatorname{rank}
\Lambda$. Thus at least $4-h$ independent differences occur,
all with entries bounded by $D$. Step 1 gives $n\ge L_{4-h}$.
It follows that in each interval of length $N$ any coset of
$H$ contains the powers $\gamma^e$ of at most
$1+N/L_{4-h}$ indices, counting repetitions.

\emph{Step 3. The incidence estimate.}
Write $\delta=p^{-1/5}(\log p)^{1/4}$. For $W$ as above
and an interval $I$ of $N$ integers set
$S=\{e\in I:\gamma^e\in W\}$. We prove by induction on $d$ that
\[
                |S|\ll_D N^{d/(d+1)}+N\delta.
\]
For $d=0$ use Step 2 with $h=0$. In the induction the
degrees needed for Step 1 increase only a bounded number of
times by the projective B\'ezout inequality proved in
Theorem~\ref{th:dualsaving}. We may therefore impose Step 1
from the start with a fixed larger bound, for example
$\max(2,D)^{64}$, by iterating the squaring bound.

Let $k=d-h$. Consider ordered tuples
$(e_0,\ldots,e_k)\in S^{k+1}$ with repetitions allowed and
write $u_i=e_i-e_0$. Choose an irreducible component $H_0$
of $H$ of dimension $h$ containing the identity, obtained
by translating a component of maximal dimension.
The coset $\gamma^{e_0}H_0$ lies in $W$ and in every
$\gamma^{-u_i}W$. Starting with $W$, successively intersect
the current irreducible component $C$ with $\gamma^{-u_i}W$
and choose a component containing $\gamma^{e_0}H_0$. Such a
component exists by irreducibility of that coset. There are
boundedly many possible components at each step, with bounded
degrees, since at each proper intersection the sum of the
degrees is at most the current degree times $D$.

If dimension $h$ is reached then the chosen component equals
$\gamma^{e_0}H_0$ by dimension. For fixed differences the
possible components are on a bounded list determined by the
differences. Each lies in a coset of $H$, and hence contributes
at most $1+N/L_{4-h}$ choices for $e_0$. Counting all the
differences gives
$O_D(N^k(1+N/L_{4-h}))$ tuples of this kind, including $k=0$.

Otherwise some step $i$ fails to decrease the dimension while
$\dim C>h$, since $k$ strict drops would reach dimension $h$.
For fixed $e_0,\ldots,e_{i-1}$, consider each possible $C$.
Failure of a drop means $C\subset\gamma^{-u_i}W$. There
exist $a,b\in C$ with $ab^{-1}\notin H$, since $C$ cannot
lie in a coset of dimension $h$. Necessarily
\[
                  \gamma^{u_i}\in a^{-1}W\cap b^{-1}W .
\]
The two translates are distinct and irreducible, so the
intersection has dimension at most $d-1$ and total degree at
most $D^2$. The induction hypothesis gives
$O_D(N^{(d-1)/d}+N\delta)$ possible $u_i$ in $I-e_0$.
Counting the other $k$ indices freely gives for $d\ge1$
\[
 |S|^{k+1}\ll_D
 N^k(1+N/L_{4-h})+|S|^k(N^{(d-1)/d}+N\delta).
\]
One summand on the right accounts for at least half the left
up to a constant. For the first summand take the $(k+1)$st
root and use $k\le d$ and
\[
      L_{4-h}^{-1/(k+1)}\ll\delta.
\]
Indeed $k+1\le4-h$, and with $r=4-h$ the larger expression
$L_r^{-1/r}=p^{-1/(r+1)}(\log p)^{1/r}$ has the asserted
bound for $1\le r\le4$. For the second summand divide by
$|S|^k$ if $S$ is nonempty. This proves the induction.

\emph{Step 4. Application.}
Use the fixed polynomials of Step 1 of
Theorem~\ref{th:dualsaving}. Their nonempty zero loci have
dimension at most three and bounded total degree outside the
finitely many primes killing all coefficients. Summing Step 3
over their components proves both interval estimates. The
conditions are periodic modulo $p-1$, so the same estimates
apply when each represented power class can have any linear
residue. Take $N=p-1$ and apply Theorem~\ref{th:fullrecovery}
to the projection on $B$ to obtain the claimed joint estimate.
\end{proof}

\subsection{A moving strip around the diagonal}
\label{subsec:mixedstrip}

The previous small-exponent bounds do not address two
arbitrarily large exponents at bounded distance. We now
eliminate their common shift. Retain $M'_p$ from
Theorem~\ref{th:dualB}.

\begin{theorem}\label{th:mixedstrip}
For $A=2$, positive $B,C$, write $\Delta=B-C$.
For each integer $\Delta$ the primes admitting a uniform choice
with this difference belong to an effectively computable finite
set. In particular, on the diagonal $B=C$ the complete list
at odd primes is $p=3$, $B=C\equiv1\bmod3$.

More precisely put
\[
 \mathcal D(j)=\{p>13:\text{some uniform pair satisfies }
                     B-C\equiv j\bmod pM'_p\}.
\]
Then $\mathcal D(j)$ is empty for $|j|\le128$ and
\[
                 \sum_{p\in\mathcal D(j)}\log p=o(|j|)
                            \qquad (|j|\to\infty).
\]
Thus for every fixed $K_0>0$ the primes admitting a uniform
pair with $|B-C|\le K_0\sqrt p$ have relative density zero.
This restriction places no upper bound on $\min(B,C)$.
\end{theorem}

\begin{proof}
Take $p>10\,000$ by Proposition~\ref{prop:fmmixed} and
write $a=p\bmod3$. Work first with
\[
 d=\Delta\bmod p,\quad
 (K,L,M,W)=(2^\Delta,3^\Delta,5^\Delta,7^\Delta),
 \quad s=(-1)^\Delta,\quad r=(-1)^C .
\]
In the formulas below $B,C$ outside exponents denote their
linear residues. From \eqref{eq:fmm1} and \eqref{eq:fmm2}
we have
\[
 \begin{split}
 z&=-(9d+3)/7,\qquad
 U=\begin{cases}(31/3+3d)z-3,&a=1,\\4,&a=2,\end{cases}\\
 C&=(U-3d)/8,\quad B=C+d,\quad Y=Lz,\\
 N&=3U-4,\qquad D=4(B+C)K,\qquad Dx^2=N ,
 \end{split}
\]
where $x=2^C$, $z=3^C$. Indeed $V=3d$, $2^B=Kx$ and
$Y=3^B$. Both $D,N$ are units. Put $v=5^C$, $w=7^C$,
so $5^B=Mv$ and $7^B=Ww$.

\emph{Step 1. Four rows with the common shift removed.}
Introduce the abbreviations
\[
 \begin{array}{ll}
 \lambda=-32+18U,& \mu=-8-69B/2+3C/2,\\
 f=Y(-117-162d),&g=Y(-153+54U),\\
 h=(-17-90B-30C)z.&
 \end{array}
\]
Then the three lower rows $\mathcal L_3,\mathcal L_4,\mathcal L_5$
give, respectively,
\begin{align}
 0&=\lambda K+\mu Mvx-14Mv^2, \label{eq:r8l3}\\
 0&=f+gv+Wwv(h-21w),\label{eq:r8l4}\\
 0&=G+(H+Ix)w, \label{eq:r8l5}
\end{align}
where
\begin{align*}
 G&=(-504+270U)YD^2+(-272-600B+240C)K^3N^2z,\\
 H&=\left[(-30-375B/2-195C/2)N^2-28NDz^2\right]KY^2,\\
 I&=(-416+120U)K^3zND .
\end{align*}
To check the expansion, combine the last two terms of each
row as in Theorem~\ref{th:fullrecovery}. With $X=Kx$,
$Z=Mv$, $J_7=Ww$, the first row before division reads
$\lambda X^2+\mu XZx^2-14XZxv$. Divide by $Xx$.
The second reads $Z(f+gv)+J_7Zv(h-21w)$. Divide by $Z$.
In the third row divide by $J_7$ and group the terms as
\begin{align*}
 &(-504+270U)Y+(-272-600B+240C)X^3xz\\
 &\quad +(-416+120U)X^3zw\\
 &\quad +(-30-375B/2-195C/2)XY^2x^3w-28XY^2xz^2w .
\end{align*}
Multiplying by $D^2$ and using $Dx^2=N$ gives \eqref{eq:r8l5}.

For the fourth equation take $\mathcal U_1$ of
Theorem~\ref{th:mixedthin}. If $a=1$ multiply it by
$XYz^5D$. Using the five arguments listed in Step 1 of
Theorem~\ref{th:dualB}, the respective lists of powers are
\[
 \begin{aligned}
 &(1/(XY),1,1,(-1)^B Y/X,(-1)^B Y/X),\\
 &(1,rx/z,r/z^2,rx^2/z^4,rw/z^5).
 \end{aligned}
\]
Consequently
\[
                     A_0+bDx+DJw=0
\]
with
\begin{align*}
 A_0&=(6/25-U/10)z^5D
    +r(904/75+2B-26C/5)KYz^4N\\
    &\qquad +s(3416/15+18B-246C/5)Y^2zN,\\
 b&=r(-96/25-8U/5)KYz^3,\qquad
 J=s(-3528/25-98U/5)Y^2 .
\end{align*}
For $a=2$ multiply $\mathcal U_1$ by $z^4$.
The first powers are $(1,1,(-1)^BY,(-1)^BY)$, the second
$(1,r/z,r/z^2,rv/z^4)$. This gives $A_0+Jv=0$ with
\begin{align*}
 A_0&=(41/12+3d/2)z^4+r(-1/4-U/2)z^3\\
    &\qquad+s(1685/12+23B/2-67C/2)Yz^2,\\
 J&=s(-325/4-25U/2)Y .
\end{align*}

\emph{Step 2. Two necessary polynomial equations.}
For $a=1$ multiply \eqref{eq:r8l5} by $DJ$, replace $DJw$
by $-A_0-bDx$, then replace $Dx^2$ by $N$. For $a=2$
multiply \eqref{eq:r8l3} by $J^2$ and replace $Jv$ by $-A_0$.
Both operations give $P+Qx=0$, with
\[
 \begin{array}{c|ll}
 a&P&Q\\\hline
 1&DJG-A_0H-bIN&-A_0I-bDH\\
 2&\lambda KJ^2-14MA_0^2&-\mu MA_0J .
 \end{array}
\]
Squaring $Qx=-P$ gives the first required polynomial
$T=DP^2-NQ^2=0$.

For $a=1$ put
\[
 \alpha=bDP-A_0Q,\quad \beta=DJQ,\quad
 l=-f\beta^2,\quad m=g\beta^2+W\alpha(h\beta-21\alpha).
\]
The upper equation multiplied by $Q$ gives $\beta w=\alpha$.
Multiplying \eqref{eq:r8l4} by $\beta^2$ now gives $mv=l$.
Multiply \eqref{eq:r8l3} by $m^2Q$ and substitute these
identities to get
\[
               T'=\lambda Km^2Q-\mu MlPm-14Ml^2Q=0.
\]
For $a=2$ set $\alpha=-GQ$ and $\beta=HQ-IP$.
Now $\beta w=\alpha$ follows from \eqref{eq:r8l5} multiplied
by $Q$. Multiply \eqref{eq:r8l4} by $J\beta^2$ to obtain
\[
             T'=(fJ-gA_0)\beta^2-WA_0\alpha(h\beta-21\alpha)=0.
\]
This calculation does not require $J,Q,m$ or $\beta$ to be
units.

\emph{Step 3. Certificates for the polynomial conditions.}
Regard $T,T'$ as polynomials in $d,K,L,M,W$ over $\mathbb Q$.
Set
\[
 E_*=\begin{cases}
 K^3(3d+1)^6(27d^2+95d+52),&a=1,\\
 (3d+1)^4,&a=2 .
 \end{cases}
\]
This is a unit at every candidate since $z$ and $D$ are
units and $D=-K(27d^2+95d+52)/7$ when $a=1$.
The exact division $T_*=T/E_*$ and coprimality of $T_*,T'$
are certified as follows. Check $E_*T_*=T$ by multiplication,
and use the substitution
\[
 (d,K,L,M,W)=(y+1,2y+3,3y+1,5y+7,7y+11)
                           \quad\text{over }\F_{1009}.
\]
The listed degrees are both total degrees before substitution
and ordinary degrees afterwards. Each univariate gcd has degree
zero. A free sign takes both values.
\[
 \begin{array}{ccc|rr|rr}
 a&s&r&\deg T_*&\deg T'&\mathrm{lc}(T_*)&\mathrm{lc}(T')\\\hline
 1&\pm1&1&38&164&666&116\\
 1&\pm1&-1&38&164&666&893\\
 2&1&\pm1&20&43&618&195\\
 2&-1&\pm1&20&43&995&944
 \end{array}
\]
The degree argument of Step 4 of Theorem~\ref{th:mixedthin}
therefore proves coprimality.

\emph{Step 4. Finiteness and the short strip.}
For $p\in\mathcal D(j)$ we may set $d=j$ and
\[
 (K,L,M,W)=(\epsilon_t t^j)_{t=2,3,5,7},
                      \qquad\epsilon_t\in\{-1,1\},
\]
since every $t^{2(\Delta-j)}$ is one modulo $p$. Retain both
choices of $s,r$ independently. For $|j|\le128$ evaluate
$T,T'$ as rationals for all $257\cdot2\cdot4\cdot16=32\,896$
choices. Take the gcd of their reduced numerators.
An admissible prime cannot divide
\[
 c_a(j)=(3j+1)
 \begin{cases}
 (27j^2+95j+52)(81j^2+306j+184),&a=1,\\
 j+4,&a=2 ,
 \end{cases}
\]
by the unit conditions on $z,D,N$. Discard the $64$ choices
with $c_a(j)=0$. In each remaining case repeatedly divide the
gcd by its gcd with $|c_a(j)|$ and then with $10\,000!$
until both latter gcds are one. Every result equals one.

For larger $|j|$ it suffices first to show that $T$ never
evaluates to zero over $\mathbb Q$. Write $j=\eta n$ with
$\eta=\pm1$. Each monomial becomes a signed term
$c n^e b^n$, with $b$ a positive rational. Its absolute
coefficient is independent of the signs. Order by decreasing
$b$, breaking ties by decreasing $e$. The first pairs are
\[
 \begin{array}{c|cc}
 &\eta=1&\eta=-1\\\hline
 a=1&(209952,32)&(1/1024,34)\\
 a=2&(4050,17)&(1/50,21).
 \end{array}
\]
Distinct original monomials give distinct pairs by unique
factorization. For the first term $(b_0,e_0,c_0)$ the
following exact tests hold for every choice of $a,s,r,\eta$:
\[
 \sum_{i\ne0}|c_i|(b_i/b_0)^{128}128^{e_i}
       < |c_0|128^{e_0},\qquad
 (b_i/b_0)(129/128)^{\max(e_i-e_0,0)}\le1 .
\]
The second test ensures that each ratio to the first term is
nonincreasing for $n\ge128$, by dividing consecutive values.
Thus $T$ has a nonzero numerator whose prime divisors form
a finite computable list. The program
\texttt{mixed\_diagonal.py} verifies the certificates in
Steps 3 and 4. For an exact difference $\Delta$ one can test
each listed prime using positive representatives of $C$ modulo
$p(p-1)$, setting $B=C+\Delta$ and adding a common multiple
of $p(p-1)$ if needed for positivity.

\emph{Step 5. Logarithmic weight.}
For all sufficiently large $n$, $E_*$ is nonzero over
$\mathbb Q$ at $d=\eta n$ and the signed powers above.
Apply Grieve and Wang~\cite[Theorem~4.3(i)]{GWrec} to
$T_*,T'$ as in Step 5 of Theorem~\ref{th:dualB}.
Indeed adjoining the polynomial variable $d$, changing signs,
replacing $d$ by $\eta n$ and inverting the four bases when
$\eta=-1$ all preserve coprimality in the Laurent ring.
The roots generate a subgroup of the torsion-free group
generated by $2,3,5,7$. Thus the logarithmic gcd outside
the primes up to $10\,000$ and the archimedean place is
$o(n)$ for each fixed set of signs. Each prime under
consideration contributes at least $\log p$ for some choice.
Summing over these finitely many choices proves the claim.
Summing again over $|j|\le K_0\sqrt X$ gives $o(X)$, and
discarding primes below $\sqrt X$ gives relative density zero
as in Step 7 of Theorem~\ref{th:mixedthin}.

Finally $\Delta=0$ is excluded above $13$. None of the three
pairs modulo $20$ at five is diagonal, and the other primes
from $5$ through $13$ were excluded in
Proposition~\ref{prop:fmmixed}. At three the condition
$2B\equiv1,2\bmod6$ is equivalent to $B\equiv1\bmod3$.
\end{proof}

The recovery and strip theorems still allow isolated uniform
pairs when the prime, both exponents and their separation all
grow. They do not settle the unrestricted mixed case.

\subsection{An extended enumeration by two independent searches}
\label{sec:gpuuniform}

\begin{proposition}\label{prop:uniformmillion}
For $A=2$ and positive $B,C$, the only uniform classes for
$5\le p\le2\cdot10^6$ are the three classes modulo $20$ in
Proposition~\ref{prop:fmmixed}, all at $5$. Over this range
the edge conditions~\eqref{eq:fmm1}--\eqref{eq:fmm2} together
with $4Q_m=0$ for $1\le m\le\min(5,p-1)$ suffice. A uniform
cutoff of four in this particular test does not suffice.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:fmmixed} parametrizes powers by
$b,c\in[1,p-1]$ and linear residues by $B_0,C_0$ modulo $p$.
We spell out a second implementation and the independent
test of the third row. The letters $U,V,E$ in this proof
are computed from the linear residues. Work in $\F_p$.

For each $c$ set $z=3^c$ and compute
\[
  3V=-3-7z,\qquad
  3U=\begin{cases}(31+3V)z-9 & p\equiv1\pmod3,\\
                    12 & p\equiv2\pmod3.
       \end{cases}
\]
Thus $C_0=(3U-3V)/24$, $B_0=C_0+3V/9$. By
\eqref{eq:fmm1}, we need every $i=b+c\bmod(p-1)$ with
$4E\,2^i=3U-4$. If $E=0$ we take every $i$ when $3U=4$
and none otherwise. If $E\ne0$, in the first search we store
a linked list at each value $2^i$ and visit the full list at
$(3U-4)/(4E)$. In the second search, we record the first index
at each power of two. Upon the first return to one, we know
the order $e$ of two. From any recorded first index $i_0$
we recover all indices by taking $i_0+je<p-1$ for $j\ge0$.
The complete list follows from $2^i=2^{i_0}$ if and only if
$e\mid i-i_0$.

The first search evaluates the third-row expression from
Proposition~\ref{prop:fmmixed} using a table of powers of two
and ten. The second uses the rearrangement
\[
       4(-16+9U)\,4^b+
       \big((-16-69B_0+3C_0)\,4^c-28\cdot10^c\big)\,10^b=0.
\]
At five we use positive exponents on all powers of ten.
The following counts are cumulative. The second column counts
primes from five onwards. The third counts pairs after the
linear and edge tests. The last two columns count survivors
after the indicated row.
\[
\begin{array}{r|r|r|r|r}
 \text{cutoff}&\#p&\text{pairs}&m=3&m=4\\ \hline
 10^4&1\,227&5\,749\,106&1\,195&5\\
 10^5&9\,590&454\,762\,900&9\,514&5\\
 250\,000&22\,042&2\,623\,863\,580&22\,120&5\\
 500\,000&41\,536&9\,916\,943\,377&41\,474&5\\
 750\,000&60\,236&21\,592\,732\,555&60\,281&5\\
 10^6&78\,496&37\,556\,310\,323&78\,902&5\\
 1\,250\,000&96\,467&57\,767\,018\,924&97\,040&5\\
 1\,500\,000&114\,153&82\,086\,978\,815&115\,085&5\\
 1\,750\,000&131\,606&110\,440\,365\,481&132\,040&6\\
 2\,000\,000&148\,931&142\,924\,366\,063&149\,362&6
\end{array}
\]
For every third-row survivor we recompute the first three
rows directly from~(6.2)\,\cite{P06} and then test the fourth.
The following table gives every survivor above five.
Substitution into~(6.2)\,\cite{P06} gives zero for the first four
rows and the indicated least residue in row five.
\[
 \begin{array}{r|rrrr|r}
 p&b&c&B_0&C_0&4Q_5\\ \hline
 43&24&25&23&32&13\\
 941&381&629&344&359&566\\
 1\,671\,101&495\,447&658\,916&755\,022&215\,428&55\,840
 \end{array}
\]
Thus the fifth row is needed for this test. It excludes all
three additional candidates.

For the three remaining tuples, $p=5$ and the first four
rows already exhaust the range $1\le m<p$.
Theorem~6.8\,\cite{P06} makes this sufficient.

For reproducibility, the CUDA search handles five and seven
separately with integer arithmetic. For larger primes put
$M=\lfloor2^{64}/p\rfloor$. Each reduction of $0\le x<2^{64}$
uses $h=\lfloor xM/2^{64}\rfloor$, the high half of the
unsigned product. Since $x/p-1<xM/2^{64}\le x/p$, the
difference $x-hp$ belongs to $[0,2p)$ and one subtraction suffices.
In the two kernels the products of three reduced residues
are below $p^3$. The terms computing $U$ and the third-row
test are bounded respectively by $32p^2+p$ and $5p^2+28p$.
The unreduced linear combinations before inversion or
multiplication are below $100p$. Thus even
$p^3+40p^2+100p<2^{64}$ for $p\le2\cdot10^6$.
A batch holds at most $2^{23}$ exponent slots. Visits per
slot are at most $p-1$, so even the sum of all visit counts
in a batch fits in an unsigned 64-bit word. A separate counter
records the true number of outputs before truncation. The
program aborts if the capacity is exceeded.

The first implementation in \texttt{current\_checks/edge.py}
runs over the whole interval with five and seven handled by
exact CPU arithmetic. Every third-row survivor is tested by
direct integer evaluation of the binomial sums on the CPU.
A running SHA-256 digest uses, in increasing prime order,
the prime, the number of candidates, the number of survivors
of row three and their sorted tuples. The six prefix digests
through $10^6$ agree with the earlier run whose full independent
CPU transcript is in \texttt{extended\_checks}.

Beyond $10^6$ we used the second implementation for a separate
sample. Index primes from $11$ starting at zero. Include each
index divisible by $2000$ in the extension, the first prime
in each new block of length $10^5$ and the last prime. All
$46$ counts and lists agree. We also repeated the complete
second test at $1\,671\,101$, obtaining $1\,671\,099$ candidates
and just the displayed tuple after row three.
The independent checks in the extension are sampled. The
exhaustive part there is the first search, and the digests
are for comparison upon rerunning it.

\end{proof}

The finite calculation restricts a hypothetical new solution to
$p>2\cdot10^6$. It does not bound such a prime from above.

\section{Linear combinations of the two exponents}
\label{subsec:r9lines}

For the square family ($A=2$), one may vary both exponents along any
rational direction. We first separate the contributions of the rows.
Take $p>13$, $a=p\bmod3$, and put
\[
 S_0=\{2,3,5,7\},\quad S_1=S_0\cup\{11,13\},\quad
 S_2=S_0\cup\{11\},\qquad
 M_p(S)=\operatorname{lcm}_{q\in S}\operatorname{ord}_p(q^2).
\]
Thus $M_p(S_0)=M'_p$. We use three systems of necessary conditions.
\begin{enumerate}
\item[(i)] Require \eqref{eq:fmm1}--\eqref{eq:fmm2} and the lower
rows $\mathcal L_3,\mathcal L_4,\mathcal L_5$.
\item[(ii)] Add $\mathcal U_1$ to (i).
\item[(iii)] Add $\mathcal U_2,\mathcal L_6$ to (ii), and also
$\mathcal L_7$ when $a=1$.
\end{enumerate}
The upper rows are those of Theorem~\ref{th:mixedthin}.
In particular (i) is the test of Proposition~\ref{prop:uniformmillion}.

\begin{theorem}\label{th:r9slopes}
Fix integers $b,c$, not both zero, and write $D=bB+cC$.
In each line below, sum $\log p$ once per prime admitting some positive
pair satisfying the indicated system and congruence. The final column
bounds this sum as $|j|\to\infty$.
\[
\begin{array}{c|c|c}
\text{system}&\text{condition}&\text{logarithmic weight}\\ \hline
\mathrm{(i)}&D\equiv j\bmod pM'_p&O(1+|j|)\\
\mathrm{(ii)}&D\equiv j\bmod M'_p&O(1+|j|)\\
\mathrm{(ii)}&D\equiv j\bmod pM'_p&o(|j|)\\
\mathrm{(iii)}&D\equiv j\bmod M_p(S_a)&o(|j|)
\end{array}
\]
In every line the same estimate holds if the condition modulo
$M_p(S)$ is replaced by the separate conditions
$q^{b_q B+c_q C-j}=\pm1$ for $q\in S$, with arbitrary fixed integer
coefficients $b_q,c_q$. The signs may vary with the pair. A condition
modulo $p$, where imposed, still concerns $D$.

In particular, for every fixed $K>0$ there is a constant $j_0$ such
that the primes admitting a uniform pair with
\[
 j_0\le |j|\le K\sqrt p,\qquad
 D\equiv j\bmod M_p(S_a)
\]
have relative density zero. This assertion alone leaves finitely many
possible offsets $|j|<j_0$ untreated.
\end{theorem}

\begin{proof}
\emph{Step 1. The equations in characteristic zero.}
Use independent nonzero coordinates for the formal powers of each
prime to $B$ and $C$, respectively. In increasing order on $S_0$
write these as $(X,Y,Z,J)$ and $(x,z,t,w)$. Fix
$r=(-1)^C$ and $s=(-1)^{B+C}$. We study the equations over
$\overline{\mathbb Q}$, using the functions
\[
 V=-1-7z/3,\quad U=\begin{cases}(31/3+V)z-3,&a=1,\\4,&a=2,\end{cases}
 \quad C=(U-V)/8,\quad B=C+V/3.
\]
Here and below the letters $B,C$ in coefficients mean these functions.
Set $E=B+C$, $d=B-C$, and restrict to $E(3U-4)\ne0$. We can eliminate
$X$ using
\[
 T=(3U-4)/(4E),\qquad X=T/x .
\]
The restriction loses no candidates by Step 1 of
Theorem~\ref{th:mixedthin}. In the row calculations below, the letter
$A$ denotes a coefficient, with the square exponent held fixed at two.
The expansions preceding and following
\eqref{eq:r8l3}--\eqref{eq:r8l5}, before imposing the relation
between the exponents, give
\begin{align}
 0&=A+Z(D_1-14t),&
 A&=(-32+18U)T/x^2,\quad D_1=(-16-69B+3C)x/2,
 \label{eq:r9lowerone}\\
 0&=f+gt+Jt(h-21w),&
 f&=(-117-162d)Y,\quad g=(-153+54U)Y,\nonumber\\
 &&h&=(-17-90B-30C)z,\label{eq:r9lowertwo}\\
 0&=G+Hw,&
 G&=\alpha Y+\beta/x^2,\quad H=\kappa/x^3+(\delta x^2+\epsilon)Y^2,
 \label{eq:r9lowerthree}
\end{align}
where
\[
\begin{aligned}
 \alpha&=-504+270U,& \beta&=(-272-600B+240C)T^3 z,\\
 \kappa&=(-416+120U)T^3z,&
 \delta&=(-60-375B-195C)T/2,\qquad \epsilon=-28Tz^2 .
\end{aligned}
\]
In particular $f,g$ cannot vanish together. Indeed $f=0$ gives
$z=1/2$, where $U$ is $13/12$ or $4$.

For clarity we also record $\mathcal U_1$ explicitly as $I+Lv=0$,
where $v=w$ for $a=1$ and $v=t$ for $a=2$. When $a=1$,
\[
\begin{aligned}
 I&=c_0+(c_1+c_2/x)Y+c_3 x^2Y^2,&L&=c_4Y^2,\\
 c_0&=(6/25-U/10)z^5,&
 c_1&=r(904/75+2B-26C/5)Tz^4,\\
 c_2&=r(-96/25-8U/5)Tz^3,&
 c_3&=s(3416/15+18B-246C/5)z,\\
 c_4&=s(-3528/25-98U/5).
\end{aligned}
\]
For $a=2$ we have
\[
\begin{aligned}
 I&=(41/12+3d/2)z^4+r(-1/4-U/2)z^3
        +s(1685/12+23B/2-67C/2)Yz^2,\\
 L&=s(-325/4-25U/2)Y .
\end{aligned}
\]
These expressions result from the two upper equations in Step 1
of Theorem~\ref{th:mixedstrip} by replacing $Kx$ by $X$, $N/D$
there by $x^2$, and $Kx^2$ by $T$.

\emph{Step 2. Dimension bounds for the first two systems.}
We count transcendence degrees at a generic point of each irreducible
component. First consider (i). Over the field generated by $z$,
the triple $x,Y,w$ contributes at most two by
\eqref{eq:r9lowerthree}, whose coefficient $\epsilon$ is nonzero.
If $A\ne0$, then $Z$ is determined by $t$ and the pair $t,J$
contributes at most one by \eqref{eq:r9lowertwo}. If $A=0$ then
$U=16/9$, so $z$ is algebraic, and $t=D_1/14$. When $h\ne21w$
we determine $J$, leaving $Z$ free. When $h=21w$, the equation
$f+gt=0$ fixes $x$ since $g\ne0$ and $t$ is a nonzero multiple of $x$.
With $w$ also fixed, at most $Y,J,Z$ remain free. Thus (i) has
dimension at most four, and at most three over algebraic values of $z$.

For (ii) we show a bound of three, with a bound of two over
algebraic $z$. For $a=2$, $L\ne0$ and $A\ne0$. Hence $t,Z$ are
determined by $x,Y,z$. If $h\ne21w$ then $J$ is determined as well
and the bound follows from \eqref{eq:r9lowerthree}. If $h=21w$,
that same equation still imposes a nonzero constraint on $x,Y$
since $\alpha\ne0$. The free coordinate $J$ thus gives the claimed
bound. Moreover this latter case cannot have dimension three.
Indeed for transcendental $z$, $f+gt=0$ fixes $t$ over $z$.
The constant coefficient of $I+Lt$ in $Y$ is a nonzero polynomial
in $z$ (its degree is five), so $Y$ is determined. The term
$\kappa w/x^3$ now shows $x$ algebraic over $z$.

For $a=1$ we first show $x,Y,w$ contribute at most one over $z$.
When $c_4\ne0$, eliminate $w$ to obtain $LG-IH=0$. This is a
nonzero Laurent polynomial in $x,Y$. In fact its constant term
in $Y$ is $-c_0\kappa/x^3$. If $c_0=0$, then $U=12/5$ and
the coefficient $-(c_1+c_2/x)\kappa/x^3$ of $Y$ is nonzero.
If $\kappa=0$ then $U=52/15$ and the coefficient of $Y^2$
contains $c_4\beta/x^2$, the unique term of that power of $x$.
Here $\beta\ne0$ because $35z^2-140z+97=0$ has irrational
roots, whereas $-272-600B+240C=0$ at fixed rational $U$ would
force $z$ rational by its nonzero coefficient of $V$.

When $c_4=0$, $U=-36/5$ and $c_0,c_2,\kappa$ are nonzero.
The equation $I=0$ constrains $x,Y$. If $H\ne0$ this suffices.
If $H=0$ and $x$ were transcendental over $z$, we would have
\[
 Y^2=-\kappa/[x^3(\delta x^2+\epsilon)].
\]
Its right side has a pole of odd order three at zero, so cannot
be a square in $\overline{\mathbb Q}(x)$. But $I=0$ then solves
linearly for $Y$ in this field, a contradiction. Thus $x$ is
algebraic, and $I=0$ also makes $Y$ algebraic since $c_0\ne0$.
This proves the bound on the triple even if $w$ is free.

We next add $t,J,Z$. When $A\ne0$ they add at most one as before.
When $A=0$ and $h\ne21w$, only $Z$ remains free. If $A=0$
and $h=21w$, both $x,w$ are determined as above and $I+Lw=0$
makes $Y$ algebraic since $c_0\ne0$. Only $J,Z$ remain. This
proves both bounds for (ii).

We will need a further observation for a component of dimension
three when $a=1$. Then $z$ is transcendental and $h\ne21w$.
To see the latter, otherwise $w=h/21$ is fixed over $z$ and is
nonzero. If $x$ were transcendental over $z$, use the order at
$x=0$ extended to an algebraic closure of $\overline{\mathbb Q}(z,x)$,
normalized by $\operatorname{ord}(x)=1$. The order $e$ of $Y$
would make the minimum of $0,e-1,2e$ occur at least twice in
$I+Lw=0$, since $c_0,c_2,c_4w\ne0$. Thus $e=1$ or $-1$.
In \eqref{eq:r9lowerthree} the term $\kappa w/x^3$ would have
strictly smallest order, a contradiction. Hence $x,Y$ are algebraic
over $z$, and $f+gt=0$ fixes $t$, leaving at most $z,J$ free.
It follows that on any component of dimension three with $a=1$,
$t$ is transcendental over the field generated by $z,x,Y,w$.
Indeed $J,Z$ are determined after adjoining $t$.

\emph{Step 3. Two new primes.}
Write $q,Q$ for the two coordinates at eleven, in the order
$11^C,11^B$, and $l,P$ for $13^C,13^B$ when $a=1$. Dividing
$\mathcal L_6$ by $XYJ$ gives
\[
 0=C_6+Qxzw\{(-47-339B-213C)t-35q\},
\]
where
\[
\begin{aligned}
 C_6={}&X\{(-2300-2700d)+(-2300+900U)w\}\\
 &+Zx^2w\{(-575-1725B+75C)+(-875+225U)z\}.
\end{aligned}
\]
Indeed the three terms involving $Q$ come from $(j,u)=(5,0)$,
$(5,1)$ and $(6,0)$ of the lower row formula in
Theorem~\ref{th:mixedthin}. The last two coefficients combine
to $-47+9U-12ET=-35$. In all cases we solve
\[
 Qq=\lambda Q+\nu,\qquad
 \lambda=(-47-339B-213C)t/35,\qquad \nu=C_6/(35xzw).
\]

If $a=2$, the sole term of $\mathcal U_2$ involving $q$, namely
$i=2,u=1$, is
\[
 (-48400/7-6050U/7)Y^2 X^{-1}x^2z^{-8}q .
\]
Thus $q$ is determined. If the starting point of (ii) has
transcendence degree at most two, adjoining $Q$ gives at most
three. In degree three we claim $C_6\ne0$. Here $x,Y,z$ must
be independent. Otherwise $w$ could add a degree only when
$G=H=0$, forcing $Y=-\beta/(\alpha x^2)$, and then
\[
 \kappa x+(\delta x^2+\epsilon)\beta^2/\alpha^2=0
\]
by multiplication by $x^4$. Since $\kappa\ne0$, this would
make $x,Y$ algebraic over $z$ and give at most two degrees
even after adjoining $w$. We already excluded $h=21w$ in degree
three. With $x,Y,z$ independent, expand in $1/x$ over the field
of $Y,z$. We have $t$ independent of $x$, $w=-G/H=O(x^{-2})$
since $\delta\ne0$, and $Z=-A/(D_1-14t)=O(x^{-3})$. Hence
$C_6=T(-2300-2700d)/x+O(x^{-3})$ has nonzero leading coefficient.
Thus $\nu\ne0$, so $Q$ too is determined. This gives dimension at
most three on the five primes.

If $a=1$, collect $\mathcal L_7$ in powers of $P$ to get
\[
 0=C_7+PX^2YQx^2zq
 \{(-68-1113B/2-777C/2)xz-42l\}.
\]
The coefficient $-42$ is $-56+21U/2-14ET$ from the final
two terms. The other terms have the form
\[
 C_7=(-8000+4200U)X^3YZ+Q C_7'
              +(-1584+378U)X^3Y^2xzt\,Qq ,
\]
where $C_7'$ depends only on the old coordinates. To check the
grouping, the middle binomial arguments in order are
$120,330,330,792,792,1716,1716,3432$. The first term has
neither new prime, the next three involve $Q$ alone, the fifth
involves $Qq$ and the final three give the displayed bracket.
Thus $q,l$ are determined by $Q,P$ with no exceptional case.
This gives dimension at most four when the old coordinates
have transcendence degree at most two.

In degree three the last term of $\mathcal U_2$ is
\[
 (-273273/64-8281U/16)Y^2 Z^{-1}tz^{-9}l .
\]
No other term involves a new prime. Its coefficient is nonzero
since $z$ is transcendental, so $l$ is fixed. If $Q$ is algebraic
over the old coordinates, adding $P$ suffices for the claimed
bound. Otherwise substitute $Qq=\lambda Q+\nu$ into $C_7$.
The constant coefficient in $Q$ becomes
\[
 (-8000+4200U)X^3YZ+(-1584+378U)X^3Y^2xzt\,\nu .
\]
This is nonzero. Indeed $t$ is transcendental over $z,x,Y,w$
by Step 2. At $t=0$, $Z=-A/D_1$ is finite and nonzero,
$\nu$ is finite and the second term vanishes. Hence $C_7\ne0$
and the equation determines $P$. This proves a bound of four
on the six primes. In both cases the dimension in (iii) is at
most $|S_a|-2$.

\emph{Step 4. From dimension to integer divisors.}
For a chosen system let $S$ be its prime set, using $S_0$ in
(i),(ii). Send its point to the tuple of Laurent monomials
\[
       (\psi(q)^{b_q}\chi(q)^{c_q})_{q\in S},
\]
where $\psi,\chi$ denote the formal powers for $B,C$.
Append $bB+cC$ as an ordinary polynomial coordinate exactly when
the congruence modulo $p$ is imposed. Put $m$ equal to the number
of output coordinates. The closure of this image has dimension at
most the source dimension since its function field on each component
is a subfield of the source function field. Steps 2 and 3 give
dimension at most $m-1$ in the first two lines of the theorem and
at most $m-2$ in the last two.

Consequently there is a nonzero rational polynomial vanishing on
the image, and in the last two lines we can choose two coprime
ones. Indeed the equations are defined over $\mathbb Q$, and one
can obtain the image ideal by adjoining variables for inverses of
the required units and eliminating all source coordinates. Taking
the radical gives the ideal of the closure. If a nonzero polynomial
$F$ in this ideal has irreducible factors $F_i$, the ideal in
codimension at least two cannot be contained in any $(F_i)$ since
that would put an entire hypersurface in the closure. Choose an
element outside each such principal ideal and then a rational
linear combination outside all of them. The forbidden coefficient
vectors are a finite union of proper linear subspaces. This gives
the second polynomial. In the empty case use the constant one.
For each chosen polynomial some positive power belongs to the
elimination ideal. Clearing the finitely many rational denominators
in that identity shows that the relation holds at all admissible
finite-field points outside a fixed finite set of primes. This
argument does not require smooth reduction or a choice of branch.

Write $j=\eta n$ with $\eta=\pm1$, $n>0$. At a prime under
consideration the multiplicative coordinates are
$\varepsilon_q q^{\eta n}$ with fixed signs after splitting into
finitely many choices, and the optional last coordinate is $\eta n$.
Indeed $M_p(S)\mid D-j$ means exactly that $q^{2(D-j)}=1$ for
each $q\in S$. Evaluation of any nonzero relation now gives a sum
\[
            \sum_{\nu} P_\nu(n)
            \left(\prod_{q\in S}q^{\eta\nu_q}\right)^n .
\]
The bases are distinct positive rationals by unique factorization.
The term with largest base and nonzero polynomial coefficient
eventually dominates the sum of the absolute values of all other
terms. The numerator of the resulting nonzero rational number has
logarithm $O(n)$, by clearing denominators with a constant times
the $n$th power of a fixed integer. This proves the first two
bounds, including the fixed exceptional primes.

For the last two, signs and inversion are automorphisms of the
Laurent ring and $n\mapsto\eta n$ preserves polynomial
coprimality. After localizing in multiplicative coordinates the
two relations therefore have no common nonunit factor. The
embedding and unit argument in Step 6 of
Theorem~\ref{th:mixedthin} applies verbatim with the distinct primes
in $S$. The roots generate a torsion-free group of rational units
outside a fixed finite set of places, enlarged to contain the
archimedean place, the primes in $S$ and all excluded primes.
Grieve and Wang~\cite[Theorem~4.3(i)]{GWrec} thus give logarithmic
gcd $o(n)$ outside this set. Every remaining prime contributes at
least $\log p$ to it. Sum over the finite choices of $a,r,s$ and
the coordinate signs.

Finally choose $j_0$ so that the recurrences used in the last
line are nonzero on both tails. The sum of the bounds for
$j_0\le |j|\le K\sqrt X$ is $o(X)$, since
$\sum_{1\le n\le K\sqrt X}n=O_K(X)$. For primes above $\sqrt X$
divide by $\frac12\log X$ to bound their number, and add at most
$\sqrt X$ smaller primes. The prime number theorem proves the
density assertion.
\end{proof}

\begin{corollary}\label{cor:r9projection}
For each fixed $b,c$ as in Theorem~\ref{th:r9slopes}, the number
of integers in any interval of $N$ consecutive integers congruent
to some $bB+cC$ modulo $M'_p$ from system (ii) is
$O_{b,c}(1+N/\log p)$. Outside a set of primes of relative density
zero it is also
\[
 O_{b,c}\bigl(N^{3/4}+Np^{-1/5}(\log p)^{1/4}\bigr).
\]
Both assertions concern the projection, so repeated representations
of the same integer count once.
\end{corollary}
\begin{proof}
Use the second line of the theorem, specifically its nonzero
relation in four multiplicative coordinates from Step 4.
For a represented integer $e$, one of finitely many fixed
nonzero polynomials vanishes at $(2^e,3^e,5^e,7^e)$, absorbing
coordinate signs into coefficients. The determinant argument of
Corollary~\ref{cor:mixedinterval} and the translate argument of
Theorem~\ref{th:tuplebound} use exactly this hypothesis. For
negative starting points one may translate the interval by a
multiple of $p-1$ before applying them. Summing over the finite
list gives both estimates.
\end{proof}

\subsection{Two explicit strips and the remaining questions}
\begin{proposition}\label{prop:r9ratio}
For $(u,v)=(1,2)$ or $(2,1)$ there is no solution of (ii) at
$p>13$ with
\[
                 uB-vC\equiv j\bmod pM'_p,\qquad |j|\le32.
\]
In particular no uniform pair in these two strips exists for
$p\ge7$. The assertion for $7\le p\le13$ concerns uniformity
and uses Proposition~\ref{prop:fmmixed}.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:uniformmillion} assume $p>10^6$.
With $B,C$ the functions of $z$ in Step 1 above,
make $uB-vC-j$ monic by dividing by its leading coefficient,
obtaining $P_0(z)$ of degree $3-a$. For $a=2,j=-6$ both
directions give $B=-2,C=2$ at the root, contradicting $E\ne0$.
For all other cases work in the finite free algebra
\[
 \mathcal A=\mathbb Q[z,x,Y]/
   (P_0(z),\ x^3-T^u/K,\ Y^u-L_3 z^v),
 \qquad (K,L_3,M,W)=(\pm2^j,\pm3^j,\pm5^j,\pm7^j).
\]
The four signs are independent in this enlarged test. The defining
relations follow from $Xx=T$, $X^u=Kx^v$ and $u+v=3$.
The remaining powers satisfy $Z^u=Mt^v$ and $J^u=Ww^v$.
Compute $T$ and $T^{-1}$ modulo $P_0$ by the Euclidean algorithm,
then $x^{-1}=Kx^2T^{-u}$. The certificate checks that all needed
inverses exist and their coefficient denominators, as well as those
for the monic polynomial, have no prime factor above $10^6$.

First form an element $R$ of this algebra,
\[
 R=\begin{cases}
 LG-IH,&a=1,\\
 (-A)^u L^3-M(-I)^v(D_1L+14I)^u,&a=2 .
 \end{cases}
\]
At a solution it vanishes. The first equation eliminates $w$.
For the second raise $-A=Z(D_1-14t)$ to the power $u$, replace
$Z^u$ by $Mt^v$, multiply by $L^{u+v}$ and use $Lt=-I$.

For an independent element put $m_0=gH$, $m_1=hH+21G$,
$F=fH$ and $m=m_0+m_1J$. Multiplication of
\eqref{eq:r9lowertwo} by $H$ and use of $Hw=-G$ give
$mt=-F$ and $H^vJ^u=W(-G)^v$. Thus
\[
       (-A)^u m^3-M(-F)^v(D_1m+14F)^u=0 .
\]
For $u=1$ put $m'=m_0H^v+m_1W(-G)^v$ and $l'=-FH^v$.
Multiplying by $H^{3v}$ gives the vanishing element
\[
       R'=-A(m')^3-M(l')^v(D_1m'-14l').
\]
For $u=2$ expand the cubic in $J$ above as
$\sum_{i=0}^3p_iJ^i$. Multiplication by $H$ and use of
$HJ^2=-WG$ give $(Hp_0-WGp_2)+(Hp_1-WGp_3)J=0$.
Squaring after moving the linear term to the right and multiplying
once more by $H$ gives
\[
        R'=H(Hp_0-WGp_2)^2+WG(Hp_1-WGp_3)^2 .
\]
No inversion of $H,L$ or $m$ occurs.

Take norms as determinants of multiplication. If an element
vanishes under a homomorphism to $\mathbb F_p$ after reduction,
its multiplication map has image in a proper kernel, so the norm
numerator is divisible by $p$. For $u=2$ first multiply by the
conjugate under $Y\mapsto-Y$. For $u=1$ substitute $Y=L_3z^v$.
For the resulting $a_0+a_1x+a_2x^2$, writing $k=T^u/K$, take
\[
 \det\begin{pmatrix}a_0&ka_2&ka_1\\a_1&a_0&ka_2\\a_2&a_1&a_0\end{pmatrix}
 =a_0^3+ka_1^3+k^2a_2^3-3ka_0a_1a_2.
\]
The final norm is the resultant of $P_0$ with this expression.
These formulas hold also for repeated roots.

For fixed $a,j,u,v,K,L_3$ and the sign of $M$ when $a=2$,
multiply the four absolute norm numerators of $R$ over $r,s$.
Strip all factors at most $10\,000$ by repeated division by
the gcd with $10\,000!$. For each remaining sign choice of
$M,W$, take the gcd of this stripped product with the norm
numerator of $R'$. The complete list of results exceeding one is
\[
\begin{array}{c|r|cc|rrrr|r}
a&j&u&v&\operatorname{sgn} K&\operatorname{sgn} L_3&
 \operatorname{sgn} M&\operatorname{sgn} W&\gcd\\ \hline
1&-21&1&2&-1&-1&-1&-1&13339\\
1&-19&2&1&-1&1&-1&1&13033\\
2&29&2&1&1&-1&-1&-1&12809
\end{array}
\]
No gcd is zero. All three values are below $10^6$, as required.
The exact calculation is in \texttt{rational\_lines.py} and its
transcript \texttt{rational\_lines.txt}.
\end{proof}

\begin{conjecture}[The edge and five lower rows]\label{conj:r9edge}
For $A=2$, $B,C>0$ and every prime $p\ge7$, there is no pair
satisfying \eqref{eq:fmm1}--\eqref{eq:fmm2} and $4Q_m=0$ for
$1\le m\le5$ in $\mathbb F_p$.
\end{conjecture}

\begin{conjecture}[Uniform cancellation in the mixed square case]
\label{conj:r9uniform}
For primes $p\ge5$ and exponents $A=2$ and $B,C>0$, uniform cancellation occurs precisely when $p=5$ and
$(B,C)\equiv(3,9),(8,11),(13,8)\pmod{20}$.
\end{conjecture}
The first conjecture implies the second by
Propositions~\ref{prop:fmmixed} and~\ref{prop:uniformmillion}.
Theorem~6.8\,\cite{P06} requires all rows $1\le m<p$ for its
equivalence. A solution passing the shorter test at some $p\ge7$
would therefore disprove the first conjecture, and its remaining
rows would still have to be tested to decide the second.

\section{A bound in arbitrary translated squares from three rows}
\label{sec:lowerbox}

We now discard both upper edges. This tests the amount of information
in the small values of $m$ alone. For $p>5$ call a point
$(b,c)\in\Z^2$ admissible through $r<p$ if some positive
$B\equiv b$, $C\equiv c\bmod (p-1)$ satisfy $Q_1=\cdots=Q_r=0$
for $A=2$. The two residues $B,C\bmod p$ are free before the
equations are imposed. This freedom is essential. We count points
of the exponent lattice, once each, regardless of the number of
linear lifts.

\begin{theorem}\label{th:threebox}
In a rectangle of $M$ by $N$ consecutive integers, the number of
points admissible through three is at most
\[
       K(1+M/\log p)(1+N/\log p)
\]
for an absolute constant $K$. For every fixed $0<\delta<1/17$,
outside a set of primes of relative density zero, the same bound
holds with $p^\delta$ in place of $\log p$, with a possibly
different constant. Both assertions hold simultaneously for all
translations and sizes of the rectangle. In particular, at most
a bounded number of points survive in a square of side
$\lfloor\log p\rfloor$.
\end{theorem}

\begin{proof}
\emph{Step 1. Eliminating the linear residues without dividing by
a possibly zero element.}
In $\F_p$ put
\[
 X=2^{b+c},\quad z=3^c,\quad t=4(2/5)^b,\quad
 g=4^c,\quad h=10^c,\quad D=12(X-3),\quad e=7z-9 .
\]
Use $E,V$ from Proposition~\ref{prop:fmmixed}, so $U=4E-V/3$.
Its computation uses only the first two rows up to
\eqref{eq:fmm1}. It gives
\[
       V=-1-7z/3,\qquad DE=-3V-12=e .
\]
For transparency, the third row before using $XE=3E-V/4-1$
is
\begin{align*}
 4Q_3={}&4^b(2592E-216V-1152)
           +10^bg(-594E-216V-288)\\
        &+10^bh(648E-54V-720)-216EX\,10^bh .
\end{align*}
These four terms group the binomial bases $(4,1),(10,4)$,
$(10,10),(20,20)$ in the row formula. The coefficient of
$10^bh$ becomes $648E-54V-720-216(3E-V/4-1)=-504$.
Divide by $18\cdot10^b$ and substitute $V$ to obtain
\[
 FE+G=0,\qquad F=36t-33g,\quad
 G=t(7z-13)+g(28z-4)-28h .
\]
Eliminate $E$ by taking $D(FE+G)-F(DE-e)$. In particular
$DG+Fe=0$ even if $D=0$. Collecting the terms gives
\begin{align}
 0={}&(2^bt)\,12\cdot2^c(7z-13)
 +2^b\,12\cdot2^c\{g(28z-4)-28h\}\notag\\
 &+144t+g(441-1239z)+1008h .\label{eq:ninechars}
\end{align}
The last three terms follow from $36t(13-9)=144t$ and
$-36(28z-4)-33(7z-9)=441-1239z$.

\emph{Step 2. A uniform characteristic-zero bound.}
Write the right side as $\sum_{j=1}^9 a_j\chi_j(b,c)$, with
$\chi_j(b,c)=r_j^b s_j^c$. The data in order are
\[
\begin{array}{c|rrrrrrrrr}
 j&1&2&3&4&5&6&7&8&9\\ \hline
 r_j&4/5&4/5&2&2&2&2/5&1&1&1\\
 s_j&6&2&24&8&20&1&4&12&10\\
 a_j&336&-624&336&-48&-336&576&441&-1239&1008 .
\end{array}
\]
For each nonzero $(u,v)\in\Z^2$ there is an index whose
value $\chi_j(u,v)$ occurs just once. If $v=0$, use $j=6$.
If $v\ne0$, the 3-adic valuation of the first value is $v$,
so the only possible matches are $j=3,8$. Comparing the
5-adic valuations forces $u=0$ in either case. The numbers
$6^v,24^v,12^v$ are then distinct.

Take \emph{any} nonzero rational coefficients $d_j$. We claim
that $\sum_jd_j\chi_j(u,v)=0$ has at most $K_0$ integer solutions,
independently of the coefficients. At a solution, partition the
nine indices into minimal vanishing subsums by successively
removing an inclusion-minimal nonempty zero sum. Each block has
size at least two. In a block $I$ choose $i\in I$ and divide by
$-d_i\chi_i$. This yields
\[
       \sum_{j\in I\setminus\{i\}}
            (-d_j/d_i)(\chi_j/\chi_i)(u,v)=1 .
\]
No nonempty subsum on the left vanishes. The tuple of ratios
lies in the subgroup generated by its values at $(1,0),(0,1)$,
of rank at most two. The uniform unit-equation theorem
\cite[Theorem~1.1]{ESSunits}, applied over $\overline{\mathbb Q}$,
bounds the number of possible tuples by a function of $|I|$
alone. For a block of size two the single ratio is prescribed.
For a fixed partition, the tuples of all blocks together determine
$(u,v)$ uniquely. Indeed two solutions with the same tuples
would give, on subtraction of the exponent vectors, equal
character values within each block, contradicting the singleton
property for a nonzero difference. Multiply the bounds over the
blocks and sum over the finitely many partitions. This proves
the claim, including solutions with proper vanishing subsums.

\emph{Step 3. Lifting the support of a relation.}
In a square with lower corner $(b_0,c_0)$ and offsets
$0\le u,v<J$, take the matrix with rows
$(\chi_j(u,v))_{j=1}^9$ at the admissible offsets. Its reduction
has a kernel vector of full support, namely
$(a_j\chi_j(b_0,c_0))_j$, once we omit the fixed primes dividing
any coefficient or base numerator or denominator.
Multiplying each row by $5^u$ makes all entries integers of
size at most $240^J$. Thus every square minor of order at most
nine has absolute value at most $9!\,240^{9J}$.
For $J=\lfloor(\log p)/(18\log240)\rfloor$ and $p$
sufficiently large this is less than $p$.
Consequently all column submatrices have the same ranks over
$\mathbb Q$ and $\F_p$.

For each $j$ deleting column $j$ preserves the rank modulo $p$,
since the displayed relation expresses column $j$ in terms of
the others. The same holds over $\mathbb Q$. Hence the rational
kernel contains a vector nonzero in coordinate $j$ for every
$j$, possibly different vectors. Their linear combination with
coefficients $1,T,\ldots,T^8$ has each coordinate a nonzero
polynomial in $T$. Choose a rational $T$ avoiding their finitely
many roots. This gives one full-support relation, so Step 2
bounds the number of rows by $K_0$. Tiling the rectangle and
enlarging the constant at the finitely many omitted primes
proves the first bound.

\emph{Step 4. Larger squares at almost all primes.}
Fix a dyadic range $P<p\le2P$ and take
$J=\lceil(2P)^\delta\rceil$. For each minor of order $k\le9$
subtract the offset of its first row from every offset. This
divides each column by a fixed rational unit at $p$ and leaves
the first row all ones. There are $O(J^{2(k-1)})$ possible
normalized minors, including the choice of columns. The
differences now lie in $(-J,J)^2$. Clearing powers of $2,3,5$
in each row makes the determinants integral with logarithmic
absolute value $O(J)$ when nonzero. For instance, multiplying
each row by $30^{6J}$ clears all denominators since the bases
have no other prime divisors and their individual valuations
have absolute value at most four.
Each nonzero integer so obtained excludes at most $O(J/\log P)$
primes in the dyadic range. In total we exclude
\[
        O(J^{17}/\log P)=o(P/\log P)
\]
primes. At every other prime Step 3 applies to \emph{all} squares
of this side. Tiling again and summing the exceptional counts
over dyadic ranges proves the second assertion by the prime
number theorem.
\end{proof}

\subsection{The shortest test with no edge condition in a finite range}
\label{sec:lowercertificate}

\begin{proposition}\label{prop:sixrows}
For $7\le p\le65\,000$ and $A=2$, no positive $B,C$ satisfy
$Q_1=\cdots=Q_6=0$. The complete list of classes modulo $p(p-1)$
satisfying the first five equations is
\[
\begin{array}{r|rr|rr|rr}
 p&B&C& B\bmod p&C\bmod p& Q_6& U-U_{\rm edge}\\ \hline
 79&5219&1416&5&73&33&10\\
 1901&2918149&699221&114&1554&1741&504
\end{array}
\]
Here $U_{\rm edge}$ is the right side of~\eqref{eq:fmm2}.
Thus five initial rows alone cannot replace the uniformity test.
Both classes are excluded by the edge.
\end{proposition}

\begin{proof}
Use $1\le b,c\le p-1$ and write $B_0,C_0$ for the residues
modulo $p$ in $[0,p-1]$. The positive representatives are
\[
 B=b+(p-1)((b-B_0)\bmod p),\qquad
 C=c+(p-1)((c-C_0)\bmod p).
\]
Indeed they have both required reductions and are at most
$p(p-1)$. Even on a zero binomial base the power is correct
because its representative exponent is positive.

With the notation of Theorem~\ref{th:threebox} the first two
rows determine $V$ and impose $DE=e$. For $p\ge11$ discard
nonzeros in~\eqref{eq:ninechars}. If $D=0$ keep exactly the
cases with $e=0$ for the direct test. If $D\ne0$ use
\begin{align*}
 \frac{4Q_4}{64}
 &=15^b\big[-54V-117+(216E-18V-153)5^c\big]\\
 &\quad+35^b\big[-(60E+10V+17)15^c
           +(24E-2V-29-8XE)35^c\big].
\end{align*}
The last coefficient is $-21$ because $XE=3E-V/4-1$.
Multiplying by $D$ replaces $DE$ by $e$ and avoids division.
Discard every nonzero result.

For each remaining pair set
$B_0=(3E+V)/6$, $C_0=(3E-V)/6$. Each row $4Q_m$ at these
residues is affine in $E$. Evaluate it at $0$ and $1$,
writing its constant and slope as $a_m$ and $d_m$. A zero slope
with $a_m\ne0$ rejects the pair. Each nonzero slope requires
$E=-a_m/d_m$. The requirements for $1\le m\le4$ must agree.
If all four equations vanish identically, retain all $p$ values.
This rule covers the singular branch too. At $5,7$ apply this
affine test directly to every power pair. Finally evaluate the
original successive rows until the first failure or $p-1$.
The counts include the three complete classes at five. The first
column bounds the prime. The next two count the classes that
pass through the indicated row or finish earlier at $p-1$.
\[
 \begin{array}{r|r|r}
 \text{limit}&\text{four}&\text{five or complete}\\ \hline
 100&25&4\\
 1\,000&173&4\\
 2\,000&324&5\\
 10\,000&1297&5\\
 30\,000&3302&5\\
 65\,000&6566&5
 \end{array}
\]
The number of power pairs, including the two small primes, is
$\sum_{5\le p\le65000}(p-1)^2=8\,472\,314\,096\,032$.
The device returned $11\,889$ pairs before the affine test,
including $5327$ with $D=0$. The program \texttt{six.py} in
\texttt{additional\_checks} uses a 64-bit output counter, which
cannot overflow even if every pair passes, and verifies that
the capacity of $100\,000$ entries was respected.

For the modular multiplications use the high half of the product
with $\lfloor2^{32}/p\rfloor$, exactly as in
Proposition~\ref{prop:uniformmillion} with $32$ instead of $64$.
In~\eqref{eq:ninechars} reduce the first product before adding
the second. The unreduced sum is bounded by $p^2+146p<2^{32}$.
The other unreduced inputs to the reduction are bounded by the
larger of $p^2$ and $2300p+500$, also below $2^{32}$.
A separate CPU implementation in \texttt{direct.cpp} evaluates
the uncontracted third and fourth rows through $10\,000$,
using a table of inverses. Its sorted list after the direct
affine test has the same SHA-256 digest as the device list at
every recorded cutoff through $10\,000$. The program
\texttt{verify\_six.py} checks those digests and recomputes the
displayed residues with the actual positive exponents.
\end{proof}

\begin{conjecture}[Six lower rows]\label{conj:lower6}
For every prime $p\ge7$ and all positive $B,C$ with $A=2$,
at least one of $Q_1,\ldots,Q_6$ is nonzero in $\F_p$.
\end{conjecture}
This would exclude every unrestricted uniform case above five
by Theorem~6.8\,\cite{P06}. It would do so with the shortest
possible initial segment of rows. The two five-row examples
prove the minimality assertion independently of the conjecture.

\subsection{A bound on each horizontal line from three lower rows}
\label{sec:fibre10}

\begin{theorem}\label{th:fibre10}
For $p\ge7$ put
\[
 T=|\langle2,5\rangle|\quad\text{in }\F_p^\times,\qquad
 R=\min_{u\in\{2,\,2/5,\,5\}}\operatorname{ord}_p(u).
\]
For each $c$ and any interval of $M\ge1$ consecutive values
of $b$, the number of points admissible through three is at most
\[
 \max\left\{
   2\lceil M/R\rceil,\
   \left\lceil M/T\right\rceil
   \left\lfloor\frac{1+\sqrt{1+16(\min(M,T)-1)}}{2}\right\rfloor
       \right\}.
\]
On one complete period of length $T$ the $16$ can be replaced
by $8$. Outside a set of primes of relative density zero,
uniformly in $c$ the count over $1\le b\le p-1$
is $O(p^{2/3}\sqrt{\log p})$. Over a full exponent square it
is $O(p^{5/3}\sqrt{\log p})$.
\end{theorem}
\begin{proof}
\emph{Step 1. Reduction to a bilinear curve.}
Put $x=2^b$, $y=(2/5)^b$. These pairs have period $T$ and are
distinct within a period. Indeed the least common multiple of
the orders of $2$ and $2/5$ equals $T$ since $\F_p^\times$
is cyclic and $5=2/(2/5)$.
By~\eqref{eq:ninechars} each admissible point lies on
$P(x,y)=Axy+Bx+Cy+D=0$, where, locally in this proof,
\[
 \begin{aligned}
 A&=48\cdot2^c(7z-13),& B&=12\cdot2^c\{g(28z-4)-28h\},\\
 C&=576,& D&=g(441-1239z)+1008h.
 \end{aligned}
\]
In particular $C\ne0$. If $AD=BC$, then
$P=(Ax+C)(y+D/C)$. Each nonempty component in the torus
requires a fixed value of $2^b$ or of $(2/5)^b$, giving at
most $2\lceil M/R\rceil$ points. If $AD\ne BC$ and only two
terms occur, they must be $Bx+Cy$, prescribing $5^b$.
This includes every case with fewer than three terms.

\emph{Step 2. Differences for the remaining curves.}
Assume $AD\ne BC$ and at least three terms occur. The
polynomials $Ax+C$ and $Bx+D$ are coprime, and $Ax+C$ cannot
vanish at a solution. For a difference $d\not\equiv0\bmod T$
write $u=2^d$, $v=(2/5)^d$. Two solutions separated by $d$
require $P(x,y)=P(ux,vy)=0$. Substitution of
$y=-(Bx+D)/(Ax+C)$ gives
\[
    (Bux+D)(Ax+C)-v(Aux+C)(Bx+D)=0 .
\]
If the polynomial on the left vanished identically the two
reduced rational functions would coincide, so the two pairs
of coprime numerator and denominator polynomials would be
proportional by a constant. Thus $P(ux,vy)$ would be
proportional to $P(x,y)$. The factors on its four monomials
are $uv,u,v,1$. Any three of them being equal forces $u=v=1$,
contrary to the choice of $d$. The polynomial has degree at
most two, so at most two starting residues modulo $T$ occur
for each difference, since each root $x$ determines $y$.

For an interval of length $L\le T$ containing $q$ solutions,
count increasing pairs by their positive differences. This gives
$q(q-1)/2\le2(L-1)$. For a full period, count ordered pairs
by their nonzero differences modulo $T$ to get
$q(q-1)\le2(T-1)$. Solving the quadratic inequalities and
partitioning an interval into pieces of length at most $T$
gives the claimed bounds.

\emph{Step 3. The order estimates.}
For primes $P_0<p\le2P_0$ choose
$H=\lfloor P_0^{1/3}/\sqrt{\log P_0}\rfloor$.
If $T<(H+1)^2$, two of the residues $2^i5^j$ with
$0\le i,j\le H$ coincide. Subtracting their exponent vectors
gives a nonzero pair $(s,t)$ with both absolute values at most
$H$. The numerator of $2^s5^t-1$ is nonzero by unique
factorization and has logarithmic size $O(H)$. There are
$O(H^2)$ possible differences. The product therefore has
at most $O(H^3/\log P_0)$ distinct prime divisors in the
dyadic interval. Similarly, for
$K=\lfloor P_0^{1/2}/\log P_0\rfloor$, multiply the nonzero
numerators of $u^j-1$ for the three bases defining $R$ and
$1\le j\le K$. Its logarithmic size is $O(K^2)$.
Both excluded counts are $o(P_0/\log P_0)$. Dyadic summation
and the prime number theorem give the density assertion.
For all remaining primes
\[
 T\gg p^{2/3}/\log p,\qquad R\gg p^{1/2}/\log p.
\]
Since $T\mid p-1$, the period estimate gives
$O(p/\sqrt T+p/R)=O(p^{2/3}\sqrt{\log p})$.
Summing over $c$ finishes the proof.
\end{proof}

This counts exponent pairs before the later row tests. In
particular a bound of smaller order than the area does not
exclude a single exceptional class.

\section{A two-dimensional projection from the next rows}
\label{sec:r10dimension}

We keep the square exponent $A=2$ and the notation of
Theorem~\ref{th:r9slopes}. We use only the four prime bases
$S_0=\{2,3,5,7\}$ in the conclusions. Additional primes will
serve as auxiliary coordinates in the proof.

\begin{theorem}\label{th:r10dimension}
Add to system (ii) the following necessary conditions, calling the
result system (iv).
\[
\begin{array}{c|cc}
 a & \text{lower rows}&\text{upper rows}\\\hline
 1&\mathcal L_6,\ldots,\mathcal L_8&\mathcal U_2,\ldots,\mathcal U_4\\
 2&\mathcal L_6,\ldots,\mathcal L_{13}&\mathcal U_2,\ldots,\mathcal U_4
\end{array}
\]
These conditions hold at every uniform pair for $p> 100$.
In characteristic zero, for each choice of signs, the Zariski closure
of the projection of (iv) onto $(X,Y,Z,J,x,z,t,w)$ has dimension
at most two.

Consequently the final $o(|j|)$ estimate of
Theorem~\ref{th:r9slopes} holds for system (iv) with $M'_p$ alone.
This includes the version with separate coefficients $b_q,c_q$
at each of the four primes. With \emph{any three} of the four
primes in the separate conditions the bound is $O(1+|j|)$
for sufficiently large $|j|$.
\end{theorem}

\begin{proof}
\emph{Step 1. Normalization and the only dimensions to exclude.}
Use the row formula of Step 2 of Theorem~\ref{th:mixedthin}.
In the upper row of index $r$ put $k=a-1-r$, $l=-a/3$, $m=2l+k$.
The first index is $i_0=\lfloor k/2\rfloor$. Start both ratios
$H_i,K_i$ at one at $i_0$, by taking successive products from
$i_0$ to $i-1$. For each row divide out the first multiplicative
monomial, leaving its scalar coefficient in place. Thus if the
two arguments at term $i$ are $u_i,v_i$, replace them by
$u_i/u_{\rm first},v_i/v_{\rm first}$, with the first term taken
in increasing lexicographic order of the indices. Write $L_m,U_r$
for these normalized rows. The common factors are units.
The bounds in that row formula hold through $r=4$ for $p>100$.
Indeed before reduction $l=(p-a)/3>32$, $-2\le i\le4$,
$l+i<2l+k$, $2(l+i)+1<p$ and $m+l+i\le p-1$.
Also $2m<p$ for each of our lower rows.

Work at a generic point of an irreducible component of the full
system. Suppose the eight indicated coordinates generate a field of
transcendence degree three, the maximum allowed by Step 2 of
Theorem~\ref{th:r9slopes}. That proof gives transcendental $z$,
$h\ne21w$ and $A\ne0$ in \eqref{eq:r9lowerone}. Thus $Z,J$ are
determined by $x,Y,z,t,w$. We set
$\tau=(-1)^B$, $\rho=(-1)^C$, so $r=\rho$, $s=\tau\rho$
in the earlier coefficient formulas.

For $a=2$, Step 3 of the same theorem gives algebraic independence
of $x,Y,z$. Recover $t,w,Z,J$ successively from $U_1,L_5,L_3,L_4$.
For $a=1$, $t$ is transcendental over the field of $z,x,Y,w$.
Here $x$ is transcendental over $z$ because otherwise the equation
$LG-IH=0$ in Step 2, with nonzero constant term $-c_0\kappa/x^3$,
would make $Y$ algebraic over $z$, and $w=-I/L$ would be algebraic
as well. Thus $x,z,t$ are independent.

We shall test identities in these rational function fields by reduction
at a single auxiliary prime. In the first progression there is also
a quartic extension to consider. Write
\[
 L_5=g_5+h_5w,\qquad U_1=i_1+l_1w,\qquad
 F(Y)=Y(l_1g_5-i_1h_5)\quad (a=1).
\]
This has the same nonzero roots as $LG-IH$. In fact the normalized
$L_5$ has exponents $0,-1,1$ of $Y$ and the normalized $U_1$ has
exponents $0,1,2$. The degree of $F$ is at most four and the certificate
below proves equality. In the field at our point $F(Y)=0$.
We recover $w$ from $U_1$, then $Z,J$ from $L_3,L_4$.

\emph{Step 2. The additional prime coordinates.}
Write $(P_i,q_i)$ for the values of $(\psi,\chi)$ at the $i$th
prime in $(11,13,17,19,23)$. Factor the normalized arguments
and collect only the new variables in each row. The following
table gives the possible monomials after the preceding lines of
the same progression have been used. In the last three lines
for $a=1$ we retain $P_1,q_1,P_2$ simultaneously.
\[
\begin{array}{c|l|l}
a&\text{row}&\text{monomials}\\\hline
1&U_2,\ U_3 & 1,q_2\quad\text{and}\quad 1,q_4\\
 &L_6,\ U_4&1,P_1,P_1q_1\quad\text{and}\quad1,q_1,q_1/P_1\\
 &L_7&1,P_1,P_1q_1,P_2P_1q_1\\
 &L_8&1,P_2,P_2q_1\\ \hline
2&U_2,\ U_3,\ U_4&1,q_1\quad\text{then}\quad1,q_3
                         \quad\text{then}\quad1,q_5\\
 &L_6&1,P_1\\
 &L_7,\ L_8&1,P_2,P_2q_2\\
 &L_9&1,P_3\\
 &L_{10},\ L_{11}&1,P_4,P_4q_4\\
 &L_{12}&1,P_5\\
 &L_{13}&1
\end{array}
\]
For instance in $U_4$ for $a=1$ the list of new factors is
$1$, eight copies of $q_1$, two copies of $q_1q_2$, then
$q_2q_4,q_1q_2q_4/P_1,q_1q_4/P_1$. The first two upper rows
in the table determine $q_2,q_4$. For $a=2$, the list for $L_{11}$
before substitution is
\[
 1,\ P_3,\ (P_3q_2)^{[3]},\ P_3P_4q_2,\
 (P_3P_4q_2q_3)^{[2]},\ (P_3P_4q_2q_3q_4)^{[4]},
\]
where brackets denote repetitions. The factor $P_1q_1$ common
to the original terms was removed at normalization.
For every entry of the table one may reproduce the list by
dividing numerator and denominator of each normalized argument
by $2,3,5,7$ repeatedly, then recording the valuations of the
remaining factors at the five new primes. The computation below
also checks that these exhaust the prime support.

For $a=2$, each single linear equation $d+eQ=0$ gives $Q=-d/e$.
For each paired row write
\[
 d+eP+fPq=0,\qquad g+lP+mPq=0.
\]
Subtracting the appropriate multiples gives
\[
 P=\frac{fg-dm}{em-fl},\qquad
 q=\frac{dl-eg}{P(em-fl)}.
\]
For reproducibility, if the first row function is $R(P,q)$,
then $f=R(1,2)-R(1,1)$, $d=2R(1,1)-R(2,1)$ and
$e=R(1,1)-d-f$. Each divisor used in the recovery and
the final residual $L_{13}$ is a rational function of $x,z,Y$.
Here are their nonvanishing witnesses at $(x,z,Y)=(2,3,5)$
modulo $1009$. The full list of recovered coordinates is in
\texttt{dimension\_two.txt}.
\[
\begin{array}{cc|rrrrr|r}
 \tau&\rho&P_1&P_2&P_3&P_4&P_5&L_{13}\\\hline
 +&+&222&63&457&662&676&280\\
 +&-&825&420&732&308&864&162\\
 -&+&749&962&127&364&243&639\\
 -&-&553&46&986&625&493&400
\end{array}
\]
All divisions succeed. Nonvanishing in this specialization implies
nonvanishing over the rational function field. Algebraic independence
therefore excludes transcendence degree three in this case.

\emph{Step 3. The four branches for $a=1$.}
Put $P=P_1$, $q=q_1$. After determining $q_2,q_4$, write the
other rows in the form
\[
\begin{aligned}
 L_6&=d+eP+fPq,& U_4&=u+vq+w_0q/P,\\
 L_7&=d_0+d_1P+d_2Pq+d_3P_2Pq,&
 L_8&=e_0+e_1P_2+e_2P_2q .
\end{aligned}
\]
Here $f$ is nonzero by the explicit sixth row in
Theorem~\ref{th:r9slopes}. Put $N(P)=-(d+eP)/f=Pq$.
Multiply $U_4$ by $P^2$ and take the determinant of the two
linear equations in $P_2$, multiplied by $P$. The resulting
two necessary equations are quadratics of degree at most two,
\[
\begin{aligned}
 F_1(P)&=uP^2+(vP+w_0)N(P)=0,\\
 F_2(P)&=(d_0+d_1P+d_2N(P))(e_1P+e_2N(P))-e_0d_3PN(P)=0 .
\end{aligned}
\]
These operations require no nonvanishing assumption on the two
coefficients of $P_2$. For coefficients in descending order
$(a_2,a_1,a_0)$ and $(b_2,b_1,b_0)$, respectively, take
\[
 \mathcal R=\det\begin{pmatrix}
 a_2&a_1&a_0&0\\0&a_2&a_1&a_0\\
 b_2&b_1&b_0&0\\0&b_2&b_1&b_0
 \end{pmatrix}.
\]
A common root forces $\mathcal R=0$ by multiplication by
$(P^3,P^2,P,1)^{\rm t}$.

At $z=3,t=5$ in $\F_{1009}$ the following computations give
the four distinct roots of $F$ and $\mathcal R$ in matching order.
\[
\begin{array}{cc|r|r|rrrr|rrrr}
 \tau&\rho&x&[Y^4]F&\multicolumn{4}{c|}{Y}
                      &\multicolumn{4}{c}{\mathcal R}\\ \hline
 +&+&21&622&326&818&870&922&401&672&176&711\\
 +&-&52&55&222&528&542&850&764&542&709&987\\
 -&+&5&775&458&511&601&696&543&614&498&219\\
 -&-&10&596&58&303&836&983&750&648&695&130
\end{array}
\]
For a direct check use $R(2)-R(1)$ for each linear coefficient
and $2R(1)-R(2)$ for its constant term. For a polynomial of
degree at most $d$ use samples at $1,\ldots,d+1$, multiplying
sample $i$ by $\prod_{j\ne i}(y-j)/(i-j)$ and summing.
This gives $F$ from five values and each $F_i$ from three.
The program \texttt{dimension\_two.py} generates all rows from
the binomial ratios and checks this table.

To see why every branch is covered, divide $F$ by its leading
coefficient and use the free algebra with basis $1,Y,Y^2,Y^3$
over $\mathbb Q(x,z,t)$. Start over the localized integer
polynomial ring permitting precisely the scalar inversions needed
at the displayed specialization. Multiplication by each successive
divisor in the algebra has determinant equal after specialization
to the product of its four values, by the Chinese remainder theorem.
These products are nonzero, so the inverses exist after localization
at those determinants, by the adjugate formula. The same argument
applied last to $\mathcal R$ makes it a unit over the rational
function field. A unit cannot vanish in any field quotient.
This excludes degree three even if the quartic is reducible.

\emph{Step 4. Divisibility estimates.}
A monomial projection of these eight coordinates to four
coordinates has image of dimension at most two. Step 4 of
Theorem~\ref{th:r9slopes} gives two coprime rational relations
in the four coordinates with valid reductions outside finitely
many primes, and the same logarithmic gcd estimate follows.
With any three coordinates it gives at least one relation,
which suffices for the linear logarithmic weight bound on the
two tails.
\end{proof}

\subsection{Projection intervals and moments of the joint count}
\label{sec:r10moments}

\begin{theorem}\label{th:r10moments}
Fix integers $b,c$, not both zero, and let $D=bB+cC$.
Take $X$ sufficiently large and $1\le T\le X^{4/15}$. Apart from
$O_{b,c}(X T^{-15/4}/\log X)$ primes in $(X/2,X]$, the number of
integers in any interval of $N$ consecutive integers congruent modulo
$M'_p$ to some $D$ from (iv) is
\[
             O_{b,c}\bigl(N^{2/3}+TN X^{-4/15}\bigr).
\]
The exceptional set is independent of the length and translation
of the interval. The joint number $J_p$ of uniform pairs of
classes satisfies
\[
 \#\{X/2<p\le X:J_p>C_0 T X^{11/15}\}
           \ll X T^{-15/4}/\log X
\]
for an absolute $C_0$. In particular, for every real $0<\sigma<15/4$,
\[
 \frac{1}{\pi(X)}\sum_{13<p\le X} J_p^\sigma
               \ll_\sigma X^{11\sigma/15}.
\]
At $\sigma=15/4$ the same upper bound holds with one extra
factor $\log X$. For any function $\omega(p)\to\infty$, outside
a set of primes of relative density zero one has
$J_p\ll p^{11/15}\omega(p)$.
\end{theorem}

\begin{proof}
\emph{Step 1. A quantitative exceptional set.}
From the proof of Theorem~\ref{th:r10dimension}, two coprime
polynomials vanish on the projected points with coordinates
$(2^D,3^D,5^D,7^D)$. Translating $D$ by a multiple of $M'_p$
changes only signs. There are finitely many sign choices.
The corresponding loci have dimension at most two and bounded
total degree outside a finite set of primes. Indeed coprimality
over $\mathbb Q$ persists over its algebraic closure, since the
product of the distinct conjugates of a common irreducible factor,
normalized to have leading coefficient one, would give a rational
common factor. For reduction one can take a Gr\"obner basis of
the ideal of the pair with any fixed degree-compatible order.
Away from the primes dividing the finitely many denominators
in the two ideal containments and the reductions of the
$S$-polynomials, the same monic leading terms give the same
dimension. The degree bound follows from B\'ezout.

Write $\gamma=(2,3,5,7)$ and $H=X^{4/15}/T\ge1$. As in
Theorem~\ref{th:tuplebound}, fix a sufficiently large degree
bound for every intersection used in the proof. For each list
of $r$ independent vectors in $\Z^4$ within this bound,
$r=2,3,4$, require the least common multiple of the orders of the
corresponding $\gamma^{v_i}$ to be at least $H^{r-1}$.
If this fails, take $k=\lfloor H^{(r-1)/r}\rfloor$. The
$(k+1)^r$ products of the powers with exponents from $0$ to
$k$ lie in a cyclic group of order less than $H^{r-1}$. Thus
two coincide. For their difference of exponents the resulting
rational product differs from one by a nonzero rational number
whose numerator has logarithm $O(k)$. There are $O(k^r)$
possible differences. Each offending prime contributes at least
$\log(X/2)$, so their count over all the lists is
\[
 \ll \frac{1}{\log X}\sum_{r=2}^4 H^{(r-1)(r+1)/r}
 \ll \frac{H^{15/4}}{\log X}
 =\frac{X T^{-15/4}}{\log X}.
\]
The finite exclusions were removed by taking $X$ large.

\emph{Step 2. Incidence estimate.}
Apply Steps 2 and 3 of Theorem~\ref{th:tuplebound} with
$L_r=H^{r-1}$. To give the precise substitution, a component of
dimension $d\le2$ and stabilizer dimension $h$ uses $r=4-h$
and $k=d-h$. Since $k+1\le3-h=r-1$, the contribution from
tuples reaching dimension $h$ is bounded after extraction of
the $(k+1)$st root by
\[
 N^{k/(k+1)}+N L_r^{-1/(k+1)}
 \le N^{d/(d+1)}+N/H.
\]
This also handles $d=0$. The other contribution, after division
by $|S|^k$ for a nonempty set of indices $S$, is bounded by
$O(N^{(d-1)/d}+N/H)$ by induction, since the distinct translates
intersect in dimension at most $d-1$. Summing the resulting
bound over components and signs proves the first assertion.
Set $(b,c)=(1,0)$ and $N=p-1$. Each power class of $B$ has
at most eighteen completions by Theorem~\ref{th:fullrecovery}.
Hence $J_p\ll X^{2/3}+TX^{11/15}$ off the stated exceptional set.

\emph{Step 3. Summation of the tail.}
Increase $C_0$ to at least eighteen. Then
$J_p/(C_0X^{11/15})\le X^{4/15}$ throughout the dyadic
interval by the same completion bound. Split this quotient into
the range at most one and the ranges $(2^i,2^{i+1}]$, $i\ge0$.
The contribution to the sum of its $\sigma$th powers is
\[
 \ll_\sigma \frac{X}{\log X}
 \left(1+\sum_{0\le i\le (4/15)\log_2 X}2^{i(\sigma-15/4)}\right).
\]
The sum is bounded for $\sigma<15/4$ and is $O(\log X)$ at
equality. Multiplying back and summing over dyadic intervals
proves the moment claims by the prime number theorem. Finally
take $T=\min(X^{4/15},\inf_{X/2<p\le X}\omega(p))$ for large
$X$. The exceptional proportion tends to zero and the dyadic
intervals give the asserted relative density.
\end{proof}

\subsection{All signed offsets in four directions}
\label{sec:r10offsets}

The logarithmic gcd bound is asymptotic. To use it in a
neighborhood containing zero one must also exclude the possibility
that some fixed offset is represented for infinitely many primes.
We give a periodic certificate valid for every integer offset,
including zero. It uses only system (ii) to prove this finiteness.

\begin{theorem}\label{th:r10offsets}
Let $D$ be one of $B,C,B-C,B+C$. For every integer $j$ the set
of primes $p>13$ admitting a positive pair in system (ii) with
$D\equiv j\pmod{M'_p}$ is contained in an effectively computable
finite set. Its logarithmic weight is $O(1+|j|)$ with an effective
constant. No congruence modulo $p$ on $D$ is imposed.
For system (iv) the weight is $o(|j|)$ as $|j|\to\infty$.

Let $\|n\|_m=\min_{k\in\Z}|n-km|$. For uniform pairs as $p\to\infty$
one necessarily has
\[
 \frac{\min\{\|B\|_{M'_p},\|C\|_{M'_p},
                \|B-C\|_{M'_p},\|B+C\|_{M'_p}\}}{\log p}
                  \longrightarrow\infty .
\]
For every fixed $K_0>0$, the primes with a uniform pair for which
the numerator is at most $K_0\sqrt p$ have relative density zero.
\end{theorem}

\begin{proof}
For $D=B$ the proof of part (1) of Theorem~\ref{th:dualB}
uses precisely the two edge relations and the rows
$L_3,L_4,L_5,U_1$ or a subset thereof. We handle the other
three directions explicitly. Use $r=(-1)^C$, $s=(-1)^{B+C}$ and
put
\[
 (K,L,M,W)=(\varepsilon_q q^j)_{q=2,3,5,7},
               \qquad \varepsilon_q\in\{1,-1\}.
\]
These are the values of the four bases raised to $D$ at a
candidate prime, for some choice of signs. Keep all sixteen
choices independently of $r,s$. To avoid conflict with $L$,
write the first upper equation as $I+J_0 v=0$,
$v=w$ for $a=1$, $v=t$ for $a=2$. Here $J_0$ denotes the
coefficient called $L$ in Step 1 of Theorem~\ref{th:r9slopes}.
Use exactly the coefficients of \eqref{eq:r9lowerone}--\eqref{eq:r9lowerthree}
and that upper equation, and put
\[
 N=3U-4,\quad D_0=4(B+C),\quad T=N/D_0,\qquad
 d_1=(-16-69B+3C)/2,\qquad D_1=d_1x .
\]
The expressions $B,C$ in coefficients are the functions of $z$
from Step 1 there. In particular $N,D_0,z$ are units at every
candidate under consideration.

\emph{Step 1. The direction $C$.}
Set $(x,z,t,w)=(K,L,M,W)$. The fifth lower row and first
upper row are two equations in $Y$. Write them as
\[
 g_0+g_1Y+g_2Y^2=0,\qquad u_0+u_1Y+u_2Y^2=0
\]
with $g_0=\beta/x^2+w\kappa/x^3$, $g_1=\alpha$,
$g_2=w(\delta x^2+\epsilon)$. For $a=1$ put
$(u_0,u_1,u_2)=(c_0,c_1+c_2/x,c_3x^2+c_4w)$ and use
the displayed linear equation $I+J_0t$ for $a=2$.
A necessary scalar zero is
\[
 \begin{cases}
 (g_0u_2-g_2u_0)^2-(g_1u_2-g_2u_1)(g_0u_1-g_1u_0),
      &a=1,\\
 g_0u_1^2-g_1u_0u_1+g_2u_0^2,&a=2.
 \end{cases}
\]
These are the Sylvester determinants with degrees $(2,2)$ and
$(2,1)$. In the second case one can also multiply the fifth
row by $u_1^2$ and use $u_1Y=-u_0$.

\emph{Step 2. The direction $B-C$.}
Here
\[
 X=Kx,\qquad Y=Lz,\qquad Z=Mt,\qquad J=Ww,\qquad x^2=T/K .
\]
Put $y=KD_0x$, so $y^2=S=NKD_0$ and $1/x=y/N$.
Use the two-dimensional free algebra with this last quadratic
relation in $y$, over the rational functions in $z$.
The norm of $u+vy$ is $u^2-Sv^2$, by multiplication by the
conjugate. A zero at either value of $y$ forces this norm to vanish.

Put $A_0=(-32+18U)K$. The third and fourth rows become
\[
 A_0+Mt(d_1x-14t)=0,\qquad
 f+t\{g+Ww(h-21w)\}=0.
\]
Scale the fifth row by $KD_0^2$ and denote the two coefficients
by $\widetilde G,\widetilde H$. Substitution gives
\[
\begin{aligned}
 \widetilde G&=K\{\alpha YD_0^2+(-272-600B+240C)N^2zK\},\\
 \widetilde H&=N\{((-60-375B-195C)N/2-28Kz^2D_0)Y^2
                         +(-416+120U)K^2zy\}.
\end{aligned}
\]
For example $T^3/x^3=K^3 x^3=K y N/D_0^2$, giving the last
term. For $a=1$ scale $I,J_0$ by $KD_0$, obtaining
\[
 \widetilde I=c_0KD_0+(c_1D_0)KY+c_3NY^2
                     +(c_2D_0/N)KYy,\qquad
 \widetilde J=c_4 Y^2 KD_0 .
\]
Here $c_1,c_2$ each contain $T$, so the apparent denominators
cancel. Eliminate $w$ between the fifth and upper equations.
Multiply the fourth row by $\widetilde J^2$ and use
$\widetilde Jw=-\widetilde I$. The result is $mt=-n$, with
\[
 m=g\widetilde J^2-W\widetilde I(h\widetilde J+21\widetilde I),
 \qquad n=f\widetilde J^2 .
\]
Multiplying the third equation by $KD_0m^2$ now eliminates $t$.
The two required norm polynomials for $a=1$ are
\[
\begin{aligned}
 R&=\operatorname{Nm}(\widetilde I\widetilde H-\widetilde J\widetilde G),\\
 R'&=\operatorname{Nm}\bigl(KD_0 A_0 m^2
                         -Mn(d_1ym+14KD_0n)\bigr).
\end{aligned}
\]
For $a=2$ use $J_0t=-I$ directly in the third row. In the fourth
multiply by $J_0\widetilde H^2$ and use also
$\widetilde H w=-\widetilde G$. Hence use
\[
\begin{aligned}
 R&=\operatorname{Nm}\bigl(KD_0(A_0J_0^2-14MI^2)-MI d_1yJ_0\bigr),\\
 R'&=\operatorname{Nm}\bigl((fJ_0-Ig)\widetilde H^2+
          IW\widetilde G(h\widetilde H+21\widetilde G)\bigr).
\end{aligned}
\]
No division by an equation coefficient has been made.
With $K,L,M,W$ indeterminate the exact factors to remove
and the resulting degrees in $z$ are
\[
 \begin{array}{c|cc|cc}
 a& R\text{ divisor}&R'\text{ divisor}&
      \deg_z\overline R&\deg_z\overline R'\\\hline
 1&z^6&z^{20}K^4D_0^2&30&64\\
 2&z^4KD_0&z^8&17&24
 \end{array}
\]
where bars denote the quotients. This small division table can
be obtained by multiplying pairs via
$(u,v)(i,j)=(ui+Svj,uj+vi)$, taking the norm and dividing
in $\mathbb Q[z,K,L,M,W]$ by the indicated factors.
All removed factors are units at every candidate. The required
scalar zero is the resultant of the two quotients in $z$, taken
with the displayed degrees even if the specialized degrees decrease.

\emph{Step 3. The direction $B+C$.}
Now $T=K$, $Y=L/z$, $Z=M/t$, $J=W/w$ and $z$ is a root
of $P_0=N-KD_0$. Define
\[
 P=A_0-14Mx^2,\qquad Q=M d_1x^3,\qquad
 G_*=x^3G,\qquad H_*=x^3H .
\]
Here $A_0$ has the meaning used in Step 2. The third row,
multiplied by $x^2t$, gives $Pt=-Q$. The fourth row,
multiplied by $w$, is
\[
 fw+t\{(g-21W)w+Wh\}=0 .
\]
Multiplication by $PH_*$ and substitution of $H_*w=-G_*$
give the necessary polynomial in $x$
\[
 R_2=-fG_*P-Q\{(21W-g)G_*+WhH_*\}.
\]
The upper row gives a second equation
\[
 R_1=\begin{cases}
 (xI)H_*-xJ_0G_*,& a=1,\\
 PI-QJ_0,&a=2 .
 \end{cases}
\]
Their degree bounds $(\deg R_1,\deg R_2)$ are $(8,8)$ and
$(3,8)$ respectively, since $G_*$ has degree at most three,
$H_*$ at most five and $xI$ at most three for $a=1$.
Use the resultant in $x$ with these bounds. Its coefficients
are Laurent expressions in $z$, so take its norm in the algebra
defined by $P_0$, after making $P_0$ monic. The certificate below
checks the leading and constant coefficients of $P_0$ are
nonzero in characteristic zero for every offset. Primes killing
either coefficient may be included separately in the finite set.
At every other candidate the norm vanishes since evaluation
at its actual $z$ kills the resultant.

\emph{Step 4. Certifying nonvanishing for the entire integer line.}
Use the auxiliary primes $\ell=97,193,769,257$ in this order.
In every direction the signed inputs depend modulo $\ell$
only on $j\bmod(\ell-1)$. For each fixed $a,r,s$ start with
the sixteen sign tuples and one offset class modulo one.
At each prime refine each surviving offset class to all its
lifts modulo the least common multiple of the current modulus
and $\ell-1$. These successive moduli are $96,192,768,768$.
Discard a class when the following test certifies a nonzero
rational scalar by a nonzero reduction.
\begin{enumerate}
\item For $C$, require $ND_0\ne0$ and a nonzero scalar in Step 1.
\item For $B-C$, require the two polynomials of Step 2 to be
coprime modulo $\ell$, with at least one retaining the full
listed degree. This last condition excludes a common projective
root at infinity. Together these tests certify the nonvanishing
of the fixed-size Sylvester determinant.
\item For $B+C$, require $P_0$ to have degree $3-a$ and nonzero
constant coefficient. At each root in $\F_{\ell^2}$ apply
the same coprimality and degree tests to $R_1,R_2$. These tests
give a unit in the quotient algebra, even for a double root,
because invertibility there is equivalent to nonvanishing at
every distinct root.
\end{enumerate}
The remaining class counts are as follows. The three entries
in each column are the counts after $97,193,769$, respectively.
After $257$ every count is zero.
\[
 \begin{array}{ccc|r|r|r}
 a&r&s&C&B-C&B+C\\\hline
 1&+&+&(72,0,0)&(68,1,0)&(158,8,2)\\
 1&+&-&(88,0,0)&(46,2,0)&(156,2,0)\\
 1&-&+&(88,8,0)&(64,0,0)&(152,0,0)\\
 1&-&-&(68,0,0)&(50,1,0)&(170,2,0)\\
 2&+&+&(14,0,0)&(26,0,0)&(68,0,0)\\
 2&+&-&(14,0,0)&(34,0,0)&(66,0,0)\\
 2&-&+&(20,0,0)&(18,0,0)&(46,2,0)\\
 2&-&-&(24,0,0)&(42,0,0)&(44,0,0)
 \end{array}
\]
The exact polynomial divisions and these finite tests are
reproduced in \texttt{all\_offsets.py}, with output
\texttt{all\_offsets.txt}. They cover negative $j$ by the same
periodicity. In particular they test the nonvanishing of a
rational obstruction for every $j$. They do not assert that its
numerator is free of prime divisors.

\emph{Step 5. From the scalars to primes.}
At fixed $j$ all signed inputs are rationals of logarithmic
height $O(1+|j|)$. For a reduced fraction $u/v$ this means
$\log\max(|u|,|v|)=O(1+|j|)$. Products and quotients by
nonzero numbers add height bounds, and addition costs at most
a further $\log 2$. The formulas, polynomial reductions of fixed
degree, resultants and norms use boundedly many such operations.
Thus the product of the absolute nonzero numerators of the
obstructions, together with all denominators and the exceptional
leading and constant coefficients in Step 3, has logarithm
$O(1+|j|)$ after clearing fractions. Every candidate prime divides
this integer or belongs to a fixed finite set from the original
formulas. This proves effective finiteness and the weight bound.

For (iv) use Theorem~\ref{th:r10dimension} for the two tails.
Finiteness at each fixed offset forces the least absolute
representatives to tend to infinity with $p$. The bound
$\log p=o(|j|)$ at a represented offset then gives the claimed
growth, simultaneously in the four directions. Summing the
$o(|j|)$ bounds for $|j|\le K_0\sqrt X$ gives $o(X)$, since
the finitely many central offsets have finite total weight.
The prime number theorem gives the density statement as in
Theorem~\ref{th:r9slopes}.
\end{proof}

These results still allow isolated uniform pairs with all four
residues large. The dimension argument uses additional upper
and lower rows, so it does not establish
Conjecture~\ref{conj:r9edge}. The general classification in
Conjecture~\ref{conj:r9uniform} also remains open.

\section{Recovery at a fifth prime and a sharper obstruction count}
\label{sec:r12fifth}

The two-dimensional bound in Theorem~\ref{th:r10dimension} can
be retained on adding a fifth prime base, unless the projection
onto just the two initial powers of the second exponent already
lies on a curve. The fifth prime can depend on the component.
We give the algebraic argument first, since the degenerate
coefficients in the recovery equations matter for the counting
application.

\begin{proposition}\label{pr:r12fifth}
Use the characteristic-zero system (iv) of
Theorem~\ref{th:r10dimension} with fixed signs. On each irreducible
component one of the following holds.
\begin{enumerate}
\item The coordinates $(X,Y)=(\psi(2),\psi(3))$ have transcendence
degree at most one.
\item There is a prime $q_*\in\{11,13\}$ such that adjoining
both $\psi(q_*)$ and $\chi(q_*)$ to the eight coordinates at
$2,3,5,7$ gives transcendence degree at most two.
\end{enumerate}
For $a=2$ one may always use $11$ in the second alternative.
\end{proposition}
\begin{proof}
Take the function field at a generic point over
$\overline{\mathbb Q}$ and write $K$ for the subfield generated
by the eight coordinates at the first four primes. Assume $X,Y$
algebraically independent. Theorem~\ref{th:r10dimension} gives
$\operatorname{trdeg} K=2$. Retain $U,V,B,C,T,d,G,H$
from Step 1 of Theorem~\ref{th:r9slopes}, so $X=T/x$,
$d=B-C$ and $G+Hw=0$. Set
\[
 A_0=(-32+18U)T,\qquad d_1=(-16-69B+3C)/2 .
\]
The third lower row gives $A_0/x^2+Z(d_1x-14t)=0$.
Use $Q,q$ for the two coordinates at eleven and $P,l$ for those
at thirteen, in the order $\psi,\chi$. By Step 3 of
Theorem~\ref{th:r9slopes}, the sixth lower row is
\[
 Qq=\lambda Q+\nu,\qquad
 \lambda=(-47-339B-213C)t/35,\qquad \nu=C_6/(35xzw).
\]
If $Q$ is algebraic over $K$, so is $q$. Hence assume $Q$
transcendental over $K$.

\emph{Step 1. The progression $a=2$.}
The upper row $U_2$ determines $q$ over $K$ since $U=4$.
Consequently $q=\lambda$ and $C_6=0$. Obtain $t$ from
$I+Lt=0$ in Step 1 of Theorem~\ref{th:r9slopes}, with
$L=(-325/4-25U/2)sY\ne0$. Thus $t$ depends only on $Y,z$.
Normalize $U_2$ as in Theorem~\ref{th:r10dimension} and insert
$q=\lambda$. This gives a polynomial $F(x)$ of degree at most
five over $\overline{\mathbb Q}(Y,z)$. Indeed the arguments of
$(\psi,\chi)$ in the seven terms are
\[
 \begin{array}{c|rrrrrrr}
 \psi &1&9/2&9/2&-27&-27&81/4&81/4\\
 \chi &1&-4/3&2/9&4/81&5/243&8/729&44/6561
 \end{array}
\]
and the powers of $x$ after $X=T/x$ are $0,3,2,2,0,5,4$.
The last term uses
$\chi(44)=x^2 q$.
To ensure that $F$ never specializes to the zero polynomial,
the coefficient of $x^3$ is the second term alone. It is
\[
 (1640/147+37B/14-83C/14)\,\rho Y^2/(Tz).
\]
The coefficient of $x^5$ is
$(1535600/147+5650B/7-14150C/7)Y^4/(T^2z^6)$.
The two affine factors have no common zero on $3B+5C=4$,
since substituting $B=(4-5C)/3$ gives the distinct roots
$C=2158/1519$ and $16938/4949$, respectively.
Thus $x$ is algebraic over $Y,z$. Since $X,Y$ are independent,
$Y,z$ must be independent too.

Put
\[
 G_0=x^2G=\alpha Yx^2+\beta,\qquad
 H_0=x^3H=\kappa+(\delta x^2+\epsilon)x^3Y^2 .
\]
Here $\alpha,\beta,\kappa,\delta,\epsilon$ are as in
\eqref{eq:r9lowerthree}. The equation $G_0=H_0=0$ would force
$x,Y$ algebraic over $z$. Indeed $Y=-\beta/(\alpha x^2)$
and $\kappa x+(\delta x^2+\epsilon)\beta^2/\alpha^2=0$
with $\alpha\kappa\ne0$. Hence $w=-xG_0/H_0$. Write
\[
 a_0=-2300-2700d,\quad b_0=-2300+900U,\qquad
 c_0'=-575-1725B+75C+(-875+225U)z.
\]
In $C_6=X(a_0+b_0w)+Zx^2wc_0'$ substitute the value of
$w$ and $Z=-A_0/(x^2(d_1x-14t))$, valid since $A_0\ne0$.
Multiplication by $xH_0(d_1x-14t)$ yields a second polynomial
equation of degree at most six,
\[
 R(x)=T(a_0H_0-b_0xG_0)(d_1x-14t)+A_0x^2G_0c_0'=0.
\]
The resultant of $F,R$ in $x$ is nonzero. Here is an exact
specialization certificate at $(z,Y)=(3,5)$ modulo $1009$.
\[
 \begin{array}{cc|r|rr|r}
 r&s&t&[x^5]F&[x^6]R&\operatorname{Res}_{5,6}\\\hline
 +&+&923&578&126&785\\
 +&-&454&578&126&673\\
 -&+&470&578&126&55\\
 -&-&907&578&126&370
 \end{array}
\]
For the signs use $r=\rho$ and $s=\tau\rho$.
To reproduce the last column, evaluate the row using
$D_{m,j,u}H_i^2$ in Theorem~\ref{th:mixedthin}, with ratios
starting at one at the first index. Interpolate $F(y+1),R(y+1)$
at consecutive integers beginning with zero. Take the determinant
of the six shifts of the first coefficient vector in increasing
order followed by the five shifts of the second. Translation
does not change nonvanishing. The file \texttt{fifth\_base.py}
performs these operations. All denominators are units at this
specialization, so the resultant cannot vanish identically.
This contradicts independence of $Y,z$.

\emph{Step 2. The progression $a=1$.}
The triple $x,Y,w$ has transcendence degree at most one over
$z$ by Step 2 of Theorem~\ref{th:r9slopes}. Thus $z$ is
transcendental since $X=T/x$ and $X,Y$ are independent.
Moreover $x,z$ are independent. Otherwise the equation
$LG-IH=0$ in that proof, of nonzero constant term
$-c_0\kappa/x^3$ as a polynomial in $Y$, would make $Y$
algebraic over $z$. Since $z$ is transcendental, the upper
rows $U_2,U_3$ determine $l$ and $q_4=\chi(19)$ over $K$
successively. Indeed the terminal coefficient in each is a unit
monomial times a nonzero affine polynomial in $U$.
For $U_2$ this is explicit in Theorem~\ref{th:r9slopes}.
For $U_3$ only the last term contains $19$, with normalized
last argument $-1976/4782969$. Its coefficient is a nonzero
rational multiple of
$1-6(2j+1)+m(6+3U)/2$ at $j=8/3$, $m=-11/3$.

Suppose also $P$ transcendental over $K$, as otherwise the
second alternative already holds at thirteen. Use the normalized
rows of Step 3 of Theorem~\ref{th:r10dimension} in the form
\[
 \begin{aligned}
  U_4&=u+vq+w_0 q/Q,\\
  L_7&=a_0'+a_1'Q+a_2'Qq+a_3'PQq,\\
  L_8&=b_0'+b_1'P+b_2'Pq.
 \end{aligned}
\]
All coefficients are algebraic over $K$.
Here $b_0'\ne0$ and $b_1'\ne0$, since their values are
\begin{align*}
 b_0'&=-40425-44100d+(-35525+14700U)z^2,\\
 b_1'&=(-13965-30772B+8036C)z^2t/Z.
\end{align*}
The first uses the two terms at $j=4$, the second $(j,u)=(5,0)$.
Thus $P=-b_0'/(b_1'+b_2'q)$ requires $b_2'\ne0$ and
$\nu\ne0$, since otherwise $P$ would be algebraic. Substituting
$q=\lambda+\nu/Q$ into $U_4$ shows that $w_0\nu=0$ by the
coefficient of $Q^{-2}$. Hence $w_0=0$.

Write $A=a_0'+a_2'\nu$, $D=a_1'+a_2'\lambda$. Elimination of
$P$ from the two lower rows gives the polynomial identity
\[
 (A+DQ)\{(b_1'+b_2'\lambda)Q+b_2'\nu\}
       -a_3'b_0' Q(\lambda Q+\nu)=0.
\]
It is an identity because $Q$ is transcendental even over the
algebraic closure of $K$ in the function field. The constant term
gives $A=0$, then the linear coefficient gives $Db_2'=a_3'b_0'$,
and the quadratic coefficient reduces to $Db_1'=0$. Therefore
$D=a_3'=0$.

\emph{Step 3. Comparing orders at $x=0$.}
In the common field algebraic over $\overline{\mathbb Q}(z,x)$
use a valuation extending the order at $x=0$, with $v(x)=1$.
Every nonzero rational function of $z$ alone has order zero.
The equations $a_3'=0$ and $w_0=0$ imply
$v(l)=1$ and $2v(t)=1$. To verify this explicitly, Step 3 of
Theorem~\ref{th:r9slopes} gives the factor
\[
         (-68-1113B/2-777C/2)xz-42l
\]
in $a_3'$, multiplied by a unit monomial. The two terminal
terms of $U_4$ are the only ones giving $w_0$.
Their first arguments are both $6561/44$ and their last arguments
are $10868/129140163$ and $20900/387420489$.
Since $10868=4\cdot11\cdot13\cdot19$ and
$20900=4\cdot11\cdot19\cdot25$, the coefficient $w_0$ is a
unit monomial times $u_0(z)l+u_1(z)t^2$. Both $u_i$ are
nonzero rational functions of $z$. Indeed they are the two
coefficients $D_{m,j,i}$ times the common nonzero squared
ratio and powers of $3^C=z$,
at $m=-14/3$, $j=11/3$, with $i=0,1$. The even coefficient has nonzero linear part in $B,C$,
the odd one has nonzero coefficient of $U$, and $B,C$ are
linearly independent modulo constants as functions of $z$.
This proves the two orders.

Now $v(X)=-1$, $v(\lambda)=1/2$ and
$v(1/Z)=5/2$ by the third lower row, since $A_0\ne0$ and
$v(d_1x-14t)=1/2$. Collecting terms at $j=4,5$ in $L_7$ gives
\begin{align*}
 a_1'&=(-6000-20125B/2+11375C/2)x^3/X^2\\
 &\quad+(-7200+4725U/2)x^2z^2/X^2
       +(-1116-4158B-756C)Yx^3zt/Z,\\
 a_2'&=(-1584+378U)Yxzt/Z .
\end{align*}
Put $e=v(Y)$. The four orders in $D=a_1'+a_2'\lambda$
are respectively $5,4,e+6,e+9/2$. For the minimum to occur
twice one must have $e=-1/2$. In $I+Lw=0$ from the first
upper row, the terms of $I$ have orders $0,e,e-1,2+2e$,
so $v(I)=-3/2$. Since $v(L)=2e$, it follows that $v(w)=-1/2$.
But in
\[
 0=\alpha Y+\beta/x^2+w\{\kappa/x^3+(\delta x^2+\epsilon)Y^2\}
\]
the term $w\kappa/x^3$ has order $-7/2$, strictly smaller than
all the others. This contradiction proves the proposition.
\end{proof}

\begin{theorem}\label{th:r12count}
Let $J_p$ count the uniform mixed square pairs as in
Theorem~\ref{th:r10moments}. The following bounds hold.
\begin{enumerate}
\item For all primes $p\ge5$,
\[
                       J_p\ll p/(\log p)^{4/3}.
\]
For each fixed nonzero integral linear form in $B,C$,
the number of integers in any length $N$ interval representing
its values modulo $M'_p$ from system (iv) is
$O(N^{2/3}+N/(\log p)^{4/3})$, with the constant allowed to
depend on the form.
\item For large $X$ and $1\le T\le X^{5/18}$ there exists a set
$\mathcal E_{X,T}$ of primes in $(X/2,X]$ satisfying
\[
                   \#\mathcal E_{X,T}\ll XT^{-18/5}/\log X .
\]
For every prime of this interval outside $\mathcal E_{X,T}$,
one has $J_p\le C_*TX^{13/18}$ with an absolute constant $C_*$,
and the number of integers in any length $N$ interval
representing $B$ modulo $p-1$ from system (iv) is
$O(N^{2/3}+TN X^{-5/18})$.
\item For every fixed $0<\sigma<18/5$,
\[
        \frac1{\pi(X)}\sum_{13<p\le X}J_p^\sigma
                          \ll_\sigma X^{13\sigma/18}.
\]
At $\sigma=18/5$ the bound holds with an extra factor $\log X$.
For any function $\omega(p)\to\infty$, one has
$J_p\ll p^{13/18}\omega(p)$ outside a set of primes of
relative density zero.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Step 1. The rank and dimension in the tuple bound.}
Use a vector $\gamma$ of $R$ distinct positive primes.
Let a locus in the $R$-dimensional torus have dimension at most
$d<R$ and bounded degree. Consider
$\gamma^e$ for $e$ in an interval of length $N$. Suppose
for $0\le h\le d$ and $r=R-h$ that the common order of
the $\gamma^{v_i}$ for any $r$ independent integer vectors
of bounded size is at least $H^{d-h+1}$, with $H\ge1$.
The size bound on vectors need only be fixed large enough
in terms of $R,d$ and the degree. Then
\[
               \#\{e:\gamma^e\text{ is on the locus}\}
                   \ll N^{d/(d+1)}+N/H .
\]
Indeed in Steps 2 and 3 of Theorem~\ref{th:tuplebound} replace
four by $R$. For the separation argument use a projective
$(R-d'-1)$-plane avoiding a component of dimension $d'$ and
passing through the given point outside its closure.
A stabilizer of dimension $h$ still supplies $R-h$ independent
exponent differences. For a component of dimension $d'\le d$
put $k=d'-h$. Tuples reaching the stabilizer dimension contribute
after the $(k+1)$st root at most
\[
 O\left(N^{k/(k+1)}+
           N H^{-(d-h+1)/(k+1)}\right)
       =O\left(N^{d/(d+1)}+N/H\right).
\]
At a failed dimension drop, the lower-dimensional induction uses
the same order inequalities, since $d'-1\le d$. The degrees
rise by at most squaring at each proper intersection, a bounded
number of times.

For the first assertion use $(R,d)=(4,2)$ by
Theorem~\ref{th:r10dimension} and the specialization argument
of Theorem~\ref{th:r10moments}. For each list of $r$ independent
vectors the common order is $\gg(\log p)^r$ at \emph{every}
sufficiently large prime. To see this, form the products
$\prod_i(\gamma^{v_i})^{u_i}$ with integers
$0\le u_i\le c\log p$. Two different products have quotient
different from one over $\mathbb Q$ by linear independence
and unique factorization. Its numerator and denominator are
positive integers of size at most $\exp(Cc\log p)$, with $C$
uniform for the finite lists. Choosing $Cc<1$ prevents their
difference from vanishing modulo $p$. Thus all products are
distinct in a cyclic group of size the common order.
Since $(4-h)/(3-h)\ge4/3$ for $0\le h\le2$ we may take $H$
a small constant times $(\log p)^{4/3}$. Changes of signs in
the four powers from the modulus $M'_p$ require only finitely
many translates. Apply this bound to $B$ with $N=p-1$ and
then use Theorem~\ref{th:fullrecovery} to obtain the first
joint estimate.

\emph{Step 2. The two projections for the second assertion.}
Take the image closures of Proposition~\ref{pr:r12fifth}.
On a component of the second kind project further onto the
five $\psi$-coordinates. Thus we use $(R,d)=(2,1)$ or $(5,2)$.
Every admissible reduction lies in this finite union of
inverse images outside a fixed finite set of primes. More
explicitly, take the union of conjugates for each choice of
projection and eliminate the other coordinates. These unions
are defined over $\mathbb Q$. Pull their ideals back to the
full coordinate ring and multiply the ideals for the different
projections. Each generator of the product vanishes on all
components, so a power belongs to the original ideal, adjoining
inverses for every required unit. Clearing the finitely many
denominators preserves the inclusion away from finitely many
primes. The dimension and degree bounds there follow by the
same Gr\"obner basis argument as in Theorem~\ref{th:r10moments}.
For this step all five powers must come from the same integer
$B$, as holds modulo $p-1$.

Put $H=X^{5/18}/T$. For a list of rank $r=R-h$ the failure of
the order bound in Step 1 occurs at most at
\[
            O\left(H^{(d-h+1)(r+1)/r}/\log X\right)
\]
primes in the dyadic interval. Indeed use the same products
with $0\le u_i\le\lfloor H^{(d-h+1)/r}\rfloor$. A collision
produces one of $O(H^{d-h+1})$ differences of exponent vectors,
each with a nonzero numerator after subtracting one of logarithmic
size $O(H^{(d-h+1)/r})$. Each offending prime contributes at
least $\log(X/2)$. The powers of $H$ for the two lists are
\[
 \begin{array}{c|ccc}
 (R,d)&h=0&h=1&h=2\\\hline
 (2,1)&3&2&-\\
 (5,2)&18/5&5/2&4/3
 \end{array}
\]
and $H^{18/5}=XT^{-18/5}$. This proves the interval claim by
Step 1. At $N=p-1$ apply the completion bound of eighteen
from Theorem~\ref{th:fullrecovery} again.

Finally $J_p\le18(p-1)$. Take $C_*\ge18$ and group the
normalized counts $J_p/(C_*X^{13/18})$ above one into dyadic
ranges $(2^i,2^{i+1}]$. The sum of their $\sigma$th powers on
the prime interval, including values at most one, is bounded by
\[
  O_\sigma\left(\frac X{\log X}
    \left(1+\sum_{2^i\le X^{5/18}}2^{i(\sigma-18/5)}\right)\right).
\]
Summation over prime intervals gives the stated moment estimates.
Choosing $T$ to be the minimum of $X^{5/18}$ and
$\inf_{X/2<p\le X}\omega(p)$ for large $X$ gives the last claim.
\end{proof}

\subsection{An edge-free curve for any fixed number of prime bases}
\label{sec:r12curve}

The lower rows alone have a useful consequence for
Conjecture~\ref{conj:lower6}. The linear residues of both exponents
are allowed to vary independently of their power classes. In
particular a fibre estimate must take account of the possibility
that the first row does not determine their sum.

\begin{theorem}\label{th:r12curve}
Fix $r\ge4$, let $q_i$ be the $i$th prime in increasing order,
and put
\[
 m_r=\max(5,(q_r+1)/2),\qquad
 L_{r,p}=\operatorname{lcm}_{1\le i\le r}\operatorname{ord}_p(q_i).
\]
Assume $p>\max(37,2m_r)$.
Fix the class of $B$ modulo $p-1$. Count integers in an arbitrary
interval of length $N$ representing classes of $C$ modulo $p-1$
for which some positive lifts have
$Q_1=\cdots=Q_{m_r}=0$ in $\F_p$. The count is
\[
              O_r\bigl(N^{1/2}+N/(\log p)^{r/2}\bigr).
\]
For any $\omega(p)\to\infty$, outside a set of primes of relative
density zero this improves to
\[
          O_r\bigl(N^{1/2}+Np^{-r/(2r+2)}\omega(p)\bigr).
\]
The exceptional set is independent of $B$ and the interval.
If one imposes the edge relation \eqref{eq:fmm2} as well, the
count is at most $18\lceil N/L_{r,p}\rceil$.

In particular for six lower rows one can use $r=5$. Within a
whole period of $p-1$ integers there are
$O(p/(\log p)^{5/2})$ possible classes, and
$O(p^{7/12}\omega(p))$ outside a set of relative density zero.
For the edge and five lower rows there are at most
$18\lceil(p-1)/L_{4,p}\rceil$ classes, which is
$O(p/(\log p)^4)$ unconditionally and
$O(p^{1/5}\omega(p))$ outside a set of relative density zero.
\end{theorem}

\begin{proof}
\emph{Step 1. A free linear coordinate.}
Fix the multiplicative data $\psi$ for the second exponent.
Keep $x,z,t,w$ for the $\chi$-values at $2,3,5,7$.
Let $E=B+C$ in the coefficient field. Before imposing an edge
equation the first two rows give
\[
 V=-1-7z/3,\qquad B=E/2+V/6,\quad C=E/2-V/6,\quad
 U=4E-V/3,\qquad 4EXx=3U-4 .
\]
If $E=0$ then $z=9/7$ and $x$ remains free.
The third row is affine in $t$ with coefficient $-14XZx$,
and the fourth is affine in $w$ with coefficient $-21JZt$,
in the normalization of Step 1 of Theorem~\ref{th:dualB}
before clearing denominators. Indeed the two combinations
giving $-14,-21$ there use only $4EXx=3U-4$.
Both coefficients are nonzero in the torus. Thus this case
contributes at most one dimension.

For $E\ne0$ put $M=4EX$ and $N_0=3U-4$, so $x=N_0/M$.
Repeat the polynomial operations in that same step with $E,z$
as independent variables. Obtain
\[
  M^2\mathcal L_3=f_0+f_1t,\qquad
  M\mathcal L_4=g_0+g_1t+g_2tw,\qquad
  M^3\mathcal L_5=h_0+h_1w .
\]
All these coefficients are polynomials in $E,z$ of bounded
degree, since the supports of the three rows do not depend on
the edge. Here $f_1=-14XZN_0M$ and $g_2=-21JZM$.
Writing $v_1=-f_0$, $v_0=f_1$, $w_1=-g_0v_0-g_1v_1$,
$w_0=g_2v_1$ gives
\[
             t=v_1/v_0,\quad w=w_1/w_0,\qquad
             H_*(E,z)=h_0w_0+h_1w_1=0 .
\]
The denominators are units at every candidate since $t\ne0$.

\emph{Step 2. A nonzero equation without imposing the edge.}
The key point is that $H_*$ is nonzero for \emph{each} fixed
choice of $X,Y,Z,J$ in the torus. Specialize the free coordinate
to $E=(12+V)/12$, so formally $U=4$. This is a polynomial
substitution even if $p\equiv1\bmod3$. It gives precisely
$MX^2ZJ H(z)$ with $a=2$ in Theorem~\ref{th:fullrecovery},
because we have applied its lower rows and the same denominator
clearing. The identities of the coefficient polynomials for $a=2$
are valid over either residue class of primes. By the displayed
coefficients $H_8,H_7$ there, $H$ is nonzero for $p>37$.
Also $M$ after substitution is a nonzero polynomial.
This proves the claim. The specialization serves to certify
nonvanishing of the two-variable polynomial, without requiring
that an actual solution lie on that specialized line.

Consequently the first four powers of $\chi$ lie in an algebraic
locus of dimension at most one and bounded degree. Explicitly,
take the graphs of the displayed quotients where defined on
$H_*=0$ and add the graph for $E=0$. Impose nonvanishing by
adjoining inverses before taking the projection. Each graph is
isomorphic to an open subset of its parameter locus.
The degrees are uniformly bounded by the product of the degrees
of the defining equations, since a linear projection cannot
increase the degree of an image closure. One sees the latter
bound by cutting the image with general linear spaces and
cutting positive-dimensional generic fibres by additional
general hyperplanes in the source.

\emph{Step 3. Further prime bases.}
For every $5\le i\le r$ apply Step 2 of
Theorem~\ref{th:fullrecovery} with $q=q_i$.
That calculation uses the first row and the row at
$m=(q+1)/2$, with coefficient
$-7(m-1)\psi(\binom qm)\chi(\binom qm/q)$ on $\chi(q)$.
It has no dependence on the edge or on any other later row.
This coefficient is a unit. Hence adjoining each new power
keeps the dimension at most one, with degrees bounded in terms
of $r$ by the same graph argument.

If the edge is imposed, $E$ is fixed by $z$ and the polynomial
$H$ from Theorem~\ref{th:fullrecovery} has at most eighteen
roots for either progression. The case $E=0$ cannot occur
here by Step 1 of Theorem~\ref{th:mixedthin}, whose simultaneous
unit check uses only the first two rows and the edge.
For each $z$ all $r$ powers are now determined. Each tuple
corresponds to at most one class modulo $L_{r,p}$, proving
the asserted finite count.

\emph{Step 4. Interval estimates.}
Use Step 1 of Theorem~\ref{th:r12count} in rank $r$ and
dimension one. For the two stabilizer dimensions $0,1$ we need
common orders at least $H^2,H$ in ranks $r,r-1$ respectively.
The unconditional product argument gives the required orders
with $H$ a small constant times $(\log p)^{r/2}$, since
$r-1\ge r/2$. The dyadic collision argument in Step 2 of
the same theorem gives exceptional counts
\[
       \ll_r (H^{2(r+1)/r}+H^{r/(r-1)})/\log X .
\]
On $(X/2,X]$ take $H$ to be the maximum of one and
$X^{r/(2r+2)}/\inf_{X/2<p\le X}\omega(p)$.
The exceptional count is $o(X/\log X)$, proving the second
estimate after dyadic summation. The order conditions use
only the degree bounds and the list of primes, uniformly in
the coefficients. The same collision argument for rank four
alone gives $L_{4,p}\gg p^{4/5}/\omega(p)$ off a set of
relative density zero, and the unconditional product bound
gives $L_{4,p}\gg(\log p)^4$. This proves the final claims.
\end{proof}

\section{Products of algebraic loci and a sharper count of mixed pairs}
\label{sec:mixedproducts}

The estimates above count translates one at a time. We now multiply
points on a locus until the dimension stops growing. The sum of the
dimension increments controls the number of choices lost in the
intermediate fibres. In applying the resulting estimate we will also
need a refinement of the alternative in Proposition~\ref{pr:r12fifth}.

\begin{lemma}\label{lem:orbitproduct}
Fix $R,D\ge1$. There exists an integer $D_*$ depending only on
$R,D$ with the following property. Let $\gamma$ belong to the
$R$-dimensional torus over $\overline{\F}_p$. Let $N\ge1$ be
an integer and $1\le H\le N^{1/R}$. For $1\le r\le R$ assume
\[
  \operatorname{lcm}_{1\le i\le r}
   \operatorname{ord}(\gamma^{v_i})\ge H^r
\]
for every list of $r$ linearly independent integer vectors whose
entries have absolute value at most $D_*$. Here $\gamma^v$ is
the scalar character $\prod_j\gamma_j^{v_j}$, whereas $\gamma^n$
for an integer $n$ denotes the vector of coordinate powers.
If $V$ is a closed subvariety of the torus of dimension $d$ and
total degree at most $D$, then in every interval $I$ of $N$
consecutive integers
\[
            \#\{n\in I:\gamma^n\in V\}
                  \ll_{R,D} N H^{d-R}.
\]
The coefficients of the equations of $V$ may depend on $p$.
\end{lemma}

\begin{proof}
Induct on $d$, allowing any fixed degree bound at each smaller
dimension. It suffices to consider an irreducible component, since
there are at most $D$ components and $H\ge1$. For a coset of a
closed subgroup of dimension $h$ and bounded degree, two exponents
in the coset differ by an integer $n$ with $\gamma^n$ in the
subgroup. Step 2 of Theorem~\ref{th:tuplebound}, in rank $R$,
supplies $R-h$ independent bounded characters equal to one on
$\gamma^n$. Their common order at $\gamma$ divides $n$.
Thus in any interval of length at most $(R+1)N$ the coset occurs
at most
\[
       1+(R+1)N/H^{R-h}\le (R+2)NH^{h-R}
\]
times. For $h=R$ the bound is immediate. This proves the base
case $d=0$ and covers all cosets.

\emph{Step 1. A sequence of products.}
Write $W_i$ for the closure in the torus of the image of $V^i$
under coordinatewise multiplication of the $i$ points. These
varieties are irreducible. Put $d_i=\dim W_i$, so $d_1=d$.
For every $v\in V$ we have $W_i v\subset W_{i+1}$ and hence
$d_i\le d_{i+1}$. Let $s$ be the first index with $d_s=d_{s+1}$.
Then $s\le R-d+1$. All the translates $W_s v$ equal $W_{s+1}$
by irreducibility. Fix $v_0\in V$. The stabilizer $G$ of $W_s$
contains $V/v_0$, so $W_s\subset v_0^sG$. The point $v_0^s$
belongs to $W_s$, giving the reverse inclusion. In particular
$W_s$ is a coset of dimension $h=d_s$.

For $1\le i<s$ put $\Delta_i=d_{i+1}-d_i>0$. The map
$W_i\times V\longrightarrow W_{i+1}$ sending $(w,v)$ to $wv$
is dominant. For a given $y$ its fibre is isomorphic, by the
second projection, to
\[
            F_i(y)=\{v\in V:y/v\in W_i\}.
\]
The generic dimension is $e_i=d_i+d-d_{i+1}=d-\Delta_i<d$.

\emph{Step 2. Uniform control of the exceptional fibres.}
All varieties just constructed have bounded degrees in terms of
$R,D$. Indeed one can use the graph equations $y_j=w_jv_j$,
intersect with the equations of the factors and project. Defining
equations of bounded degree are available by the separation
argument of Step 2 of Theorem~\ref{th:tuplebound}. A basis of
their linear span suffices, so the number of equations is bounded
as well. B\'ezout and the degree bound for projection used in
Theorem~\ref{th:r12curve} now apply at most $R+1$ times.
The same argument, clearing powers of the nonzero coordinates of
$v$, bounds the degrees of $F_i(y)$ for every $y$.

Here are details ensuring a uniform degree bound on an exceptional
set. Take the closure of the graph in the variables $(y,v)$
in $W_{i+1}\times\mathbb P^R$, compactifying the $v$-coordinates.
This closure is irreducible of dimension $d_i+d$. Its projection
to $W_{i+1}$ is projective with generic fibre dimension $e_i$.
Choose a fibre of that dimension and a linear subspace of
$\mathbb P^R$ of codimension $e_i+1$ disjoint from it.
Intersect the closure with the inverse image of this subspace.
Its projection $E_i$ is closed and proper. Every fibre of dimension
at least $e_i+1$ meets the subspace by the projective dimension
inequality, so $\dim F_i(y)\le e_i$ outside $E_i$.
On each of the $R+1$ standard projective charts the graph closure
is obtained by substituting ratios of coordinates into the affine
equations and taking the closure from the open torus. Clearing
denominators and discarding components outside that open set
bounds the degrees by B\'ezout. The linear section and projection
on the charts therefore give a uniform bound for the degree of
$E_i$ as well.

\emph{Step 3. Counting tuples with repetitions.}
Write $S=\{n\in I:\gamma^n\in V\}$ and $M=|S|$. We can assume
$M>0$. Call a tuple in $S^s$ exceptional if the product of its
first $i+1$ points lies in $E_i$ for some $i<s$. Each such
condition lies in a proper closed subset of $V^s$ of bounded
degree by dominance and Step 2. It is thus detected by the
vanishing of a bounded-degree polynomial which does not vanish
identically on $V^s$.

For any such polynomial the number of zeros on the tuples is
\[
                 O_{R,D}(M^{s-1}NH^{d-1-R}).
\]
To check this, induct on the number of factors. For one factor
use the induction hypothesis on dimension for the proper section
of $V$. In the last factor expand the polynomial in a basis of
the restrictions to $V$ of monomials of the given bounded degree.
At least one coefficient is a polynomial on the other factors
which does not vanish identically. Where that coefficient is
nonzero the last factor contributes $O_{R,D}(NH^{d-1-R})$
choices by dimension induction. Where it is zero, apply the
tuple induction to that coefficient and allow all $M$ choices
of the last factor. This proves the estimate without requiring
the powers to be distinct.

If at least half the tuples are exceptional we obtain
$M\ll_{R,D}NH^{d-1-R}$, which suffices. Otherwise start with
the sum of the $s$ exponents of a nonexceptional tuple.
It belongs to an interval of length at most $sN$ and its power
belongs to $W_s$. The coset bound gives $O_{R,D}(NH^{h-R})$
choices. Given a partial sum of $i+1$ exponents with power $y$,
the last exponent of this prefix has power in $F_i(y)$.
It has $O_{R,D}(NH^{e_i-R})$ choices by the dimension induction.
Subtract it to recover the preceding partial sum. Working
backwards to the first exponent yields
\[
 \frac{M^s}{2}\ll_{R,D}
 N^s H^{h-R+\sum_{i=1}^{s-1}(d-\Delta_i-R)}
       =N^s H^{s(d-R)},
\]
since $\sum_i\Delta_i=h-d$. Take the $s$th root.
All degree bounds at a given dimension depend only on $R$ and
the input bound at that dimension. The induction descends at
most $R$ times, so a single $D_*$ suffices throughout.
\end{proof}

\begin{proposition}\label{pr:mixedthreeorfive}
In system (iv) of Theorem~\ref{th:r10dimension}, on each
characteristic-zero irreducible component at least one of the
following alternatives holds.
\begin{enumerate}
\item For some three primes in $\{2,3,5,7\}$ the corresponding
$\psi$-coordinates have transcendence degree at most one.
\item For some $q_*\in\{11,13\}$ the five $\psi$-coordinates at
$2,3,5,7,q_*$ have transcendence degree at most two.
\end{enumerate}
\end{proposition}

\begin{proof}
Work at a generic point over $\overline{\mathbb Q}$.
Use $K,Q,q,P,l,A_0,d_1,\lambda,\nu$ as in the proof of
Proposition~\ref{pr:r12fifth}. In particular $Q=\psi(11)$,
$P=\psi(13)$ and $q=\lambda+\nu/Q$.
By Theorem~\ref{th:r10dimension} we have
$\operatorname{trdeg}K\le2$. We may suppose $Q,P$ both
transcendental over $K$, as otherwise the second alternative holds.
We do not assume their algebraic independence.

\emph{Step 1. The progression $a=2$.}
Step 1 of Proposition~\ref{pr:r12fifth} up to the construction
of $F$ uses only transcendence of $Q$ over $K$. It proves that
$t$ is in the field of $Y,z$, that $x$ is algebraic over this field
and that $C_6=0$. If $Y,z$ were independent, the same nonvanishing
resultant of $F,R$ there would give a contradiction. Thus $Y,z$
have transcendence degree at most one. Since $X=T/x$ and
\[
           Z=-A_0/\{x^2(d_1x-14t)\},\qquad A_0\ne0,
\]
the triple $X,Y,Z$ has transcendence degree at most one.

\emph{Step 2. The starting field for $a=1$.}
Put $K_0=\overline{\mathbb Q}(z,x,Y,w)$. We claim
$\operatorname{trdeg}K_0\le1$. For algebraic $z$ this follows
from Step 2 of Theorem~\ref{th:r9slopes}. For transcendental $z$
and algebraically dependent $x,z$, the polynomial $LG-IH$ in
$Y$ from that proof has nonzero constant term
$-c_0\kappa/x^3$. It determines $Y$ algebraically, then
$w=-I/L$ since $c_4\ne0$. Finally, if $x,z$ are independent,
Steps 2 and 3 of Proposition~\ref{pr:r12fifth} apply starting
with the recovery of $l,\chi(19)$. From that point on the
argument needs only the independence of $x,z$ and the separate
transcendence of $P,Q$ over $K$. In particular it gives the
contradiction at the valuation above $x=0$. This proves the claim.

If $A_0=0$, then $U=16/9$, $z$ is algebraic and $t=d_1x/14$.
When $h\ne21w$ in \eqref{eq:r9lowertwo}, the equation determines
$J$ over $K_0$, so use $X,Y,J$. When $h=21w$ that equation
determines $t$ from $f+gt=0$ since $g\ne0$. The ratio $f/g$
is independent of $Y$, so $t,x,w$ are algebraic and $I+Lw=0$
makes $Y$ algebraic by $c_0\ne0$. Use $X,Y,Z$ in this case.

Assume henceforth that $A_0\ne0$. The formula for $Z$ in Step 1
shows that it suffices to exclude transcendence of $t$ over $K_0$.
Suppose, to the contrary, that $t$ is transcendental. In particular
\begin{equation}\label{eq:mixedzinverse}
               1/Z=x^2(14t-d_1x)/A_0
\end{equation}
is an affine polynomial in $t$ with nonzero slope over $K_0$.

\emph{Step 3. The exceptional coefficient in $U_2$.}
The coefficient determining $l$ in $U_2$ is a unit monomial times
$-273273/64-8281U/16$. It vanishes only if $U=-33/4$,
equivalently $z=9/2$ or $-1/2$. In the normalization of
Theorem~\ref{th:r10dimension} the eight terms of $U_2$ have
monomials, up to signs,
\[
 1,\quad t/z,\quad Y^2t/z^2,\quad Y^2t/z^4,\quad
 Y^3t/z^5,\quad Y^3w/z^6,\quad
 Y^4tw/(Zz^8),\quad Y^4tl/(Zz^9).
\]
The penultimate scalar is
$49(798z^2-5474z+24865)/12$, obtained by taking
$m=-8/3$, $j=5/3$, $u=0$ and multiplying $D_{m,j,u}$ by $28^2$.
The quadratic in parentheses takes the values $32783/2$ and
$55603/2$ at the two exceptional roots. Hence when the final
term vanishes, substitution of \eqref{eq:mixedzinverse} gives
a quadratic in $t$ with nonzero leading coefficient coming solely
from the penultimate term. This is impossible. Thus $l\in K$.

\emph{Step 4. Comparing the seventh and eighth rows.}
Write these rows as in Step 2 of Proposition~\ref{pr:r12fifth},
\[
  0=a_0'+a_1'Q+a_2'Qq+a_3'PQq,\qquad
  0=b_0'+P(b_1'+b_2'q).
\]
All coefficients belong to $K$. In this normalization
\[
 a_0'=-8000+4200U,\qquad
 a_2'=(-1584+378U)Yxzt/Z.
\]
Write $b_1'=b_{10}z^2t/Z$ and
$C_6=X(a_0+b_0w)+Zx^2wc_0'$ as in that proposition.
For clarity the three scalar polynomials are
\begin{align*}
 b_0'&=-1225(28z^4-112z^3+65z^2-28z+21),\\
 b_{10}&=49(1218z^2-1694z+363)/9,\\
 c_0'&=-25(252z^3-1239z^2+1255z-198)/12 .
\end{align*}
The following
Sylvester determinants are nonzero, as certified by reduction
modulo $1009$.
\[
 \begin{array}{c|cc}
 (f,g)&(b_0',b_{10})&(b_0',c_0')\\ \hline
 \operatorname{Res}_z(f,g)\bmod 1009 &732&801
 \end{array}
\]
For each determinant place the $\deg g$ successive shifts of the
descending coefficient list of $f$ above the $\deg f$ shifts
of that of $g$, padding with zeros to width $\deg f+\deg g$.
The file \texttt{mixed\_products.py} checks these determinants
and the two terminal coefficients of $U_2$.

If $b_2'=0$, transcendence of $P$ gives $b_0'=b_1'=0$,
contrary to the first determinant. If $\nu=0$, then $q=\lambda$
and the same transcendence gives $b_0'=0$. But $C_6=0$ implies
\[
          X(a_0+b_0w)/Z+x^2wc_0'=0 .
\]
By \eqref{eq:mixedzinverse} and transcendence of $t$ the slope
forces $a_0+b_0w=0$, then the constant term forces $c_0'=0$,
contrary to the second determinant. Thus $b_2'\nu\ne0$.

Set $A'=a_0'+a_2'\nu$ and $D'=a_1'+a_2'\lambda$. Multiply
the seventh row by $(b_1'+b_2'\lambda)Q+b_2'\nu$ and use
the eighth row to obtain
\[
 (A'+D'Q)\{(b_1'+b_2'\lambda)Q+b_2'\nu\}
       -a_3'b_0' Q(\lambda Q+\nu)=0 .
\]
No division by the coefficient of $P$ has been used.
Transcendence of $Q$ now gives $A'b_2'\nu=0$, hence $A'=0$.
Expanding yields
\[
 0=-8000+4200U+
 \frac{(-1584+378U)Yt}{35w}
       \left(\frac{X(a_0+b_0w)}{Z}+x^2wc_0'\right).
\]
The expression in parentheses is affine in $t$ over $K_0$.
The constant term therefore gives $U=40/21$. Now
$-1584+378U=-864\ne0$, so the expression in parentheses
vanishes, contradicting $\nu\ne0$. This proves the proposition.
\end{proof}

\begin{theorem}\label{th:mixedproducts}
For the mixed square uniform count $J_p$ we have
\[
 J_p\ll p/(\log p)^2,\qquad
 \#\{X/2<p\le X:J_p>C T X^{1/2}\}\ll X/(T^2\log X)
       \quad(1\le T\le X^{1/2}),
\]
with an absolute $C$ and $X$ sufficiently large. In particular
\[
 \frac1{\pi(X)}\sum_{13<p\le X}J_p^\sigma
       \ll_\sigma X^{\sigma/2}\qquad (0<\sigma<2),
\]
and the second moment is $O(X\log X)$.

More precisely, for system (iv) the number of integers in any
interval of length $N$ representing $B$ modulo $p-1$ is
$O(N^{2/5}+N/(\log p)^2)$. Outside a set of
$O(X/(T^2\log X))$ primes in $(X/2,X]$ it is
$O(N^{2/5}+TN X^{-1/2})$.
For any fixed nonzero integer linear form in $B,C$, counting its
representatives modulo $M'_p$ instead gives
$O(N^{1/2}+N/(\log p)^2)$ for all sufficiently large primes and
$O(N^{1/2}+TN X^{-2/5})$ outside a set of
$O(X/(T^{5/2}\log X))$ primes for $1\le T\le X^{2/5}$.
Constants for the latter assertion may depend on the form.
\end{theorem}

\begin{proof}
For a vector of $R$ distinct fixed primes, apply
Lemma~\ref{lem:orbitproduct} to any locus of bounded degree
and dimension $d<R$. The unconditional product argument in
Step 1 of Theorem~\ref{th:r12count} gives orders at least
$(c\log p)^r$ in each rank $r$ for some $c>0$. Taking
$H=\min(N^{1/R},c\log p)$ gives the bound
\begin{equation}\label{eq:prodall}
            O\bigl(N^{d/R}+N/(\log p)^{R-d}\bigr).
\end{equation}
On $X/2<p\le X$ let
$H_0=X^{1/(R+1)}T^{-1/(R-d)}\ge1$.
In rank $r$ failure of the order bound $H_0^r$ forces a collision
among the products with exponents from zero to $\lfloor H_0\rfloor$.
There are $O(H_0^r)$ nonzero differences to consider and each
gives a nonzero rational difference from one with numerator of
logarithmic size $O(H_0)$ by unique factorization. Summing over
the finitely many lists of vectors gives
\[
  O\left(\sum_{r=1}^R\frac{H_0^{r+1}}{\log X}\right)
    =O\left(\frac{X}{T^{(R+1)/(R-d)}\log X}\right)
\]
exceptional primes. Elsewhere take $H=\min(N^{1/R},H_0)$, obtaining
\begin{equation}\label{eq:prodmost}
            O\bigl(N^{d/R}+TN X^{-(R-d)/(R+1)}\bigr).
\end{equation}
The exceptional set is independent of $N$ and the translation.

For the projection onto $B$ apply Proposition~\ref{pr:mixedthreeorfive}.
The finite union of projection conditions persists on reduction
outside a finite set, by the ideal product and specialization
argument in Step 2 of Theorem~\ref{th:r12count}. Thus use
$(R,d)=(3,1)$ or $(5,2)$. In both cases $(R-d)/(R+1)=1/2$,
and $d/R\le2/5$. For the linear form use $(R,d)=(4,2)$ by
Theorem~\ref{th:r10dimension}, including the finitely many sign
translates as in Theorem~\ref{th:r10moments}.
At $N=p-1$ each class of $B$ has at most eighteen uniform
completions by Theorem~\ref{th:fullrecovery}. This proves both
claims for $J_p$, enlarging constants at finitely many primes.
Taking $C\ge18$ we have $J_p/(C X^{1/2})\le X^{1/2}$ on
the dyadic interval. Splitting this quotient at one and then
at powers of two bounds the sum of $J_p^\sigma$ there by
\[
 O_\sigma\left(\frac{X^{1+\sigma/2}}{\log X}
    \left(1+\sum_{0\le i\le(\log_2 X)/2}2^{i(\sigma-2)}\right)\right).
\]
The sum inside the parentheses is bounded for $\sigma<2$ and
is $O(\log X)$ for $\sigma=2$. Summing over dyadic intervals
and using the prime number theorem proves the moment assertions.
\end{proof}

\begin{corollary}\label{cor:mixedproducts}
In Theorem~\ref{th:r12curve}, with $B\bmod(p-1)$ fixed and
without imposing the edge, the number of representatives of $C$
in an interval of length $N$ is
\[
           O_r\bigl(N^{1/r}+N/(\log p)^{r-1}\bigr).
\]
For $1\le T\le X^{(r-1)/(r+1)}$ outside a set of
$O_r(X T^{-(r+1)/(r-1)}/\log X)$ primes in $(X/2,X]$ it is
\[
           O_r\bigl(N^{1/r}+TN X^{-(r-1)/(r+1)}\bigr).
\]
The exceptional set is independent of $B$ and the interval.
In particular, six lower rows leave $O(p/(\log p)^4)$ classes
in a full period. For any function $\omega(p)\to\infty$ we have
simultaneously outside a set of primes of relative density zero
\[
  J_p\ll p^{1/2}\omega(p),\qquad
  \max_{B\bmod(p-1)}\#\{C\bmod(p-1)\text{ admitting a six-row lift}\}
           \ll p^{1/3}\omega(p).
\]
\end{corollary}

\begin{proof}
Steps 1--3 of Theorem~\ref{th:r12curve} put the powers of $C$
on a locus of dimension at most one with degree bounded only
in terms of $r$. Take $(R,d)=(r,1)$ in
\eqref{eq:prodall} and \eqref{eq:prodmost}. For six rows $r=5$,
and $1-(r-1)/(r+1)=1/3$. In both estimates on dyadic intervals
take $T=\min(X^{1/2},\inf_{X/2<p\le X}\omega(p))$ for large $X$.
The exceptional counts are $o(X/\log X)$, giving the conclusion
after summation over dyadic intervals.
\end{proof}

\subsection{The reverse fibres of the edge and five lower rows}
\label{sec:mixededgeback}

Theorem~\ref{th:r12curve} fixes the power class of $B$.
With that of $C$ fixed instead, the first five rows have at most two simultaneous
possible losses of rank. We bound both the resulting fibres and
the number of exceptional classes of $C$.

\begin{proposition}\label{pr:mixededgeback}
For a sufficiently large prime $p$, let $S=\{2,3,5,7\}$ and put
\[
   L(D)=\operatorname{lcm}_{q\in D}\operatorname{ord}_p(q),\qquad
   L_j=\min_{D\subseteq S,\ |D|=j}L(D).
\]
Count pairs of power classes modulo $p-1$ passing the test of
Conjecture~\ref{conj:r9edge} for some positive lifts.
For each fixed class of $C$ and each interval of $N$ integers,
the number representing possible $B$ is at most
$2\lceil N/L_2\rceil$. Except on a set of classes of $C$
this improves to $2\lceil N/L_4\rceil$.

In a complete period the set of exceptional $C$ can be taken
to have size $O(p/(\log p)^2)$. The number of pairs over this
set is $O(p^2/(\log p)^5)$. For any $\omega(p)\to\infty$,
outside a set of primes of relative density zero these last
two estimates improve to
\[
                O(p^{1/2}\omega(p)),\qquad
                O(p^{3/4}\omega(p)),
\]
respectively. Each power pair passing this test has exactly one
lift modulo $p(p-1)$ passing the test.
\end{proposition}

\begin{proof}
Use the notation of Step 1 of Theorem~\ref{th:r9slopes}.
Fixing $C\bmod(p-1)$ determines $x,z,t,w$, the two residues
of $B,C$ modulo $p$ by the edge and the second row, and $X=T/x$
by the first row. Hence the asserted uniqueness of the lift follows
by the Chinese remainder theorem. The remaining equations are
\begin{align*}
 0&=A+Z(D_1-14t),\\
 0&=Y(f_*+g_*t)+Jt(h-21w),\\
 0&=w(\delta x^2+\epsilon)Y^2+\alpha Y+
                               \beta/x^2+\kappa w/x^3,
\end{align*}
where $f_*=f/Y$, $g_*=g/Y$.
Define the following three exceptional conditions on a class
admitting a partner.
\begin{enumerate}
\item[(a)] $A=0$.
\item[(b)] $h=21w$.
\item[(c)] The entire quadratic in $Y$ vanishes identically.
\end{enumerate}
If none holds, there are at most two choices of $Y$ and then a
unique $Z,J$. Each resulting tuple of four powers determines
one class modulo $L_4$. Each of (a) and (c) fixes $U$, at
$16/9$ and $28/15$ respectively, so they cannot hold together.
Under (a), the first displayed equation requires $t=D_1/14$,
and $Z$ is free. Under (b), $t=-f_*/g_*$ since $f_*,g_*$
cannot both vanish, and $J$ is free. Under (c), $Y$ is free
but $Z$ is determined. If only (c) holds, the second equation
determines $J/Y$ rather than $J$.

For this last case we refine the count to retain three independent
characters. The powers at $2,5,7/3$ are fixed, so the common
order to use is $L'=\operatorname{lcm}(\operatorname{ord}_p(2),
\operatorname{ord}_p(5),\operatorname{ord}_p(7/3))$.
In particular $L'\ge L_2$. With just (a) or just (b), we
obtain at most two choices of three ordinary prime powers.
With two conditions we still have $X,Y$ up to two choices
under (a),(b), or $X,Z$ uniquely under (b),(c).
These observations give the bound using $L_2$ in every case.

To count the classes satisfying (a), $U=16/9$ forces
$a=p\bmod3$ to equal one, and $z$ has at most two values.
For each of them $t/x$ is fixed by $t=D_1/14$, so the powers
at $3,5/2$ are fixed. In case (c) again $a=1$ and there are
at most two choices of $z$. Since $\epsilon=-28Tz^2\ne0$,
the quadratic coefficient gives $x^2=-\epsilon/\delta$.
In particular $x$ has at most two values. The constant term
then fixes $w$ because $\kappa=(-416+120U)T^3z\ne0$.
For either (a) or (c), additionally imposing (b) fixes all
four powers up to boundedly many choices. Indeed (b) determines
both $w$ and $t$ from $z$, and in case (a) the nonzero value
$t=D_1/14$ then determines $x$.

Finally (b) by itself places $(z,t,w)$ on a curve of bounded
degree, the graph over $z$ of $-f_*/g_*$ and $h/21$.
Apply \eqref{eq:prodall} and \eqref{eq:prodmost} with
$(R,d)=(3,1)$ to count $C$ in this case. For fixed powers of
$r$ independent positive rationals formed from $S$, the
corresponding count is $O(p/(\log p)^r)$ unconditionally and
$O(p^{1/(r+1)}\eta(p))$ for almost all primes, for any
$\eta(p)\to\infty$. This follows from the order argument in
Theorem~\ref{th:mixedproducts} applied directly to the $r$
independent exponent vectors. Only finitely many lists occur.
Thus, with one condition the number of $C$ is
$O(p/(\log p)^2)$ and each has $O(p/(\log p)^3)$ possible $B$.
With two conditions these bounds are $O(p/(\log p)^4)$ and
$O(p/(\log p)^2)$, respectively. Outside a set of relative
density zero the two products are bounded by
\[
   O(p^{1/2+1/4}\eta(p)^2),\qquad O(p^{1/5+1/3}\eta(p)^2).
\]
Take $\eta(p)=\sqrt{\omega(p)}$ for all sufficiently large $p$.
This proves all the counts.
\end{proof}

\subsection{Uniform bounds on translated lines of exponent pairs}
\label{sec:r14oblique}

The earlier projection estimates count the values of a linear form.
Here we fix one such value, which can vary with the prime, and count
the pairs giving it. The distinction matters for the two short tests
in Conjectures~\ref{conj:r9edge} and~\ref{conj:lower6}.

Let $b,c$ be relatively prime integers, $bc\ne0$. Parametrize an
arbitrary line of power classes by
\begin{equation}\label{eq:r14line}
 B\equiv B_*+ck,\qquad C\equiv C_*-bk\pmod{p-1}.
\end{equation}
This parametrizes the whole fibre of $bB+cC$ exactly once per period,
by completing $(b,c)$ to a unimodular matrix. We count integers $k$
in an interval of length $N$ for which some positive lifts pass the
indicated rows. Let $q_i$ be the $i$th prime and
$L_{R,p}=\operatorname{lcm}_{i\le R}\operatorname{ord}_p(q_i)$.

\begin{theorem}\label{th:r14oblique}
Suppose $b\ne c$ and put $M=\max(|b|,|c|,|b-c|)$.
For all sufficiently large $p$ the following hold uniformly in
$B_*,C_*$ and the interval.
\begin{enumerate}
\item The edge and five lower rows leave at most
$K_{b,c}\lceil N/L_{4,p}\rceil$ integers. If we also require the
lower rows $m=(q_i+1)/2$ for $5\le i\le R$, where $R\ge4$ and $q_R<p$,
the bound becomes
\[
           K_{b,c}M^{R-4}\lceil N/L_{R,p}\rceil .
\]
The threshold for $p$ and the constant $K_{b,c}$ are independent of $R$.
\item Without the edge, the same lower rows, starting with $1$ through
$5$, leave for each fixed $R\ge4$ at most
\[
 O_{b,c,R}\bigl(N^{1/R}+N/(\log p)^{R-1}\bigr).
\]
In particular $R=5$ uses precisely the six lower rows.
\item In a full period the number passing all rows is
$O_{b,c}(p\exp(-\kappa_{b,c}\log p/\log\log p))$ for some
$\kappa_{b,c}>0$. For almost all primes it is at most
$\exp(O_{b,c}(\sqrt{\log p}))$, simultaneously for every translate.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. One coordinate per prime.}
Work over $F=\overline{\mathbb F}_p$. At a prime $q$ write
\[
      \psi(q)=q^{B_*}u_q^c,\qquad \chi(q)=q^{C_*}u_q^{-b}.
\]
Initially the $u_q$ are independent torus coordinates. An actual
point has $u_q=q^k$. The map to each pair of powers is invertible
on its image by B\'ezout's identity.
In the notation of Theorem~\ref{th:r9slopes}, put $T=Xx$,
$\eta=-c/b$ and $r=1/(1+\eta)$. For any valuation trivial on $F$,
\[
 v(x)=r v(T),\quad v(Y)=\eta v(z),\quad
 v(Z)=\eta v(t),\quad v(J)=\eta v(w).
\]
In particular the exponents in these formulas are rational numbers
even in positive characteristic.

The first two lower rows give
\[
 V=-1-7z/3,\quad B=E/2+V/6,\quad C=E/2-V/6,\quad
 U=4E-V/3,\quad 12E(T-3)=7z-9 .
\]
The next three rows, by the expansions
\eqref{eq:r9lowerone}--\eqref{eq:r9lowerthree}, have the form
\begin{align}
 0&=a_0T/x^2+Z(d_1x-14t),\label{eq:r14third}\\
 0&=Y(f_0+g_0t)+Jt(h_0z-21w),\label{eq:r14fourth}\\
 0&=G+Hw,\qquad G=\alpha Y+\beta_0T^3z/x^2,\nonumber\\
 H&=\kappa_0T^3z/x^3+(\delta_0Tx^2-28Tz^2)Y^2.\label{eq:r14fifth}
\end{align}
Here the scalar factors in order are
\[
\begin{array}{ll}
 a_0=18U-32,&d_1=(-16-69B+3C)/2,\\
 f_0=-117-162(B-C),&g_0=-153+54U,\\
 h_0=-17-90B-30C,&\alpha=-504+270U,\\
 \beta_0=-272-600B+240C,&\kappa_0=-416+120U,\\
 \delta_0=(-60-375B-195C)/2.&
\end{array}
\]
These expansions only use $4ET=3U-4$ to combine the endpoint terms.
Thus they hold before imposing the edge, also at $E=0$.
Given $z,E,T$, the coordinates at $2,3$ have finitely many choices
since $c-b$ and $b$ are nonzero. In \eqref{eq:r14third} the term
$-14Zt$ has exponent $c-b$ in $u_5$, different from $0,c$,
with nonzero coefficient. Similarly $-21Jtw$ determines finitely
many choices at $7$ in \eqref{eq:r14fourth}.

With the edge, $E=(3U+V)/12$ and $U$ is as in Step 1 of
Theorem~\ref{th:mixedthin}. In particular $E\ne0$ and $T$ is a
rational function of $z$. We will rule out transcendental $z$
on any component. Without the edge, to prove dimension at most
one it suffices to rule out algebraically independent $z,T$.
Indeed $T=3$ forces $z=9/7$ and then only $E$ could remain free.
In both proposed cases all coordinates lie in a finite extension
of the rational function field in $z$ or in $z,T$.
We extend the indicated orders of vanishing to that field and
normalize them to agree with the original orders.

\emph{Step 2. The place $z=0$.}
In the case without the edge keep $T$ transcendental at this place.
In both cases $T,x$ and all nine scalar factors above are units.
For the edge the values in the order
$(T,a_0,d_1,f_0,g_0,h_0,\alpha,\beta_0,\kappa_0,\delta_0)$
are obtained by putting $V=-1$ and $U=-3$ or $4$.
Without the edge, $E=-3/(4(T-3))$ is nonconstant there, and the
same nonvanishing follows by specializing to $U=4$.
Equation~\eqref{eq:r14third} forces $v(t)=0$.
Indeed if $v(t)>0$ the two summands have orders $0,\eta v(t)$,
and if $v(t)<0$ they have orders $0,(1+\eta)v(t)$.
Neither pair can agree.

Suppose first $\eta>0$. We have
\[
 v(G)=\min(\eta,1)\quad(\eta\ne1),\qquad
 v(H)=\min(1,2\eta)\quad(2\eta\ne1).
\]
At a tie the corresponding minimum is a lower bound.
For $0<\eta<1$ we obtain $v(w)<0$, since $G\ne0$.
The last summand of \eqref{eq:r14fourth} then has negative order
$(1+\eta)v(w)$ while the first has order at least $\eta$.
For $\eta>1$, $v(w)=0$, giving the same contradiction with orders
zero and at least $\eta$.

When $\eta=1$, $Y/z,Z/t,x^2/T$ are nonzero constants.
Since $v(H)=1$, we have $v(w)\ge0$, and equality is impossible
as before. Thus $v(w)\ge1$ since $G$ is rational in $z,T$.
Without the edge this would require
\[
           \alpha(Y/z)+\beta_0T^2/(x^2/T)=0
\]
identically at $z=0$. As $T$ tends to infinity there, $E$ tends
to zero and $\beta_0$ tends to $-132$, which precludes the identity.
With the edge, the last summand of \eqref{eq:r14fourth} has order
at least two. Thus $t$ has residue $-f_0/g_0$, the same nonzero
value at all places over zero. So does $Z$ up to the fixed factor
$Z/t$. But $T$ has a simple pole, as checked below. Consequently
$x^2=(x^2/T)T$ defines a quadratic extension in which the two
residues of $x$ at zero are opposite. Both places extend to the
full field. Subtracting the reductions of \eqref{eq:r14third}
gives $2Zd_1x=0$ in the residue field, a contradiction.

For later use, if $\eta=-2$ then $v(G)=-2$, $v(H)=-4$ and
$v(w)=2$. The last summand of \eqref{eq:r14fourth} has order
$-4+1=-3$ against at least $-2$, also impossible.

\emph{Step 3. A pole of $T$ for the remaining negative slopes.}
Without the edge take $T=\infty$ keeping $z$ transcendental.
With the edge take any zero of $E$. These are simple poles of
$T$ with $z,a_0,d_1,f_0,h_0,\beta_0,\kappa_0,\delta_0$ units.
Indeed the two edge polynomials $E$ are
$-(21z^2-77z+30)/36$ and $(33-7z)/36$.
The first has irrational roots, and at $E=0$ each listed factor
and $3U-4$ is a nonzero affine polynomial or constant in $z$.
For the second one substitutes $z=33/7$.
The same substitutions verify the assertion for transcendental
$z$ at $T=\infty$. The file \texttt{verify\_oblique.py} checks
the scalar tests over the rationals, so only finitely many
characteristics need be omitted.

Write $d(F_1)=-v(F_1)$ for pole order with $d(T)=1$.
Now $d(x)=r$ and $d(Y)=0$. If $-1<\eta<0$, then $r>1$ and
\[
 d(G)\le\max(0,3-2r),\qquad d(H)=1+2r .
\]
If $\eta<-1$, then $r<0$ and
$d(G)=3-2r$, $d(H)=3-3r$. Thus always $d(w)<0$ and
$d(J)=\eta d(w)>0$. Solving \eqref{eq:r14fourth} for $t$ gives
\[
       t=-Yf_0/\{Yg_0+J(h_0z-21w)\},\qquad d(t)=-d(J)<0 .
\]
For $r>1$ the two orders in \eqref{eq:r14third} are
$1-2r<0$ and $\eta d(t)+r>0$, impossible.
For $r<0$ we have $d(w)=r$, $d(t)=-\eta r=r-1$.
Equality of the two orders now requires
\[
        1-2r=\eta(r-1)+r,\qquad (2r-1)(r+1)=0 .
\]
The negative solution $r=-1$ means $\eta=-2$, already excluded.
This finishes both dimension assertions.

\emph{Step 4. Continuing the rows.}
The initial zero-dimensional locus with the edge has bounded cardinality
$K_{b,c}$ by B\'ezout. Explicitly one can clear powers of the four
$u_q$, adjoin inverse coordinates and use the product of the degrees
of the fixed list of equations. Without the edge its degree is bounded
in exactly the same way. These bounds do not involve the translate.

At $q=2m-1$ prime, $q<p$, put $R'=\binom qm/q$ and
$S=\binom{q-1}m=(m-1)R'$. The two terminal terms combine as in
Theorem~\ref{th:fullrecovery}. The only further term involving $q$
is $(j,u)=(m-1,0)$ because its middle binomial is $qR'$.
Accordingly the new row is
\begin{equation}\label{eq:r14continuation}
  0=F_m+\psi(R')\chi(R')
    \{A_m\chi(m-1)\psi(q)-7(m-1)\psi(q)\chi(q)\},
\end{equation}
where $F_m$ uses only previous primes, and substitution into
$m^2D_{m,m-1,0}$ gives
\[
 A_m=3m-5+\tfrac m2(-3B+9C)
             -m(m-1)(2mE+2-B-4C).
\]
All binomials are units since $2m=q+1<p$.
The three exponents of $u_q$ are $0,c,c-b$ with nonzero coefficient
at $c-b$. Clearing their minimum gives degree at most $M$.
Each step therefore has at most $M$ choices and never increases
dimension. Each full tuple gives at most one class of $k$ modulo
$L_{R,p}$. This proves part (1). For fixed $R$ without the edge
project to the $R$ torus coordinates. The image closure has dimension
at most one and bounded degree. Apply \eqref{eq:prodall} to
$(q_1,\ldots,q_R)^k$ to prove part (2).

\emph{Step 5. Letting the number of rows grow.}
For every integer $h\ge1$ with $hR\log q_R<\log p$ the products
$\prod_{i\le R}q_i^{e_i}$, $0\le e_i\le h$, are distinct positive
integers below $p$. They belong modulo $p$ to a cyclic group of
order $L_{R,p}$, so $L_{R,p}\ge(h+1)^R$.
Take $h=2M$ and $R=\lfloor\log p/(4h\log\log p)\rfloor$.
The prime number theorem gives $\log q_R\le2\log\log p$ for
large $p$. The first estimate of part (3) follows from part (1)
since $M/(h+1)<1$.

For $X/2<p\le X$ take $R=\lfloor\sqrt{\log X}\rfloor$ and
$h=\lfloor X^{1/(R+1)}/4\rfloor$.
If $L_{R,p}<(h+1)^R$, a collision now makes $p$ divide
\[
    \prod_{e_i>0}q_i^{e_i}-\prod_{e_i<0}q_i^{-e_i}
\]
for a nonzero vector with $|e_i|\le h$.
There are at most $(3h)^R$ such vectors and each displayed integer
is nonzero of logarithmic absolute value at most $Rh\log q_R$.
Consequently the sum of $\log p$ over exceptional primes is
at most
\[
        (3h)^R Rh\log q_R\le
        \tfrac14(3/4)^R R(\log q_R)X=o(X).
\]
Outside this set $L_{R,p}\ge4^{-R}X^{R/(R+1)}$.
Part (1) bounds a full period by
\[
 O_{b,c}((4M)^R X^{1/(R+1)})=\exp(O_{b,c}(\sqrt{\log X})).
\]
Dyadic summation gives the asserted relative density.
\end{proof}

\begin{proposition}\label{pr:r14sum}
On a line $B+C\equiv D\bmod(p-1)$ the edge and five lower rows
determine $z,x$ up to an absolutely bounded list.
For each entry every successive prime power pair is unique if
it exists, with at most three exceptional prime indices at which
a free choice may be needed. Among indices $m\le p^{1/13}$ there
is at most one exception for sufficiently large $p$.
In particular, for any fixed $R\ge4$
the rows of part (1) of Theorem~\ref{th:r14oblique} leave at most
\[
             O_R(N^{1/R}+N/(\log p)^{R-1})
\]
integers on this line for sufficiently large $p$.
If no exception occurs through $q_R$ for any entry, the bound is
$O(\lceil N/L_{R,p}\rceil)$ with an absolute constant.
\end{proposition}

\begin{proof}
Write $s_j=j^D$. The rational function $T(z)$ has a pole, so
$T=s_2$ gives finitely many $z$, at most two. Thus $Y=s_3/z$
is fixed. Use $Zt=s_5$ and $Jw=s_7$ to rewrite the three rows as
\begin{align*}
 0&=a_0T/x^2+d_1xZ-14s_5,\\
 0&=Y f_0 Z+Yg_0s_5+s_5(h_0zJ-21s_7),\\
 0&=JG+s_7 H .
\end{align*}
For either edge choice the following gcds in $\mathbb Q[z]$ are one,
as checked by \texttt{verify\_oblique.py}.
\[
 (d_1,h_0a_0),\qquad (h_0,f_0),\qquad
 (\delta_0,\beta_0 f_0 a_0).
\]
If $d_1=0$ the first equation gives at most two $x$.
If $h_0=0$ the second fixes $Z$ and the first is a nonzero cubic
after multiplication by $x^2$.
Otherwise
\[
              Z=\frac{14s_5}{d_1x}-\frac{a_0T}{d_1x^3},
       \qquad J=\frac{21s_7-Yg_0-Y f_0 Z/s_5}{h_0z}.
\]
In $JG+s_7H$ the coefficient of $x^2$ is $s_7\delta_0TY^2$.
If it vanishes, the coefficient of $x^{-5}$ is
\[
     \frac{Y f_0 a_0 T}{s_5h_0z d_1}\,\beta_0T^3z\ne0.
\]
There are at most seven nonzero roots in either case.

Starting again from each $z,x$, use \eqref{eq:r14continuation}
from $q=5$ onward with $\psi(q)\chi(q)=s_q$.
The equation is linear in $\psi(q)$ with nonzero slope unless
$A_m=0$. This is a cubic in $m$ with leading coefficient $-2E\ne0$.
All indices $m=(q+1)/2$ are distinct modulo $p$.
The at most three exceptional indices are thus known before
the induction starts. In the absence of an exception the list of at
most fourteen entries suffices directly.

We prove that two small indices cannot both be exceptional.
Substitute the edge formulas into $P_m=72A_m$, so $P_m\in\Z[m,z]$.
For $a=1,2$ respectively these polynomials are
\begin{align*}
 P_m={}&(84m^3-189m^2+42m)z^2+(-308m^3+777m^2-70m)z\\
       &\hspace{16mm}+120m^3-378m^2+456m-360,\\
 P_m={}&(28m^3+21m^2+98m)z-132m^3+189m^2+330m-360 .
\end{align*}
Write $e=3-a$ and form
\[
       D(m,n)=\operatorname{Res}_z(P_m,P_n)/(m-n)^e .
\]
This is integral since one may subtract each of the $e$ shifts
of $P_m$ from the corresponding shift of $P_n$ in the Sylvester
matrix and extract $n-m$ from that row. For $m<n$ the following
coefficient checks certify nonvanishing. Substitute $m=d+v$,
$n=d+v+1+l$ and expand in $v,l$.
\[
\begin{array}{cc|rrr}
 a&d&\#\text{ terms}&\text{minimum}&\text{maximum}\\ \hline
 1&9&35&-834687865156320&-81285120\\
 2&3&12&8064&2665656
\end{array}
\]
The signs and nonzero constant term suffice for $v,l\ge0$.
In the first case, for each $3\le m\le8$ the quartic $D(m,n)$
has no rational root, as checked by factoring over $\mathbb Q$
in \texttt{verify\_oblique.py}. Thus the resultant is a nonzero
integer for every $3\le m<n$. Its absolute value is $O(n^{12})$
since the Sylvester matrix has at most four rows of entries
$O(n^3)$. For $n\le p^{1/13}$ this is less than $p$ once $p$
is sufficiently large, proving the claim. With fixed $R$, at most
one dimension can therefore be added in the induction.
Equation~\eqref{eq:prodall} gives the stated bound.
\end{proof}

These results constrain each translate separately. They allow
an isolated surviving point, so the three mixed conjectures
remain distinct from the bounds proved here.

The fibre bounds refer to power classes admitting a lift.
They allow an isolated pair and leave
Conjectures~\ref{conj:r9edge}, \ref{conj:r9uniform}
and~\ref{conj:lower6} open.

\section{Orders of the characters in the mixed square case}
\label{sec:cycloIV16}

The tests in Conjectures~\ref{conj:r9edge}, \ref{conj:r9uniform}
and~\ref{conj:lower6} use the exponents in two different ways.
Their coefficients involve reduction modulo $p$, while the
powers only see the exponents modulo $p-1$. We first remove the
linear residues. Passing to complex roots of unity then gives an
obstruction governed by the orders of the remaining values.

Take $p\ge7$, $A=2$, $B,C>0$. Define in $\F_p^\times$
\[
 X=2^{B+C},\qquad Z=3^C,\qquad
 R=(2/5)^B4^{-C},\qquad S=(5/2)^C .
\]
Let $d$ be the order of $(X,R,S,Z)$, namely the least common
multiple of its four coordinate orders, and $e$ the order of
$(X,Z)$. Both divide $h=(p-1)/\gcd(p-1,B,C)$.
Here $\varphi$ denotes Euler's function.

\begin{theorem}\label{th:cycloIV16}
If $Q_1,Q_2,Q_3$ vanish modulo $p$, then
$p\le1648^{\varphi(d)}$. If \eqref{eq:fmm1} and \eqref{eq:fmm2}
hold, then $p\le560^{\varphi(e)}$ for $p\equiv1\bmod3$ and
$p\le112^{\varphi(e)}$ for $p\equiv2\bmod3$.
For any positive function $\omega(p)\to\infty$ the following
claims hold outside a set of primes of relative density zero,
simultaneously for all choices of $B,C$:
\begin{enumerate}
\item The three lower rows require $d>p^{1/5}/\omega(p)$.
\item The two edge equations require $e>p^{1/3}/\omega(p)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. The three lower rows.}
Divide \eqref{eq:ninechars} by $3g$ in the notation of its proof.
Substituting $t/g=4R$ and $h_{\rm old}/g=S$, where $h_{\rm old}$
denotes the earlier $10^C$, gives
\begin{align*}
 H(X,R,S,Z)={}&16XR(7Z-13)+X(112Z-16-112S)\\
 &+192R+147-413Z+336S=0.
\end{align*}
This necessary condition holds even when elimination of the
linear residues has a singular pivot.

\emph{Step 2. Absence of torsion zeros.}
Suppose all four arguments were complex roots of unity with
$H=0$. In their ring of integers, $147-413Z$ is divisible by
$16$. Since $147+413=560$ and $\gcd(413,16)=1$, it follows that
$1+Z$ is divisible by $16$. Every conjugate of $1+Z$ has
absolute value at most two. If it were nonzero, its absolute
norm in a field of degree $n$ would be both at least $16^n$
and at most $2^n$. Hence $Z=-1$. Dividing by $16$ leaves
\[
 (20X-12)R+(7X-21)S=35-8X.
\]
If $X$ has order $n\ge16$, choose a cyclotomic automorphism
sending it to $\exp(2\pi i/n)$. Then $\Re X\ge\cos(\pi/8)>9/10$.
The squares of the two coefficient moduli on the left are
$544-480\Re X<112$ and $490-294\Re X<226$.
But $\sqrt{112}+\sqrt{226}<27\le |35-8X|$, a contradiction.

For $1\le n\le15$ write $x=X$ and $y=R$. Taking squared
moduli after moving the first term to the right and multiplying
by $xy$ gives
\begin{align*}
 K(x,y)={}&(35-8x-(20x-12)y)((35x-8)y-(20-12x))\\
 &-(7x-21)(7-21x)y=0 .
\end{align*}
Its quadratic coefficient $-(20x-12)(35x-8)$ is nonzero.
Thus $[\mathbb Q(y):\mathbb Q]\le2\varphi(n)\le24$.
If $y$ has order $k$, this gives $k\le1152$, since
$\varphi(k)^2/k=\prod_{q^a\parallel k}q^{a-2}(q-1)^2\ge1/2$.
Only $q=2$, $a=1$ can contribute a factor below one.

For precision we give the entire finite test. Form
$F_n(y)=\operatorname{Res}_x(\Phi_n(x),K(x,y))$, with $\Phi_n$
the cyclotomic polynomial. For each $n=1,\ldots,15$ its degree
is $2\varphi(n)$. Among $1\le k\le1152$ there are $53$ values
with $\varphi(k)\le24$. For each $n$ the number of zero remainders
of $F_n$ upon division by these $53$ monic polynomials $\Phi_k$
is zero. The script \texttt{IV\_torsion.py} computes these
integer remainders. A possible $y$ would force a zero remainder
because $\Phi_k$ is its minimal polynomial. This completes the
torsion exclusion.

\emph{Step 3. Edge equations.}
Write $N=3U-4$. Then $4E=(N+3-7Z/3)/3$ and
$4EX=N$. Substituting \eqref{eq:fmm2} gives respectively
\[
 H_1=9(28Z-7Z^2-13)-(77Z-21Z^2-30)X,\qquad
 H_2=72-(33-7Z)X
\]
with $H_a=0$ for $a=p\bmod3$. Neither polynomial has a zero on
the complex unit torus. Indeed $|N|\ge8$ by the reverse triangle
inequality in the first case and $N=8$ in the second, whereas
$|4E|\le(|N|+16/3)/3<|N|$.

\emph{Step 4. Reduction and counting primes.}
Let $F$ denote any of $H,H_1,H_2$ and let $m$ be the joint order
of the arguments in the finite field. Express the arguments as
powers of one generator of the group of order $m$. Lifting this
generator to a complex primitive $m$th root gives a nonzero
algebraic integer by the preceding steps. Its norm is divisible by
$p$ since evaluation of the root at the chosen generator defines
a homomorphism to $\F_p$ and the norm contains the original
factor. Each conjugate is bounded by the sum of the absolute
coefficients, respectively $1648,560,112$. This proves the
pointwise assertions.

For $F$ in $s$ variables the product of its values over all
$m^s$ tuples of $m$th roots of unity is a nonzero rational integer
by Galois invariance. Its absolute logarithmic size is at most
$m^s\log 1648$. Any prime in question divides this integer.
For $P/2<p\le P$ and $m\le P^{1/(s+1)}/\inf_{u>P/2}\omega(u)$,
summing over $m$ gives total prime logarithmic weight $o(P)$.
The two possible edge polynomials contribute only a factor of two.
Dividing by $\log(P/2)$ and summing dyadically proves the assertions
with $s=4,2$ respectively.
\end{proof}

\subsection{An exact finite test at any fixed exponent order}
\begin{proposition}\label{prop:orderIV16}
For each fixed $h$ the three mixed conjectures at the beginning of
this section, restricted to $(p-1)/\gcd(p-1,B,C)=h$, are decidable
by a finite computation. For
\[
 h\in\{1,2,\ldots,18,20,24,30\},\qquad p\ge7,
\]
at least one of $Q_1,\ldots,Q_5$ is nonzero. No edge condition is
needed in this assertion.
\end{proposition}
\begin{proof}
\emph{Step 1. A complete finite list of possible primes.}
Since $d\mid h$, all four arguments of $H$ are powers of a common
primitive $h$th root in $\F_p$. For $0\le i,j,k,l<h$ put
\[
 W(t)=H(t^i,t^j,t^k,t^l)\bmod\Phi_h(t),\qquad
 N=|\operatorname{Res}_t(\Phi_h(t),W(t))|.
\]
The resultant equals the product of $W$ at all primitive roots,
before the absolute value is taken. Thus $N>0$ by
Theorem~\ref{th:cycloIV16} and each possible $p$ divides at least
one such $N$. Multiplying all four indices by any unit modulo
$h$ permutes these factors. Keep only the lexicographically first
tuple of each orbit. Within each $h$, factor each distinct norm
once and retain the distinct prime divisors $p\ge7$ with
$p\equiv1\pmod h$.

\emph{Step 2. Recover the power classes.}
For each such prime take $o=(p-1)/h$ and enumerate
\[
 b=io,\quad c=jo,\quad 1\le i,j\le h,\quad \gcd(i,j,h)=1 .
\]
Indeed $o$ is exactly the common divisor $\gcd(p-1,B,C)$.
Taking positive representatives also gives the correct powers
at base zero. Evaluate $H$ at the four field values obtained from
$b,c$ and discard nonzeros.

\emph{Step 3. Solve for the linear classes.}
By the Chinese remainder theorem the two residues
$B_0,C_0\bmod p$ are free, independently of $b,c$. In
(6.2)\,\cite{P06} use $b,c$ on the powers and $B_0,C_0$ in the
coefficients. Write the resulting $4Q_m$ as $aB_0+d'C_0+y$.
Its evaluations at $(0,0),(1,0),(0,1)$ give $y,a+y,d'+y$.
Discard a nonzero constant equation and ignore zero equations.
Store the first nonconstant row $(u,v,w)$. A later row with
$\Delta=ud'-va=0$ is consistent with it exactly when
$uy-wa=vy-wd'=0$. When $\Delta\ne0$ the only possible pair is
\[
 B_0=(vy-d'w)/\Delta,\qquad C_0=(aw-uy)/\Delta .
\]
Test this pair on every required row. In the absence of an
independent pair, all consistent systems of rank at most one
have solutions. One can enumerate those solutions and impose
any additional rows or edge equations. This gives a finite
decision for each $h$, including singular cases. The prime five
is already classified in Proposition~\ref{prop:fmmixed}.

\emph{Step 4. The specified orders.}
These are exactly the orders with $h\le18$ or
$\varphi(h)\le8$. Indeed $\varphi(h)^2\ge h/2$ reduces the
second test to $h\le128$, and direct counting of reduced residues
adds only $20,24,30$. The programs \texttt{IV\_smallorders.py},
\texttt{IV\_17.py} and \texttt{IV\_more.py} use integer
polynomials, verify the products of the norm factors and check
primality of the retained factors. For $h=17$ the first nonzero
entry can be normalized to one, so the number of orbits is
$1+(17^4-1)/16=5221$. Here are the totals, counting the distinct
norms separately at each order.
\[
\begin{array}{c|r|r|r}
 h&\text{orbits}&\text{norms}&\text{pairs }(h,p)\\\hline
 1,\ldots,16,18&55124&55049&71094\\
 17&5221&5221&11786\\
 20&21352&21348&28546\\
 24&44936&44907&56534\\
 30&102992&102968&136730\\\hline
 \text{total}&229625&229493&304690
\end{array}
\]
Through row five the number of consistent systems is zero.
The file \texttt{IV\_all\_orders.txt} reports the individual counts.
This proves the assertion for all primes in these classes,
including primes beyond the range of the next computation.
\end{proof}

\subsection{An extension of the search with edge conditions}
\begin{proposition}\label{prop:gpuIV16}
Proposition~\ref{prop:uniformmillion} holds with $2\cdot10^6$
replaced by $2\,100\,000$. In the additional interval the edge
conditions and the first four lower rows already have no solution.
\end{proposition}
\begin{proof}
In $2\,000\,000<p\le2\,100\,000$ every base used in the edge
sieve is a unit. For each $c\bmod(p-1)$ compute $V,U$ from
\eqref{eq:fmm1}--\eqref{eq:fmm2}, then set
$C_0=(U-V)/8$, $B_0=C_0+V/3$ and $E=B_0+C_0$.
The GPU stores every $i\bmod(p-1)$ in the list for $2^i$ by an
atomic exchange of the head index. The next kernel traverses the
entire list at $(3U-4)/(4E)$ if $E\ne0$. If $E=0$ it visits all
indices for $3U=4$ and none otherwise. With $b=i-c\bmod(p-1)$,
the third test is
\[
 4\cdot4^b(9U-16)+(-16-69B_0+3C_0)4^c10^b-28\cdot10^i=0 .
\]
The unreduced arguments of the unsigned modular operations are
nonnegative by the additions of multiples of $p$ in the code.
The intermediate linear expressions fit below $80p<2^{32}$.
The largest products are either below $p^3$ (three reduced
factors) or bounded by $80p^2+100p$, both below $2^{64}$.
For such an input $x$ and $M=\lfloor 2^{64}/p\rfloor$,
\[
 x/p-1<xM/2^{64}\le x/p.
\]
The high half of the product gives a quotient short by at most one,
so the preliminary remainder lies in $[0,2p)$ and a single
conditional subtraction suffices. The output buffer is checked
for overflow after each batch.

For $6\,872$ primes, the $14\,085\,923\,296$ choices of $(p,c)$
give $14\,085\,247\,042$ pairs after the edge and linear tests.
All $6\,895$ survivors of row three pass direct evaluation of
(6.2)\,\cite{P06} for the first three rows on the CPU and none passes
row four. The files \texttt{IV\_edge.py} and
\texttt{IV\_edge\_gpu.txt} give the calculation and output.
For the primes at zero-based indices $0,750,\ldots,6750$ and
the last prime, \texttt{IV\_cpu.cpp} independently uses the order
of two to generate each list. All eleven counts and sorted
survivor lists agree. The conclusion uses the exhaustive interval
calculation. The sample serves as a separate implementation check.
\end{proof}

\section{Two projections and an intrinsic order test}
\label{sec:project17}
We return to Conjectures~\ref{conj:r9edge}, \ref{conj:r9uniform}
and~\ref{conj:lower6}. Use $X,R,S,Z,d,e,h,H,H_1,H_2$ from
Section~\ref{sec:cycloIV16}, and write $a=p\bmod 3$. The equations
$H=H_a=0$ are necessary for the edge together with the first three
lower rows. Write $m_Z$ for the order of $(R,S,Z)$ and $m_X$ for
the order of $(R,S,X)$.

\begin{theorem}\label{th:project17}
If $p\ge7$ and $H=H_a=0$, then
\[
 p\le U_a^{\varphi(m_Z)},\qquad p\le V_a^{\varphi(m_X)},\qquad
 (U_1,U_2)=(8464,2120),\quad (V_1,V_2)=(363098,295).
\]
For every $\omega(p)\to+\infty$, outside a set of primes of relative
density zero, every such solution satisfies
$\min(m_Z,m_X)>p^{1/4}/\omega(p)$.
Either projected order by itself gives a finite decision procedure
for the edge and uniformity problems when that order is fixed.
\end{theorem}
\begin{proof}
\emph{Step 1. Two eliminations, including exceptional factors.}
At $p=7$ the equation $H_1=0$ gives $2(X+1)=0$, impossible because
$X$ belongs to $\{1,2,4\}$. For larger primes reduce the following
identities from $\mathbb Z$. Put
\begin{align*}
 G_1&=(1008Z^2-4032Z+2064)R+336S-231Z^2+511Z-282,\\
 G_2&=960R-336S+413Z-411,\\
 J_2&=40RX-14SX+64X-177,\\
 J_1&=(4544X^2-1152X-6912)R^2\\
    &\quad+(-112X^2+6048X-24192)RS\\
    &\quad+(9280X^2-46420X+48888)R\\
    &\quad+(-2352X^2+14112X-21168)S^2\\
    &\quad+(7952X^2-51835X+85554)S-2176X^2+12488X-17913.
\end{align*}
Writing $H=AX+B$ gives
\[
 A=16R(7Z-13)+112Z-16-112S,\quad B=192R+147-413Z+336S .
\]
For $H_a=CX+D$ the resultant is $AD-BC$. In the other
direction write $H=LZ+M$, where
\[
 L=112XR+112X-413,\quad
 M=-208XR-16X-112XS+192R+147+336S.
\]
For $H_1=(21X-63)Z^2+(252-77X)Z+30X-117$ substitution gives
$(21X-63)M^2-(252-77X)LM+(30X-117)L^2$.
For $H_2$ use $(72-33X)L-7XM$. Collecting powers gives
\begin{align*}
 \operatorname{Res}_X(H,H_1)&=-(7Z-9)G_1,&
 \operatorname{Res}_X(H,H_2)&=(7Z-9)G_2,\\
 \operatorname{Res}_Z(H,H_1)&=-112(X-3)J_1,&
 \operatorname{Res}_Z(H,H_2)&=-56(X-3)J_2 .
\end{align*}
These identities are polynomial, so vanishing leading coefficients
cause no loss. In particular we retain $7Z-9$ and $X-3$. Setting
$X=3$ in either edge polynomial gives $3(7Z-9)$. Conversely at
$Z=9/7$ the two polynomials are nonzero scalar multiples of $X-3$
for $p>7$.

\emph{Step 2. The projection omitting $X$.}
Suppose $R,S,Z$ are complex roots of unity. If $G_1=0$ then
\[
 -7Z^2-Z+6=-(7Z-6)(Z+1)\equiv0\pmod{16}
\]
in the cyclotomic integer ring. Its conjugates have absolute value
at most $14$. A nonzero multiple of $16$ in this ring of degree
$n$ has absolute norm at least $16^n$. Thus the expression is zero,
and $Z=-1$. Substitution and division by $16$ give
$444R+21S-64=0$, impossible since $444>21+64$.
For $G_2=0$ reduction modulo $16$ gives $5-3Z\equiv0$, whence
$Z-7\equiv0$ since $3$ is invertible. The conjugate bound $8<16$
would force $Z=7$.

\emph{Step 3. The projection omitting $Z$.}
For $J_2$ one has $40+14+64<177$. If $J_1=0$, reduction modulo
four gives $V=SX-2S-1\equiv0$. The conjugate bound is now exactly
four. If $V=0$, then $|1+2S|^2=1$ gives $\Re S=-1$, hence
$(X,S)=(1,-1)$. If $V\ne0$, equality is necessary at every
embedding in the norm bound. Equality in the triangle inequality
aligns $SX,-2S,-1$, giving $(X,S)=(-1,1)$. In the two cases
$-J_1/4$ becomes, respectively,
\[
 880R^2-7501R+14670,\qquad 304R^2-18559R-18783 .
\]
A nonreal zero on the unit circle would have its conjugate as the
second root, forcing equal leading and constant coefficients. At
$R=1,-1$ the values are $8049,23051$ and $-37038,80$. None is zero.

\emph{Step 4. Norms and counting.}
The factors $7Z-9,X-3$ have no complex unit zeros either.
Select a factor vanishing in the finite field for each projection.
For order $m$ the corresponding lift to a primitive $m$th root
has nonzero integral norm divisible by $p$ as in
Theorem~\ref{th:cycloIV16}. The sums of the absolute coefficients
for $G_1,G_2,J_1,J_2$ are the four bases in the statement. The
linear factors have smaller sums, $16$ and $4$. This proves both
bounds. For each order $m$ multiply the values of every possible
factor over all triples of $m$th roots. The logarithm of the absolute
value of this nonzero integer is $O(m^3)$. Summing up to $Y$
costs $O(Y^4)$. On $P/2<p\le P$ take
$Y=P^{1/4}/\inf_{u>P/2}\omega(u)$. The log weight is $o(P)$,
giving the density assertion by dyadic summation. For fixed order
one can therefore enumerate primes, the two positive power classes
modulo $p-1$ and the two linear residues modulo $p$ independently.
The Chinese remainder theorem realizes every pair of choices.
Test the rows through five, or through $p-1$ for uniformity by
Theorem~6.8\,\cite{P06}. The resultant identities and endpoint
arithmetic are checked in \texttt{IV\_symbolic17.py}.
\end{proof}

\subsection{Testing the actual character orders}

\begin{proposition}\label{prop:orders17}
Let $p\ge7$ and $A=2$, $B,C>0$. With the edge equations and
$e\le36$, at least one of $Q_1,\ldots,Q_4$ is nonzero.
With the same equations the first five rows suffice also for
$e\in\{38,40,42,44,48,50,54,60,66,70\}$.
Without any edge assumption, if $d\in\{1,\ldots,18,20,24\}$,
at least one of $Q_1,\ldots,Q_5$ is nonzero.
In both cases $h$ is unrestricted.
\end{proposition}
\begin{proof}
\emph{Step 1. The finite list of primes.}
Take $k=e$ and $F=H_1,H_2$ in turn in the first case, and
$k=d$, $F=H$ in the second. In the construction of
Proposition~\ref{prop:orderIV16} use $\Phi_k$. Keep index
tuples $(i_1,\ldots,i_s)$ with $\gcd(k,i_1,\ldots,i_s)=1$,
where $s=2$ or $4$. This is exact because the generated cyclic
subgroup has order $k/\gcd(k,i_1,\ldots,i_s)$. For each orbit
under multiplication by units take the least tuple and form
\[
 \left|\operatorname{Res}_t\big(\Phi_k(t),
             F(t^{i_1},\ldots,t^{i_s})\bmod\Phi_k(t)\big)\right|.
\]
These positive integers are factored completely. For each $k$ keep
the distinct prime divisors $p\ge7$ with $k\mid p-1$, also requiring
$p\bmod 3=a$ when using $H_a$. Positivity and completeness follow
from Theorem~\ref{th:cycloIV16}.

\emph{Step 2. Lifting the two power classes.}
It would be incorrect here to require $B,C$ to be multiples of
$(p-1)/k$. For a unit $v$ put
\[
 j_k(v)=\operatorname{ord}_p(v)/\gcd(k,\operatorname{ord}_p(v)).
\]
Indeed $(v^n)^k=1$ exactly when $j_k(v)\mid n$. To obtain the
order start with $p-1$ and divide the current exponent by each
prime factor as long as the reduced power still equals one.
The resulting exponent is a multiple of the order and has no
proper divisor with this property, so it equals the order.

Put $u=5/2$. Take $1\le i,c\le p-1$ representing $B+C,C$.
Run $i$ through multiples of $j_k(2)$ and $c$ through multiples
of $j_k(3)$. In the second case require $j_k(u)\mid c$ too.
With $b$ the positive representative of $i-c$, we have
\[
 X=2^i,\quad Z=3^c,\quad S=u^c,\quad
 Y=u^{-i},\quad W=(4/u)^c,\quad R=Y/W .
\]
These identities are valid even if the order of an individual
coordinate is smaller than $k$. Allowing the combined order to
divide $k$ during this step only adds tests.

\emph{Step 3. Matching without discarding a singular pivot.}
For each $c$ in the edge case solve the linear equation $H_a=0$
for $X$, keeping every $X$ if both coefficients vanish and none
if just the slope vanishes. Otherwise, in the case without the
edge, take every available $X$. Set
\[
 A'=16X(7Z-13)+192,\qquad B'=H(X,0,S,Z).
\]
As $H=A'R+B'$, the three lower rows require
$Y=-WB'/A'$ if $A'\ne0$. If $A'=0$ keep every $Y$ for $B'=0$
and none otherwise. The lists indexed by $(X,Y)$ contain every
eligible $i$, including repeated occurrences. For a long list
one may use the following equivalent search. If $i_0$ is the
first positive index at $X$ and $l=\operatorname{ord}_p(2)$,
the possible indices are $i_0+jl$. A prescribed $Y$ is possible
only if $Y/u^{-i_0}$ raised to the order of $u^{-l}$ equals one,
by cyclicity. After this test inspect the whole progression,
checking $Y$ directly. In the lower-row case require $R^k=1$.

\emph{Step 4. Restoring the linear residues.}
For the edge compute $U,V$ from \eqref{eq:fmm1}--\eqref{eq:fmm2},
put $C_0=(U-V)/8$, $B_0=C_0+V/3$ and recheck
$4X(B_0+C_0)=3U-4$. Evaluate (6.2)\,\cite{P06} with these residues
and power indices $b,c$. In the other case each row is
$\alpha B_0+\beta C_0+\gamma$ with $b,c$ fixed. Evaluate at
$(0,0),(1,0),(0,1)$ to recover the constant and the two
differences. A zero linear part requires a zero constant.
For two nonzero proportional linear parts check proportionality
of the constants by the other two minors. On finding two independent
rows solve them and test the resulting pair in every row. This
also covers systems of rank zero or one, since a consistent system
of either rank would be retained.

\emph{Step 5. Counts.}
The following are sums over the indicated $k$, counting a prime
again if it occurs at another order. A row test here means a
power pair remaining after the matching and order filters.
\[
\begin{array}{lrrrr}
 \toprule
 &\text{Orbits}&(k,p)&\text{Row tests}&\text{Survivors}\\ \midrule
 e\le36&1014&2391&52&0\\
 \text{Additional }e&1026&2665&18&0\\
 d\le18\text{ or }d=20,24&112816&162436&1978&0\\ \bottomrule
\end{array}
\]
In the first line twelve tests fail at row three and forty at
row four. In the second line seventeen fail at row four and one
at row five. In the last line eleven systems require the fifth
row in the recorded elimination. The source
\texttt{IV\_orders17.py} verifies the factorizations by prime tests
and multiplication. Its outputs \texttt{IV\_edge17.txt} and
\texttt{IV\_lower17.txt} give the counts by order.
\end{proof}

The fifth test is genuinely needed for the unrestricted edge
question. At $p=43$, take $(B,C)=(66,1537)$. Then the power indices
are $(24,25)$ and the linear residues are $(23,32)$. Directly,
$X=42$, $Z=5$, $U=14$ and $V=16$ in $\F_{43}$. Substitution in
\eqref{eq:fmm1}--\eqref{eq:fmm2} gives the edge equations.
The powers $5^6,5^{14},5^{21}$ are all different from one, so
$e=42$. Substitution into (6.2)\,\cite{P06} gives
\[
 (4Q_1,4Q_2,4Q_3,4Q_4,4Q_5,4Q_6)=(0,0,0,0,13,20)
 \quad\text{in }\F_{43}.
\]
This rules out a four-row replacement without changing the
five-row conjecture.

\subsection{A larger interval of primes}

\begin{proposition}\label{prop:gpu17}
Conjecture~\ref{conj:r9edge} holds for $7\le p\le2\,500\,000$,
and Conjecture~\ref{conj:r9uniform} holds for
$5\le p\le2\,500\,000$. For $2\,100\,000<p\le2\,500\,000$
the edge equations and just four lower rows are inconsistent.
\end{proposition}
\begin{proof}
\emph{Step 1. Range and arithmetic.}
Proposition~\ref{prop:gpuIV16} supplies the initial interval,
with Proposition~\ref{prop:fmmixed} at five. In the new interval
the sieve of Eratosthenes gives $27\,267$ primes. For each prime
the algorithm of Proposition~\ref{prop:gpuIV16} uses all $p-1$
residues $c$ and all entries in the power table at the required
value of $2^i$. In the branch $E=0$ it takes all indices precisely
when $3U=4$. This includes repeated powers and the zero exponent
class, represented by $p-1$ for positive exponents. The bounds
for unsigned arithmetic remain valid since
\[
 80p\le200\,000\,000<2^{32},\quad
 p^3\le15\,625\,000\,000\,000\,000\,000<2^{64},\quad
 80p^2+100p<2^{64}.
\]
In particular the single-correction reduction in that proposition
applies throughout. Each batch uses at most $2^{23}$ slots per
array and its output count is checked before reading the buffer.

\emph{Step 2. Enumeration and independent checks.}
The code \texttt{edge\_window.py} produced the following counts
on a GeForce RTX 3050 Laptop GPU. The two middle counts need
not decrease since the map $i\mapsto2^i$ can have multiple fibres.
\[
\begin{array}{lr}
 \toprule
 \sum_p(p-1)&62\,697\,921\,838\\
 \text{Pairs after the edge and linear conditions}&62\,701\,430\,814\\
 \text{Pairs surviving row three}&27\,256\\
 \text{Pairs surviving row four}&0\\ \bottomrule
\end{array}
\]
For all $27\,256$ pairs, arbitrary-precision integer evaluation
of (6.2)\,\cite{P06} checks rows one through three and rejects row
four. The independent program \texttt{edge\_sample.cpp} uses
the order of two and arithmetic progressions of indices at every
750th prime starting at index zero and at the final prime.
Its $38$ counts and complete sorted lists at row three coincide
with \texttt{edge\_gpu.txt}. These samples check the implementation.
The conclusion rests on the exhaustive computation together with
the earlier interval. Uniform cancellation would imply all these
tests by Proposition~\ref{prop:fmmixed} and Theorem~6.8\,\cite{P06}.
No edge-free extension of the $65\,000$ cutoff is inferred.
\end{proof}

\section{Rational shifts of the mixed square equations}
\label{sec:radical18}

The obstruction of Theorem~\ref{th:cycloIV16} concerns torsion.
We allow rational powers of the bases, with unrelated roots
of unity in different coordinates. This gives a finite test
for prescribed shifts at every prime and a lower bound for
the size of a shift at almost every prime.

Use Section~\ref{sec:cycloIV16} with $A=2$, $B,C>0$,
$p\ge7$, $a=p\bmod 3$ and
\[
 (X,R,S,Z)=(2^{B+C},(2/5)^B4^{-C},(5/2)^C,3^C).
\]
Only power residues enter this tuple. Linear factors in
(6.2)\,\cite{P06} use $B,C$ modulo $p$. The first three rows require
\begin{align*}
 H&=16XR(7Z-13)+X(112Z-16-112S)\\
  &\hspace{2em}+192R+147-413Z+336S=0.
\end{align*}
With the edge we must also have $H_a=0$, where
\begin{align*}
 H_1&=9(28Z-7Z^2-13)-(77Z-21Z^2-30)X,\\
 H_2&=72-(33-7Z)X.
\end{align*}
In characteristic zero take the positive real determination
of each rational power before multiplication by a phase.

\subsection{The edge in characteristic zero}
\begin{theorem}\label{th:edge18}
For $u,v\in\mathbb Q$ and any roots of unity $U,T$,
\[
 H_a(2^uU,3^vT)\ne0\qquad(a=1,2).
\]
\end{theorem}
\begin{proof}
\emph{Step 1. Descent of the first coordinate.}
Suppose an equality holds in a finite normal number field containing
the coordinates. Both coordinates are units at every place over
seven. In the localization away from the other primes, either
equation reduces to $2(X+1)=0$ modulo the ideal $(7)$.
Applying each automorphism $\sigma$ gives the same congruence.
Consequently $(\sigma X/X-1)/7$ is integral above seven.
The ratio $\sigma X/X$ is a root of unity, since a positive power
of $X$ is rational. This proves integrality elsewhere as well.
At each complex embedding the quotient by seven has absolute value
at most $2/7$. Its integer norm is zero. Thus $X$ is rational.
By the two-adic valuation $u$ is integral and $X=\pm2^u$.
The order of two modulo seven is three, so $X$ must be negative.

\emph{Step 2. The linear case.}
For $a=2$ we have $X=72/(33-7Z)$. Thus $Z$ is rational and
$Z>33/7$. It is a power of three with integer exponent at least
two. The denominator has three-adic valuation one, so
$v_3(X)=2-1=1$, contrary to $X=-2^u$.

\emph{Step 3. The quadratic case.}
For $a=1$ the equation is
\[
 (21X-63)Z^2+(252-77X)Z+30X-117=0 .
\]
Its discriminant is $3409X^2-21420X+34020>0$. The product and
sum of the roots are positive. Every conjugate of $Z$ is positive
and has absolute value $3^v$. Hence $Z=3^j$ with $j$ integral.
For $0<Z\le1/3$ and for $Z\ge9$ both $28Z-7Z^2-13$ and
$77Z-21Z^2-30$ are negative, by the endpoint values and the
derivatives. At $1$ and $3$ the respective pairs of values are
$(8,26)$ and $(8,12)$. In all cases $X$ is positive.
\end{proof}

\subsection{The first three rows without the edge}
\begin{theorem}\label{th:radical18}
For arbitrary $b,c\in\mathbb Q$ and roots of unity $U,V,W,T$,
\[
 H(2^{b+c}U,(2/5)^b4^{-c}V,(5/2)^cW,3^cT)\ne0.
\]
\end{theorem}
\begin{proof}
\emph{Step 1. Reduction to the half lattice.}
Suppose an equality holds. Let $K$ be a cyclotomic field containing
the phases, the roots of unity of a common denominator of $b,c$,
and $\sqrt2,\sqrt3,\sqrt5$. Adjoin the corresponding roots of $2,3,5$.
Each monomial in these radicals is an eigenvector for the Galois
group over $K$. Two such monomials have the same character if
and only if their quotient belongs to $K$. A positive quotient
$y=2^r3^s5^t$ belongs to $K$ exactly when $r,s,t\in\frac12\mathbb Z$.
Indeed, if $y\in K$, every conjugate is real because complex
conjugation is central. Since some positive power of $y$ is
rational, all conjugates equal $\pm y$. Thus $y^2$ is rational.
Taking valuations proves necessity, and the choice of $K$ suffices.

Grouping exponents at $2,3,5$ modulo $\frac12\mathbb Z$ gives
separate vanishing sums. To see this, multiply each conjugate
equation by the inverse of a given character and sum over the
group. All other character sums vanish. If $2c\notin\mathbb Z$,
the three terms in $XRZ,XZ,Z$ are separated from all others by
their exponent at three. No singleton can vanish, so all three
characters agree. The quotients force $X$ and $R$ to have trivial
character. The exponent of five in $R$ gives $2b\in\mathbb Z$,
and the exponent of two in $X$ then gives $2c\in\mathbb Z$.
If $2c\in\mathbb Z$ but $2b\notin\mathbb Z$, the only terms
with the nontrivial five-component are $XRZ,XR,R$. The last
term has a distinct two-component since $b+c$ is outside
the half lattice. This leaves the singleton $192R$. Thus
$2b,2c\in\mathbb Z$.

\emph{Step 2. The seven-primary phases.}
Modulo the ideal $(7)$, $H=0$ gives $2XR-2X+3R=0$, or
\begin{equation}\label{eq:phase18}
 2-2/R+3/X\equiv0\pmod7.
\end{equation}
All factors other than the phases are seven-units in a cyclotomic
field of conductor prime to seven. Include all prime-to-seven
parts of the phases in that field. If the remaining parts have
common order $7^t$, $t>0$, adjoin a primitive root $Y$ of that
order. The cyclotomic extension has degree $6\cdot7^{t-1}$ by
coprimality of conductors. Over the localized cyclotomic integer
ring the powers below this degree are a basis, since the combined
ring is generated by the two primitive roots. Reduce the
coefficient ring at one prime over seven, retaining $Y$ modulo
$\Phi_{7^t}$. This keeps the multiplicities of the cyclotomic
equation. Represent the three terms of \eqref{eq:phase18} with
exponents between zero and $7^t-1$. The sum must be a multiple
of $\sum_{i=0}^6Y^{i7^{t-1}}$ with quotient of degree below
$7^{t-1}$. Each nonzero quotient coefficient would produce
seven distinct terms. There are at most three. Hence the sum
vanishes as a polynomial. Each input coefficient is a unit,
so all three exponents must be zero. In particular $U,V$ have
order prime to seven.

\emph{Step 3. A bound on the field of the first pair.}
For a coordinate $D$ put $N_D=D\overline D$. These are rational
seven-units. Conjugate \eqref{eq:phase18} and substitute
$1/\overline D=D/N_D$ to obtain
\[
 R\equiv N_R+\frac{3N_R}{2N_X}X\pmod7.
\]
Call the two coefficients $\alpha,\beta$. Substitution into
$2XR-2X+3R$ gives
\[
 2\beta X^2+(2\alpha-2+3\beta)X+3\alpha\equiv0\pmod7.
\]
The leading coefficient $2\beta=3N_R/N_X$ is a seven-unit.
Both $N_R$ and $N_X$ are rational and hence fixed by each
conjugation. Reducing all conjugates at the same prime over
seven therefore gives a single quadratic in the residue field.
Each of its at most two roots determines the reduction of $R$
from the linear relation above. Ratios of conjugates
of either coordinate are roots of unity of order prime to
seven, including signs of square roots. Reduction is injective
on these roots because $Y^n-1$ is separable if $7\nmid n$.
Consequently $K_0=\mathbb Q(X,R)$ has degree at most two.

\emph{Step 4. The remaining pair.}
Write $H=A_0+A_1Z+A_2S$ with
\[
 A_0=-208XR-16X+192R+147,\quad A_1=112XR+112X-413,
 \quad A_2=336-112X .
\]
Here $A_2\ne0$ since $2^{b+c}\ne3$. If $A_0A_1\ne0$, multiply
the original equation for $S$ by its conjugate and then by $Z$.
The resulting equation is
\[
 (A_0+A_1Z)(\overline A_0Z+\overline A_1N_Z)
       =A_2\overline A_2N_S Z.
\]
This is quadratic over the conjugation-stable field $K_0$,
and $S=-(A_0+A_1Z)/A_2$. If $A_1=0$, keep $S=-A_0/A_2$
and take $Z=3^c$. If $A_0=0$ but $A_1\ne0$, keep the ratio
$S/Z=-A_1/A_2$ and again take $Z=3^c$. The replacements
preserve the necessary absolute values and change only phases.
Both coefficients cannot vanish since that would force $S=0$.
Thus if a solution exists, one exists with
$[\mathbb Q(X,R,S,Z):\mathbb Q]\le4$. The square of each
phase is $D^2/N_D$ in this field. Its order belongs to
$1,2,3,4,5,6,8,10,12$, the integers of totient at most four.
Hence each phase has order dividing $240$.

\emph{Step 5. Finite certificates, the integral case.}
For integral $b,c$, the four phases themselves generate
a cyclotomic field of degree at most four. The first two
generate a field of degree at most two. If the joint order
were five or ten, the first two phases would be rational.
In the nondegenerate case Step 4 bounds the degree of this
solution by two, which excludes joint order five or ten. In
the degenerate case the replacement has rational coordinates
and can be used instead. The other orders
divide eight or twelve. For $n=8,12$ enumerate the four phase
exponents modulo $n$, retaining the least quadruple under
simultaneous multiplication by $(\mathbb Z/n)^\times$.
Retain only pairs in the first two coordinates with joint
order dividing four or six. At a prime $p\equiv1\pmod n$,
choose a root of order $n$. Every characteristic-zero
solution must give zero under each of the cyclotomic embeddings
determined by unit powers of this root. The residues of $b,c$
are lifted at each successive prime from a modulus $M$ to
$\operatorname{lcm}(M,p-1)$, beginning at $M=1$.
The exact code \texttt{IV\_torsion18.py} implements this
enumeration. For $n=12$, the initial $2120$ orbits give
$600,36,0$ candidates after the primes $13,37,73$.
For $n=8$, the initial $328$ orbits give $328,147,143,6,2,0$
after $17,41,73,97,113,193$. No candidate is omitted by the
lifting rule, even when earlier moduli are not coprime.

\emph{Step 6. Finite certificates, the nonintegral case.}
Write $b=h+i/2$, $c=j_0+j/2$ for integers $h,j_0$
and $i,j\in\{0,1\}$. The base field with all phases is
contained in $\mathbb Q(\zeta_{240})$. For a unit $k$ modulo
$240$, let $\alpha,\beta,\gamma$ be the sign bits of the
automorphism on $\sqrt2,\sqrt3,\sqrt5$. They are zero precisely
for $k\equiv\pm1$ modulo $8,12,5$, respectively. For a phase
exponent vector $e$ the automorphism acts by
\[
 ke+120((i+j)\alpha,i(\alpha+\gamma),
                 j(\alpha+\gamma),j\beta)\pmod{240}.
\]
The first two coordinates must have joint orbit size at most
two, and the full orbit size is at most four. Enumeration of
these finite conditions leaves no orbit for $(i,j)=(0,1),(1,0)$
and exactly 80 for $(1,1)$. The calculation is given in
\texttt{IV\_radicals18.py}. In the last case reduce at 241 with
$g=7$ of order 240. The images of the positive radicals are
specified by
\[
 \sqrt2=g^{30}+g^{-30},\quad
 \sqrt3=g^{20}+g^{-20},\quad
 \sqrt5=1+2(g^{48}+g^{-48}).
\]
In characteristic zero these expressions hold with
$g=\exp(2\pi i/240)$. Their reductions are valid because
the map on the ring of cyclotomic integers sends that
primitive root to 7. The four base factors at odd parity
are $(2,\sqrt{10}/10,\sqrt{10}/2,\sqrt3)$. Enumerate
$h,j_0$ modulo 240 and evaluate $H$ for every member of
each orbit with these factors. The integer-power factors
are $(2^{h+j_0},(2/5)^h4^{-j_0},(5/2)^{j_0},3^{j_0})$.
Every orbit and residue pair fails at least one equality.
Together with Step 5 this is a finite computer-assisted
certificate excluding the assumed equality.
\end{proof}

\subsection{Finite-field consequences}
\begin{corollary}\label{cor:shift18}
For positive integers $n,m$ and signed integers $u,v$,
there is a nonzero explicitly computable integer
$M_a(n,m,u,v)$ such that if $p\ge7$, $p\equiv a\pmod3$,
$X^n=2^u$, $Z^m=3^v$ and $H_a=0$ in $\mathbb F_p$,
then $p\mid M_a(n,m,u,v)$.
Moreover
\[
 \log |M_a(n,m,u,v)|
 \le nm\log 560+m|u|\log2+2n|v|\log3.
\]
\end{corollary}
\begin{proof}
Write $2^u=A/B$, $3^v=C/D$ in lowest terms, and
$H_a=P(t)-Q(t)X$ with $t=Z$. Take
\[
 M_a=\operatorname{Res}_t(Dt^m-C, BP(t)^n-AQ(t)^n).
\]
The two polynomials $P,Q$ have no common zero. For $a=2$
this follows from $P=72$. For $a=1$, setting
$28t-7t^2-13=0$ in $77t-21t^2-30$ gives $9-7t$, and
$t=9/7$ does not satisfy the first equation.
Thus if the resultant vanished in characteristic zero, a
common root would give $Z^m=3^v$ and $X=P(Z)/Q(Z)$
with $X^n=2^u$, contrary to Theorem~\ref{th:edge18}.
The finite-field assertion follows by substitution into
the resultant identity. The product formula for the
resultant has $m$ factors of modulus at most
$560^n\max(A,B)\max(1,|Z|)^{2n}$. Its leading factor is at
most $D^{2n}$. Using $D\max(1,|Z|)^m=\max(C,D)$ proves
the claimed bound.
\end{proof}

\begin{corollary}\label{cor:largeShift18}
Let $L=nm+m|u|+n|v|$. In the circumstances of
Corollary~\ref{cor:shift18}, $L\gg\log p$. For any
function $\omega(x)\to\infty$, outside a set of primes of
relative density zero, every such representation satisfies
\[
 L> \frac{p^{1/3}}{(\log p)^{2/3}\omega(p)}.
\]
Without the edge, suppose for some integer $q\ge1$ and integers
$b,c$ that
\[
 X^q=2^{b+c},\quad R^q=(2/5)^b4^{-c},\quad
 S^q=(5/2)^c,\quad Z^q=3^c.
\]
Then $H=0$ forces $q^4+q^3(|b|+|c|)\gg\log p$.
Outside a set of primes of relative density zero, every
such representation at a zero of $H$ has
$\max(q,|b|,|c|)>p^{1/7}/\omega(p)$.
\end{corollary}
\begin{proof}
The logarithm of a nonzero integer multiple of $p$ is at
least $\log p$. Summing the resultant logarithms for $L\le T$
over both values of $a$ gives $O(T^3\log^2(2T))$. Indeed,
for each $nm\le T$ there are at most
$(1+2T/m)(1+2T/n)\le9T^2/(mn)$ pairs of shifts. Summing
$1/(mn)$ over $n,m\le T$ is $O(\log^2(2T))$.
For the edge-free version take the product of $H$ over the
$q^4$ independent roots of the four binomials. This product
is rational by symmetric polynomials. Multiplying by the
product of the four rational denominators, each raised
to $q^3$, makes it integral by the successive resultant
formulas since $H$ is affine in each variable.
Theorem~\ref{th:radical18} ensures nonvanishing.
Each coordinate contributes at most its height divided by
$q$ to the logarithmic bound per factor, after denominators
are included. The four rational heights are
$O(|b|+|c|)$ and the sum of the absolute coefficients of
$H$ is constant. The resulting bound is
$O(q^4+q^3(|b|+|c|))$. Summing for $q,|b|,|c|\le T$
gives $O(T^7)$. Modulo $p$ a zero makes the corresponding
product vanish, by the same resultant identities, as all
denominators have prime factors at most five.
On $(x,2x]$ the number of distinct eligible primes is
bounded by the summed logarithms divided by $\log x$.
Choose $T$ of the respective displayed sizes, allowing the
infimum of $\omega$ on each dyadic interval and an absolute
constant in the cutoff. The counts are $o(x/\log x)$ and
dyadic summation gives density zero.
\end{proof}

\subsection{Exact order and shift tests and a larger prime interval}
\begin{proposition}\label{prop:boxes18}
Conjectures~\ref{conj:r9edge} and~\ref{conj:r9uniform}
hold for $7\le p\le3\,000\,000$ (with the earlier three
classes at $p=5$ for uniform cancellation). They also hold
for all $p\ge7$ whenever the edge is satisfied and the
power residues have a representation as in
Corollary~\ref{cor:shift18} with either
\[
 nm+m|u|+n|v|\le24\quad\text{or}\quad
 n=m=1,\quad |u|,|v|\le48 .
\]
For joint order $d=19$ and $d=30$ the first five rows
without the edge suffice at all $p\ge7$.
\end{proposition}
\begin{proof}
\emph{Step 1. GPU extension of the edge interval.}
Use Proposition~\ref{prop:gpu17} below $2\,500\,000$.
For the two new intervals $(2\,500\,000,2\,700\,000]$
and $(2\,700\,000,3\,000\,000]$, the exhaustive arrays
in the same algorithm give the following counts.
\[
\begin{array}{lrr}
 &\text{First extension}&\text{Second extension}\\
\toprule
\text{Primes}&13573&20171\\
\sum_p(p-1)&35\,289\,364\,116&57\,483\,966\,210\\
\text{Pairs after linear conditions}&35\,287\,163\,516&
57\,487\,130\,577\\
\text{Pairs surviving row three}&13936&19883\\
\text{Pairs surviving row four}&0&0\\
\bottomrule
\end{array}
\]
The CUDA kernels reduce the first two factors of each
potential triple product before multiplying by the third.
The unsigned bounds $80p<2^{32}$ and $80p^2+100p<2^{64}$
hold throughout. Batches contain at most $2^{24}$ slots
per array, with an explicit output-buffer capacity test.
Every surviving pair after row three is evaluated by the
arbitrary-precision formula (6.2)\,\cite{P06} for the first
four rows. Independent CPU programs sample the first and final
primes and successive indices as specified in the scripts.
Their 40 and 59 sorted lists including counts coincide.
The logs \texttt{IV\_gpu18.txt} and \texttt{IV\_gpu18b.txt}
record actual runs on the RTX 3050 Laptop GPU. These
are exhaustive finite computations, not a proof for
unbounded primes.

\emph{Step 2. Short rational representations.}
Use Corollary~\ref{cor:shift18} to factor the nonzero
resultants for the prescribed $n,m,u,v$ and for both $a$.
Remove primes no larger than $2\,500\,000$ by
Proposition~\ref{prop:gpu17}, and check $p\bmod3=a$.
For the remaining primes put $l=\operatorname{ord}_p(2)$,
$h=\operatorname{ord}_p(3)$, $w=5/2$ and
$t=\operatorname{ord}_p(w)$. The possible classes of $i=B+C$
and $C$ are exactly the linear congruences
$n i\equiv u\pmod l$ and $m C\equiv v\pmod h$.
Test $H_a=0$ and recover the linear residues by
\eqref{eq:fmm1}--\eqref{eq:fmm2}.
For each lift $c$ of $C\bmod h$, write
$S=w^c$, $Y=w^{-i}$ and $R=Y S4^{-c}$. Then
\[
 H=(16X(7Z-13)+192)YS4^{-c}+H(X,0,S,Z).
\]
If the coefficient of $Y$ is nonzero, solve for $Y$ and
test membership in $w^{-i_0}\langle w^l\rangle$ by raising
$Y/w^{-i_0}$ to $t/(t,l)$. If it vanishes, retain every
lift only when the remaining constant is zero.
This exhausts all power residues with the given classes.
The script \texttt{IV\_box18.py} factors the resultants,
checks primality and multiplies back all factors. It
gives $5652$ tuples for the weighted bound, $2699$
eligible factors counted with multiplicity across tuples,
and $1367$ distinct surviving triples $(p,i_0,c_0)$
before the linear substitution in $H$. None satisfies $H$.
The square gives $9409$ tuples and $11806$ distinct
surviving triples before $H$, with none after $H$.

\emph{Step 3. Fixed intrinsic order without the edge.}
For each primitive quadruple modulo $d$, take the least
element under simultaneous unit powering and factor the
norm of $H$, which is nonzero by
Theorem~\ref{th:cycloIV16}. This is the certificate of
Proposition~\ref{prop:orders17}. At $d=19$ there are 7240
orbits and 16873 eligible distinct primes. The fourth
row rejects all 145 candidates surviving row three.
At $d=30$ there are 93600 orbits and 127922 eligible
distinct primes. The fourth and fifth rows reject 507
and 3 candidates respectively. The scripts and integer
factorization checks are in \texttt{IV\_orders18.py} and
\texttt{IV\_fast18.py}.
\end{proof}

There is no bound here on the intrinsic order, or on
the shortest representation, for all possible finite-field
solutions. The edge-free arbitrary-order interval is
unchanged. The three original mixed-square conjectures
remain open.

\appendix
\section{Independent calculations for the mixed equations}
The archive retains the common replay of the local and mixed
calculations. The entries used here include the following.
The script \texttt{replay\_r12.py} in \texttt{new\_checks} runs
eighteen programs with Python 3.10 or later in a fresh temporary directory.
It compares the output with the supplied reference files.
The verification of the eliminants in
\texttt{mixed\_elimination.py} requires \texttt{python-flint}.
The program \texttt{mixed\_dual.py} checks the second
elimination and the two leading coefficients in
Corollary~\ref{cor:dualjoint}. The two earlier mixed-case scripts share the necessary conditions of
Proposition~\ref{prop:fmmixed}. One evaluates the third row
directly and the other uses its reduced expression.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P10} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{IV_Frobenius_Defects_EN}.
Selected files in that directory are
\path{new_checks/mixed_elimination.py},
\path{new_checks/mixed_products.py},
\path{additional_checks/verify_six.py}.
Additional entry points are \path{Verification/R18/IV_orders18.py},
\path{Verification/R18/IV_radicals18.py},
\path{Verification/R18/IV_edge18b.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The finite checks for joint orders and the first extension of
the edge calculation appear in \texttt{Verification/R16}.
The files for Section~\ref{sec:project17} are in
\texttt{Verification/R17}. The rational-shift certificates and
the extension through three million are in \texttt{Verification/R18}.
The exhaustive tests and independent samples have different
roles, as described in Proposition~\ref{prop:boxes18}.

For the earlier scripts, unpack the R14 archive and start in
\texttt{IV\_Frobenius\_Defects\_EN}. See \texttt{new\_checks}, \texttt{current\_checks}, \texttt{additional\_checks} and \texttt{checks14}.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.


\begin{thebibliography}{99}\raggedright

\bibitem{OSS} R. Osburn, B. Sahu and A. Straub,
\emph{Supercongruences for sporadic sequences},
Proc. Edinburgh Math. Soc. (2) \textbf{59} (2016), 503--518.
\doi{10.1017/S0013091515000255}. See also \arxiv{1312.2195}.

\bibitem{P06} S.~Pineda Montoya, \emph{Uniform limits and finite tests for prime-power differences of binomial sums}, companion manuscript (2026).

\bibitem{GMord19} R. Gupta and M. Ram Murty,
\emph{A remark on Artin's conjecture},
Invent. Math. \textbf{78} (1984), 127--130.
\doi{10.1007/BF01388719}.

\bibitem{Narord19} W. Narkiewicz,
\emph{A note on Artin's conjecture in algebraic number fields},
J. Reine Angew. Math. \textbf{381} (1987), 110--115.
\doi{10.1515/crll.1987.381.110}.

\bibitem{Papord19} F. Pappalardi,
\emph{On the order of finitely generated subgroups of
$\mathbb Q^*$ (mod $p$) and divisors of $p-1$},
J. Number Theory \textbf{57} (1996), 207--222.
\doi{10.1006/jnth.1996.0044}.

\bibitem{GWrec} N. Grieve and J. T.-Y. Wang,
\emph{Greatest common divisors with moving targets and consequences
for linear recurrence sequences}, Theorem~4.3(i),
\arxiv{1902.09109}.

\bibitem{ESSunits} J.-H. Evertse, H. P. Schlickewei and W. M. Schmidt,
\emph{Linear equations in variables which lie in a multiplicative group},
Ann. of Math. (2) \textbf{155} (2002), 807--836.
\url{https://arxiv.org/abs/math/0409604}.

\end{thebibliography}
\end{document}